\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm,tabularx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}
\hypersetup{
  pdftitle={Magnetic Soundings Cap How Deep a Planet Can Hide Its Conductors, Even in Fully 3D Interiors},
  pdfauthor={Dave Goel}
}

\newtheorem{masterlemma}{Master Lemma}
\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\T}{\mathbb{T}}
\newcommand{\Bvec}{\mathbf{B}}
\newcommand{\Avec}{\mathbf{A}}
\newcommand{\Evec}{\mathbf{E}}
\newcommand{\Hvec}{\mathbf{H}}
\newcommand{\Jvec}{\mathbf{J}}
\newcommand{\xvec}{\mathbf{x}}
\newcommand{\yvec}{\mathbf{y}}
\newcommand{\rvec}{\mathbf{r}}
\newcommand{\nvec}{\mathbf{n}}
\newcommand{\evec}{\mathbf{e}}
\newcommand{\vvec}{\mathbf{v}}
\newcommand{\uvec}{\mathbf{u}}
\newcommand{\gvec}{\mathbf{g}}
\newcommand{\qvec}{\mathbf{q}}
\newcommand{\fvec}{\mathbf{f}}
\newcommand{\rhat}{\hat{\mathbf{r}}}
\newcommand{\xhat}{\hat{\mathbf{x}}}
\newcommand{\yhat}{\hat{\mathbf{y}}}
\newcommand{\zhat}{\hat{\mathbf{z}}}
\newcommand{\phihat}{\hat{\boldsymbol{\varphi}}}
\newcommand{\That}{\hat{\mathbf{T}}}
\newcommand{\Phat}{\hat{\mathbf{P}}}
\newcommand{\bsigma}{\boldsymbol{\sigma}}
\newcommand{\bPhi}{\boldsymbol{\Phi}}
\newcommand{\bQ}{\mathbf{Q}}
\newcommand{\bQt}{\widetilde{\mathbf{Q}}}
\newcommand{\bZ}{\mathbf{Z}}
\newcommand{\bZb}{\overline{\mathbf{Z}}}
\newcommand{\bW}{\mathbf{W}}
\newcommand{\bWb}{\overline{\mathbf{W}}}

\newcommand{\bCb}{\overline{\mathbf{C}}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bH}{\mathbf{H}}
\newcommand{\bK}{\mathbf{K}}
\newcommand{\bL}{\mathbf{L}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bY}{\mathbf{Y}}
\newcommand{\bD}{\mathbf{D}}
\newcommand{\bI}{\mathbf{I}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bX}{\mathbf{X}}
\newcommand{\beps}{\tilde{\boldsymbol{\varepsilon}}}
\newcommand{\biota}{\tilde{\boldsymbol{\iota}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Reop}{\operatorname{Re}}
\newcommand{\Imop}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ran}{\operatorname{ran}}

\title[Magnetic soundings cap how deep a planet can hide its conductors]{Magnetic Soundings Cap How Deep a Planet Can Hide Its Conductors, Even in Fully 3D Interiors}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25774885}{December 30, 2026, 02:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CWDJJ.LWVZG}{mathpreprints.org/CWDJJ.LWVZG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Magnetic measurements at the surface or from orbit sense electrical conductors deep inside planets and moons, such as hot or partly molten rock, or an ocean under ice. Rigorous bounds that need no model of the interior were known mainly for conductivity that depends on depth alone. We prove such bounds for three-dimensional interiors, in which the conductivity may vary in every direction and may be anisotropic. The setting is linear, quasi-static induction in nonmagnetic bodies: a sphere with spherical-harmonic data, or laterally periodic ground under a uniform source field. (1)~Certain matrices built from the responses at several frequencies must be positive semidefinite. This gives a test on a single magnetotelluric impedance tensor. Every horizontally layered anisotropic Earth that ends at depth in one of three standard ways passes it with its laterally uniform response, and no invertible real distortion of the electric field by shallow structure can change the result. (2)~Responses at several frequencies and harmonics together cap the depth of the shallowest conductor, where every region with nonzero conductivity counts, and bound a weighted integral of the conductivity over the whole interior from below. (3)~At imaginary frequencies, the surface admittance of an uneven thin ocean layer over a mantle is enclosed between two bounds; if the mantle is isotropic and radially symmetric, the width of the enclosure depends on the ocean alone. (4)~Integrals of the response over all frequencies obey exact sum rules. (5)~At imaginary frequencies, traces of the response lie between those of two averaged one-dimensional models, for a sphere without a surface layer and for periodic ground. In a sample of 2,397 impedance tensors from the EarthScope USArray, the test flags 297 tensors whose off-diagonal phases both look normal; 90 of them exceed three standard deviations of a simple noise model. For Europa, if the published lower bound 0.70 for the induction amplitude is read as twice the modulus of the diagonal dipole response, the shallowest conductor lies at most 175.0 km deep. This value was known for uniform spherical shells, and it now holds for every three-dimensional interior in our setting.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/CWDJJ.LWVZG}{mathpreprints.org/CWDJJ.LWVZG} and \href{https://github.com/david44hello/paper_planetary_induction_bounds/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 02:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25774885}{doi:10.5281/zenodo.25774885} (latest \href{https://doi.org/10.5281/zenodo.25774884}{25774884}) \textperiodcentered{} \href{https://github.com/david44hello/paper_planetary_induction_bounds/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_planetary_induction_bounds/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

A magnetic field that varies in time drives electric currents through the interior of a planet, and these currents produce a magnetic field of their own. By comparing the two fields, one can sense electrical conductors far below the reach of any drill: hot or partly molten rock in the crust and mantle of Earth, and salty oceans under the ice of Europa, Callisto and Ganymede \cite{ChaveJones2012,Kuvshinov2008,Kivelson2000,Zimmer2000,Saur2010,Kivelson2002,Schilling2004,Seufert2011,KuvshinovSemenov2012}. On Earth, magnetotelluric (MT) stations record electric and magnetic fields at the surface, and geomagnetic depth sounding (GDS) uses magnetic data from observatories and satellites. What do such data prove about the interior, if we do not want to assume a model? For conductivity that depends on depth alone there are classical answers: rigorous bounds for the depth of the conductors and for their total conductance. Real interiors have continents and oceans, dipping layers, plumes, and ice shells of uneven thickness. Three-dimensional numerical models and inversions of such data are well developed \cite{Kelbert2014,Olsen1999,Kuvshinov2008,KuvshinovSemenov2012,PutheKuvshinov2014,Kuvshinov2021,Grayver2020}, but they do not give rigorous bounds that hold for every interior. This paper proves bounds of this kind in three dimensions, for conductivity that may vary in every direction and may be anisotropic.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{depth_caps.pdf}
\caption{Depth caps from Theorem~\ref{thm:2}. (a)~A test with a known answer: a conducting sphere (radius $0.60a$, conductivity $2.0\text{ S/m}$) that sits off center by $0.25a$ inside an insulating body of radius $a=1{,}560.8\text{ km}$, so that its top lies $234.12\text{ km}$ deep (dashed line). The responses are exact (Solver~C of Section~\ref{sec:numerics}) at the five periods $2.0$, $5.0$, $11.23$, $30.0$ and $85.2\text{ h}$. The cap on the depth falls from $630.24\text{ km}$ to $293.75\text{ km}$, a factor of $2.15$, when harmonics up to degree $L_{\mathrm{obs}}=6$ and the coupling between them are used. (b)~Icy moons: the lower bound $2A/(\mu_0a\,\omega\sin\phi)$ for $\frac23\mathcal{S}_{10}$, a weighted conductance of the whole interior, against the depth cap $h_{\max}(\phi)$, as the assumed phase lag $\phi$ of the response varies. The scalar amplitude $A$ is read as $2|Q_{10}|$, twice the modulus of the diagonal dipole response. $A=0.70$ is a published lower bound for Europa, $\alpha=0.84$ is a fitted value for Ganymede, and the other amplitudes are illustrative. Dotted vertical lines: the caps that need no phase (limit $\phi\to 0^+$). No single model with finite conductivity attains this cap and the phase-free lower bound for the conductance (at $\phi=\arccos A$) together.}
\label{fig:parker}
\end{figure}

\begin{table}[t]
\centering
\caption{What was known and what this paper adds. Details and further references are in Section~\ref{sec:earlier}.}
\label{tab:known}
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Question & Known before & Added here \\
\midrule
Which responses are possible? & Positivity and phases in $[0^\circ,90^\circ]$ for conductivity that depends on depth alone \cite{Weidelt1972}, and for one of the two polarizations in two dimensions \cite{WeideltKaikkonen1994}; both fail for a single station in three dimensions \cite{Egbert1990} & Positivity in three dimensions for the matrix of spherical-harmonic responses and for the average over a periodic cell; a necessary condition on the phase tensor \cite{Caldwell2004} of layered anisotropic ground (Theorem~\ref{thm:1}) \\
\addlinespace
How deep, how conductive? & Sharp bounds for conductivity that depends on depth alone \cite{Parker1980,Parker1982,Weidelt1985}; a depth cap without phase data for uniform shells \cite{Zimmer2000} & Caps for the depth of the shallowest conductor and lower bounds for weighted conductances in any three-dimensional anisotropic interior, from several frequencies and harmonics together (Theorem~\ref{thm:2}) \\
\addlinespace
What do oceans hide? & Equations for thin sheets \cite{Price1949,Ashour1973} and numerical models \cite{Kuvshinov2008,Kuvshinov2021} & Two-sided bounds for the surface admittance at imaginary frequencies, for any thin ocean sheet over any mantle (Theorem~\ref{thm:3}) \\
\addlinespace
All frequencies together & Dispersion relations for conductivity that depends on depth alone \cite{Weidelt1972} & Exact sum rules in three dimensions (Theorem~\ref{thm:4}) \\
\addlinespace
Can a layered model stand in for a 3D one? & Averages in the static theory of composites \cite{Milton2002} & Two averaged one-dimensional models that enclose the trace of the response at imaginary frequencies (Theorem~\ref{thm:5}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The results in plain words}
\label{sec:plain}
The simplest case shows the form of the bounds. Let a planet of radius $a$ sit in a slowly varying uniform magnetic field of angular frequency $\omega$. The induced field outside is that of a dipole, plus higher harmonics if the interior is not symmetric. Let $Q_{10}(\omega)=\frac12 A e^{i\phi}$ be the ratio of the induced to the inducing dipole coefficient along the axis of the applied field, so that $A=1$ and $\phi=0$ for a perfectly conducting planet. Every response in our setting satisfies $\cos\phi\ge A$. If $0<A<1$ and $\phi>0$, the depth $h$ of the shallowest conductor (the largest depth such that nothing above it conducts) and a weighted conductance $\mathcal{S}_{10}$ of the whole interior (defined in \eqref{eq:thm2_zonal}) satisfy
\begin{equation}
\label{eq:intro_law}
h \;\le\; a\left[1-\Bigl(\frac{A}{\cos\phi}\Bigr)^{1/3}\right] \;\le\; a\bigl(1-A^{1/3}\bigr),
\qquad
\mathcal{S}_{10} \;\ge\; \frac{3A}{\mu_0 a\,\omega\sin\phi} \;\ge\; \frac{3A}{\mu_0 a\,\omega\sqrt{1-A^2}},
\end{equation}
where $\mu_0$ is the magnetic constant. The last member of each chain needs no phase. The cap $a(1-A^{1/3})$ was known for uniform spherical shells \cite{Zimmer2000}. Here it holds for every distribution of conductivity inside the planet. For an icy moon it limits the thickness of a perfectly insulating ice shell. On Earth, the oceans and the crust conduct from the surface on, and the lower bound for the conductance says more than the cap. More frequencies and more harmonics sharpen both bounds or leave them unchanged. We prove five theorems. They rest on one representation of the response, Master Lemma~\ref{lem:master}. It holds for a sphere, possibly with a thin conducting sheet at its surface, and for ground that is periodic in the two horizontal directions and ends at depth in one of three ways (Regimes~(I)--(III) of Section~\ref{sec:notation}).
\begin{itemize}
\item \emph{Theorem~\ref{thm:1}: which responses are possible.} From the responses at any finite set of frequencies one can build Hermitian matrices that must be positive semidefinite. For the periodic ground this concerns the average of the electric field over a whole cell, not the field at one station. A consequence can be tested at one station. Consider layered anisotropic ground that ends at depth in one of the three ways. The phase tensor of its horizontally uniform response has real nonnegative eigenvalues and can be diagonalized, and no invertible real distortion of the electric field changes this. If a measured tensor violates the condition, no such layered response explains it, even if both off-diagonal phases lie between $0^\circ$ and $90^\circ$. The violation does not say what the cause is; two-dimensional structure can also produce it. Part (c) shows how negative and positive flux through the surface balance, and that in planar steady conduction a contrast of conductivity as close to $1$ as we like is enough to reverse the electric field locally.
\item \emph{Theorem~\ref{thm:2}: depth and conductance.} The bounds \eqref{eq:intro_law} are the case of one frequency and one harmonic. In general, all frequencies and harmonics enter one matrix inequality, which caps the depth of the shallowest conductor. A second matrix inequality gives lower bounds for weighted conductances of the whole interior. Coupling between harmonics can sharpen the cap, but need not; we say exactly when it does. For periodic ground there are matching bounds for the depth and for the matrix of horizontal conductances.
\item \emph{Theorem~\ref{thm:3}: oceans.} Currents in the ocean are deflected at the coasts and can close through the mantle below. At imaginary frequencies $\omega=-is$, $s>0$, we enclose the surface admittance of a thin ocean sheet and the mantle together, which relates the magnetic to the electric field at the surface, between two sums, each with one term for the ocean and one for the mantle. If the mantle is isotropic and radially symmetric, the two mantle terms are equal, and the width of the enclosure is a property of the ocean alone. It is zero only for a uniform isotropic ocean.
\item \emph{Theorem~\ref{thm:4}: all frequencies.} The integral of $\operatorname{Im}Q(\omega)/\omega$ over all frequencies is fixed by geometry alone if the outermost part of the conducting region is a full spherical shell whose conductivity stays above a positive constant. The integral of $\operatorname{Re}Q(\omega)/\omega^2$, summed over the orders of one degree, is largest for a radially symmetric isotropic interior among all interiors with the same weighted conductance. A third rule holds for periodic ground above a perfectly conducting floor.
\item \emph{Theorem~\ref{thm:5}: averaged models.} For a sphere without a surface sheet, and for periodic ground, the trace of the response at every imaginary frequency lies between the responses of two one-dimensional models. One uses the arithmetic mean of the horizontal conductivity on each sphere or horizontal plane, the other a harmonic mean. (Ground above an insulating basement needs one more condition: the harmonic mean must not vanish at all depths.) The harmonic mean must be formed with the inverse of the full $3\times3$ conductivity tensor. If only the horizontal $2\times2$ block is inverted, the bound can fail for dipping anisotropy.
\end{itemize}
Theorems~\ref{thm:1}, \ref{thm:2} and~\ref{thm:4} apply directly to responses at real frequencies. Theorems~\ref{thm:3} and~\ref{thm:5} concern imaginary frequencies; exact integral formulas connect them with responses at real frequencies (\eqref{eq:L0A_poisson} and \eqref{eq:L0B_poisson}). Table~\ref{tab:assumptions} lists the hypotheses of each result. All proofs are analytical and do not use a computer. Section~\ref{sec:numerics} compares the theorems with three-dimensional simulations. Section~\ref{sec:data} applies Theorems~\ref{thm:1} and~\ref{thm:2} to MT data from North America and Patagonia, to global and regional GDS data, and to Galileo data for three icy moons.

\subsection{Earlier work}
\label{sec:earlier}
This paper builds on three lines of work.
\begin{itemize}
\item \emph{1D Stieltjes, $D^+$, and conductance bounds.} Weidelt \cite{Weidelt1972} proved that for a 1D layered or radially symmetric spherical Earth, the scalar induction transfer function $c(\omega)$ is a Stieltjes--Herglotz function, implying phase confinement $\phi(\omega) \in [0^\circ, 90^\circ]$ and Kramers--Kronig dispersion relations. Parker \cite{Parker1980,Parker1982} and Parker \& Whaler \cite{ParkerWhaler1981} established the $D^+$ existence theorem (necessary and sufficient feasibility via discrete conducting sheets) and the maximum depth of sensitivity above an inaccessible deep region, while Weidelt \cite{Weidelt1985,Weidelt1986} derived sharp 1D cumulative conductance bounds (distinguishing the depth to the shallowest conductor from the depth to a perfect-conductor termination) and discrete-frequency inequalities.
\item \emph{2D-TM bounds, 2D-TE/3D phase roll-out, and galvanic-invariant phase tensors.} Weidelt \& Kaikkonen \cite{WeideltKaikkonen1994} proved that 2D B-polarization (TM) phases remain confined to $[0^\circ,90^\circ]$ (while showing that even 2D-TM responses can fail full 1D $D^+$ realizability via negative spectral weights). By contrast, Parker \cite{Parker2010} demonstrated that 2D E-polarization (TE) phases can exit $[0^\circ, 90^\circ]$, and in 3D, Yee \& Paulson \cite{YeePaulson1988exist,YeePaulson1988disp} conjectured positive-real Cauer/dispersion bounds for the local $2\times 2$ MT tensor $\bZ(\xvec_0,\omega)$ only for Egbert \cite{Egbert1990} to refute single-site passivity via 3D current channeling. Subsequent studies established realistic 2D/3D anisotropic and L-shaped conductor models producing phase roll out of quadrant (PROQ, $\phi > 90^\circ$ or $\phi < 0^\circ$) \cite{HeisePous2003,LezaetaHaak2003,IchiharaMogi2009}, while Caldwell, Bibby \& Brown \cite{Caldwell2004} introduced the galvanic-distortion-invariant phase tensor $\bPhi = \bX^{-1}\bY$ (analyzed further by \cite{Bibby2005,Booker2014,Marti2014,Tzanis2014,Neukirch2017}, with 1D anisotropic distortion decompositions studied recently by \cite{Dai2025}). Even in 1D multi-strike anisotropic media, large skew angles $|\beta| \gg 3^\circ$ occur, leaving open an algebraically sharp galvanic-distortion-immune necessary spectral screen for passive canonical 1D anisotropic (or periodic array-averaged 3D) responses against non-passive lateral-induction responses.
\item \emph{3D spherical matrix-$Q$ sounding, eddy-current spectral theory, ocean--continent screening, and planetary induction.} Thin-sheet ocean induction equations date to Price \cite{Price1949} and Ashour \cite{Ashour1973}, and modern global 3D numerical solvers and inversions exploit matrix $Q$-responses to couple heterogeneous oceans to 3D mantles and planetary interiors \cite{Olsen1999,Kuvshinov2008,KuvshinovSemenov2012,PutheKuvshinov2014,Kuvshinov2021,Grayver2020,Biersteker2022,GrayverSaur2026}. In mathematical eddy-current and electromagnetic inverse theory, closely related spectral and symmetry properties of magnetic polarizability tensors and generalized multipoles have been established by Ledger \& Lionheart \cite{LedgerLionheart2016,LedgerLionheart2020,LedgerLionheart2023}, eddy-current monotonicity principles by Tamburrino, Piscitelli \& Zhou \cite{Tamburrino2021}, and externally neutral logarithmic-spiral field rotators in 2D DC conductivity by Cherkaev \& Pruss \cite{CherkaevPruss2013}. In planetary sounding, Zimmer, Khurana \& Kivelson \cite{Zimmer2000} already obtained the phase-free spherical-shell depth scaling $h_{\max}=R(1-A^{1/3})$ (summarized in their abstract as $<200\text{ km}$ for Europa and $<300\text{ km}$ for Callisto, and evaluating specifically to $175.0\text{ km}$ and $270.2\text{ km}$ at their published $A\ge 0.70$ amplitude lower bound) under uniform-shell models; our Theorem~\ref{thm:2} extends these ceilings and pairs them with global weighted-conductance floors (including a phase-free conductance floor) for arbitrary 3D laterally heterogeneous and anisotropic interiors. Recent mathematical preprints also study related problems: Huang, Ren \& Tang \cite{HuangRenTang2026} establish the spherical magnetic boundary relation, weighted reciprocity, and a zero-frequency gradient-correction mechanism for conductivity moments (while general 3D magnetic-only uniqueness remains open, with their uniqueness theorems proved for axisymmetric classes), and Assylbekov \& de Hoop \cite{AssylbekovDeHoop2020} establish uniqueness for a distinct MT boundary-data problem under additional regularity hypotheses; other recent preprints study 1D layered MT \cite{Bor2026} and exoplanet induction heating \cite{Brady2026}.
\end{itemize}

Some elements of our Master Lemma have close counterparts. For isotropic conductivity between two positive bounds, Huang, Ren and Tang \cite{HuangRenTang2026} prove the weighted reciprocity of $Q(\omega)$ and give the correction by gradient fields at zero frequency; they use these to determine the conductivity uniquely in axisymmetric classes, and do not derive bounds from data. The expansion in decay modes is also the starting point of our earlier paper \cite{Goel2026Eddy} on eddy currents in conductors of general shape, which has a sum rule for the absorbed power that does not depend on the conductivity. That paper concerns decay times, heating, shielding, levitation and permeable bodies. It has no spherical-harmonic data, no periodic ground, and no bounds for depth or conductance from measured responses.

The reason these inverse-problem inequalities resisted 3D generalization is twofold: (i) local single-station MT impedances (and empirical unweighted finite-aperture station averages) are not closed-boundary port operators, whereas the global spherical-harmonic transfer matrix $\bQt(\omega)$ and the laterally periodic array-averaged MT port $\bWb(\omega)$ \emph{are}; and (ii) at real angular frequencies $\omega > 0$, the 3D curl--curl operator is complex symmetric rather than Hermitian, obstructing direct operator comparison: while our multi-frequency Stieltjes--Pick, Gram--Schur moment, and broadband sum-rule inequalities (Theorems~\ref{thm:1}, \ref{thm:2}, and~\ref{thm:4}) operate directly at real frequencies $\omega > 0$ via the matrix Stieltjes representation, Loewner conductivity monotonicity, the ocean--mantle admittance sandwich, and the 3D Voigt--Reuss trace envelopes (Master Lemma~\ref{lem:master}, Theorems~\ref{thm:3} and~\ref{thm:5}) pass to the imaginary-frequency Laplace axis $i\omega = s > 0$ (where the operator becomes real symmetric positive definite and admits exact complementary primal--dual variational principles) and bridge back to real frequencies via a strictly positive Poisson integral (\eqref{eq:L0A_poisson} in spherical geometry and \eqref{eq:L0B_poisson} in periodic MT, explicitly retaining the Regime-(II) zero-frequency atom $\bM_0$).

\section{Idea of the Proof}
\label{sec:idea}
\emph{One representation.} When the source is switched off, the currents in the interior die out as a superposition of modes, each with its own relaxation time $\tau_k>0$. Seen from outside, each mode contributes a positive semidefinite matrix $\bM_k$ to the response, and
\[
\bQt(\omega)=\sum_k \frac{i\omega\tau_k}{1+i\omega\tau_k}\,\bM_k .
\]
To prove this for rough, anisotropic and partly insulating conductivity, we write the induced field with a vector potential and remove from it, in the energy norm weighted by the conductivity, all gradient fields. This accounts for the charges that build up wherever the conductivity changes. What remains is governed by a compact, self-adjoint, positive operator, and its eigenvalues are the $\tau_k$. In the periodic ground the spectrum can be continuous, and the corresponding formula has an integral over a positive matrix-valued measure and a constant matrix $\bA_0$. This matrix carries the information on depth: it is at least $h_0\bI_2$ if the ground does not conduct down to the depth $h_0$. There the point is that the average of the electric field over the cell is controlled by the energy, also when parts of the ground do not conduct.

\emph{Theorem~\ref{thm:1}.} The matrices in part (a) are Gram matrices of the functions $i\omega_j\tau/(1+i\omega_j\tau)$ and their relatives with respect to the positive measure, so they are positive semidefinite. For part~(b), rotate the electric field by $90^\circ$. The rotated impedance $\bW=\bR\bZ=\bX_W+i\bY_W$ has symmetric positive semidefinite real and imaginary parts, and $\det\bX\neq0$ makes $\bX_W$ positive definite. A real distortion matrix cancels in the phase tensor $\bX^{-1}\bY=\bX_W^{-1}\bY_W$, which is similar to the symmetric positive semidefinite matrix $\bX_W^{-1/2}\bY_W\bX_W^{-1/2}$.

\emph{Theorem~\ref{thm:2}.} At very high frequency no field enters a conductor. The sum $\bM_{\mathrm{tot}}$ of all $\bM_k$ is therefore at most the response of a perfect conductor that fills the ball $B_{r_{\max}}$ around all conductors, and this response is explicit. In the other direction, a Schur complement bounds $\bM_{\mathrm{tot}}$ from below by the data. The two bounds together cap the depth $a-r_{\max}$. For the conductance we use the first moment $\sum_k\tau_k\bM_k$ in the same way: the data bound it from below, and the energy of the uninduced field bounds it from above by a weighted integral of the conductivity.

\emph{Theorem~\ref{thm:3}.} At imaginary frequency the problem is a minimization with real fields. The energy of the ocean and the energy of the mantle depend on one shared unknown, the electric potential on the surface. The minimum of a sum is at least the sum of the minima, which gives the lower bound. The choice of zero potential gives the upper bound. If the mantle is isotropic and radially symmetric, zero potential is already optimal for its part.

\emph{Theorems~\ref{thm:4} and~\ref{thm:5}.} For the sum rules we integrate the contribution of each mode over $\omega$. For the averaged models we insert the fields of a one-dimensional model into the two complementary variational principles of Master Lemma~\ref{lem:master}, one for the fields and one for the currents. If $\bsigma$ is degenerate, we first replace it by $\bsigma+\varepsilon\bI_3$. After summation over all orders $m$ of one degree, or over the two horizontal polarizations, only averages of $\bsigma$ and of $(\bsigma+\varepsilon\bI_3)^{-1}$ remain. The trial currents are tangential on the sphere and horizontal in periodic ground. Their dissipation therefore involves the tangential or horizontal block of the full inverse, not the inverse of that block of $\bsigma$.

\section{Setting and Main Results}
\label{sec:setting}

\subsection{Governing Equations, Normalizations, and Function Spaces}
\label{sec:notation}

We adopt the standard MT/GDS time-harmonic convention $e^{+i\omega t}$ ($\partial_t \mapsto +i\omega$, $\omega > 0$), matching \cite{Weidelt1972,Parker1980,Kuvshinov2008,ChaveJones2012} and EarthScope USArray EMTF archives. In a non-magnetic ($\mu \equiv \mu_0 > 0$) domain $\Omega \subset \R^3$, the linear magnetoquasistatic (MQS) Maxwell system reads
\begin{equation}
\label{eq:mqs}
\nabla\times\Evec = -i\omega\mu_0\Hvec, \qquad \nabla\times\Hvec = \bsigma(\xvec)\Evec \quad \text{in }\Omega,
\qquad \nabla\times\Hvec = \Jvec_{\mathrm{ext}},\; \nabla\cdot\Hvec = 0 \quad \text{in }\Omega^c,
\end{equation}
where $\bsigma \in L^\infty(\Omega;\R^{3\times 3}_{\mathrm{sym}})$ satisfies $\bsigma(\xvec) = \bsigma(\xvec)^\top \succeq 0$ a.e.\ in $\Omega$ (insulating zones where $\bsigma = 0$ on sets of positive measure are explicitly permitted throughout).

\paragraph{Spherical planetary geometry ($B_a$).}
Let $B_a := \{\xvec \in \R^3 : |\xvec| < a\}$ with boundary $\Gamma := S^2_a = \partial B_a$, physical surface area element $dS = a^2\,d\Omega$, and outward unit normal $\rhat$. We distinguish explicitly between the unit-sphere surface gradient $\nabla_{S^2}$ and the physical tangential gradient $\nabla_\Gamma f := a^{-1}\nabla_{S^2}f$ (and physical surface divergence $\nabla_\Gamma\cdot\mathbf{K} := a^{-1}\nabla_{S^2}\cdot\mathbf{K}$) on $\Gamma$, so that $(\nabla\psi)_t|_\Gamma = \nabla_\Gamma(\psi|_\Gamma)$ for all $\psi\in C^\infty(\overline{B}_a)$. In the source-free exterior gap $a < r < b$ below external magnetospheric currents, $\Bvec = \mu_0\Hvec = -\nabla V$ with
\begin{equation}
\label{eq:sph_pot}
V(r,\theta,\varphi) = a \sum_{\ell=1}^{\infty}\sum_{m=-\ell}^{\ell} \left[\varepsilon_{\ell m}\left(\frac{r}{a}\right)^\ell + \iota_{\ell m}\left(\frac{a}{r}\right)^{\ell+1}\right] Y_{\ell m}(\theta,\varphi),
\end{equation}
where $\{Y_{\ell m}\}$ are real $L^2(S^2)$-orthonormal spherical harmonics ($\int_{S^2} Y_{\ell m} Y_{\ell'm'}\,d\Omega = \delta_{\ell\ell'}\delta_{mm'}$). Define the energy-weighted Gauss coefficients $\tilde{\varepsilon}_{\ell m} := \sqrt{2\ell+1}\,\varepsilon_{\ell m}$, $\tilde{\iota}_{\ell m} := \sqrt{2\ell+1}\,\iota_{\ell m}$, and the canonical transfer matrix $\bQt(\omega)$ by $\biota = \bQt(\omega)\beps$, i.e.,
\begin{equation}
\label{eq:Qtilde}
\widetilde{Q}_{\ell m,\ell'm'}(\omega) := \sqrt{\frac{2\ell+1}{2\ell'+1}}\,Q_{\ell m,\ell'm'}(\omega).
\end{equation}
In geomagnetism's Schmidt quasi-normalized real harmonics $S_{\ell m} := \sqrt{4\pi/(2\ell+1)}\,Y_{\ell m}$, the Schmidt transfer matrix is identically $\bQ^{\mathrm{Sch}}(\omega) \equiv \bQt(\omega)$ without rescaling. We also use the $L^2_t(S^2)$-orthonormal tangential vector spherical harmonics
\begin{equation}
\label{eq:vsh}
\That_{\ell m} := \frac{\rhat\times\nabla_{S^2}Y_{\ell m}}{\sqrt{\ell(\ell+1)}}, \qquad \Phat_{\ell m} := \frac{\nabla_{S^2}Y_{\ell m}}{\sqrt{\ell(\ell+1)}} \qquad (\ell \ge 1,\; |m|\le\ell).
\end{equation}
The magnetic vector-potential Hilbert space is
\begin{equation}
\label{eq:Vspace}
\mathcal{V} := \dot{H}^1_{\mathrm{div}}(\R^3) = \left\{\Avec \in L^6(\R^3;\C^3) : \nabla\Avec \in L^2(\R^3;\C^{3\times 3}),\; \nabla\cdot\Avec = 0\text{ in }\mathcal{D}'(\R^3)\right\},
\end{equation}
with inner product $\langle\Avec,\Bvec\rangle_{\mathcal{V}} := \mu_0^{-1}\int_{\R^3}(\nabla\times\Avec)^\dagger(\nabla\times\Bvec)\,dV$, and $\mathcal{V}_{\R}$ denotes its real subspace. When a bounded measurable surface conductance tensor $\bS_{\mathrm{surf}} \in L^\infty(\Gamma;\mathrm{Sym}_+(T\Gamma))$ is present on $\Gamma$ (requiring $r_{\max}=a$), let $\mathcal{L}_{\bsigma,\bS}$ be the Hilbert space obtained by completing smooth pairs $(\mathbf{F}_b,\mathbf{F}_s)\in C^\infty(\overline{B}_a;\C^3)\times C^\infty_t(\Gamma;\C^2)$ modulo null fields under the energy norm
\begin{equation}
\label{eq:L_sigS_norm}
\|(\mathbf{F}_b,\mathbf{F}_s)\|_{\bsigma,\bS}^2 := \int_{B_a}\mathbf{F}_b^\dagger\bsigma\mathbf{F}_b\,dV + \int_\Gamma \mathbf{F}_s^\dagger\bS_{\mathrm{surf}}\mathbf{F}_s\,dS,
\end{equation}
which reduces to $L^2_{\bsigma}(B_a)$ when $\bS_{\mathrm{surf}} \equiv 0$. Define the paired gradient subspace as the closure of smooth compatible pairs,
\begin{equation}
\label{eq:G_sigS}
\mathcal{G}_{\bsigma,\bS} := \overline{\left\{(\nabla\psi,\;\nabla_\Gamma(\psi|_\Gamma)) : \psi\in C^\infty(\overline{B}_a;\C)\right\}}^{\|\cdot\|_{\bsigma,\bS}} \subset \mathcal{L}_{\bsigma,\bS},
\end{equation}
and let $P_{\bsigma,\bS}^\perp : \mathcal{L}_{\bsigma,\bS} \to \mathcal{G}_{\bsigma,\bS}^\perp$ denote the orthogonal projection onto its orthogonal complement (written $\mathcal{G}_{\bsigma}$ and $P_{\bsigma}^\perp$ when $\bS_{\mathrm{surf}}\equiv 0$). Because every $\psi\in C^\infty(\overline{B}_a)$ has bounded bulk and surface gradients, \eqref{eq:G_sigS} is well-defined without invoking $L^2$ tangential derivatives of general $H^{1/2}(\Gamma)$ traces. On $\Gamma$, let $\mathcal{H}_{\mathrm{tor}}(\Gamma) := \overline{\operatorname{span}\{\That_{\ell m} : \ell\ge 1,\; |m|\le\ell\}}^{L^2_t(\Gamma)} \subsetneq L^2_t(\Gamma)$ denote the closed toroidal subspace (orthogonal to all poloidal harmonics $\Phat_{\ell m}$), and introduce the weighted toroidal trace Hilbert space
\begin{equation}
\label{eq:Hhalf_tor}
\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma) := \left\{\Evec_t^{\mathrm{tor}} = -\sum_{\ell=1}^\infty\sum_{m=-\ell}^\ell e_{\ell m}\That_{\ell m} \;:\; \sum_{\ell=1}^\infty\sum_{m=-\ell}^\ell (\ell+1)|e_{\ell m}|^2 < \infty\right\},
\end{equation}
densely embedded in $\mathcal{H}_{\mathrm{tor}}(\Gamma)$ with dual $\mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$ under the $L^2_t(S^2)$ pairing, and for any $L\ge 1$ its finite-dimensional subspace $\mathcal{H}_{\mathrm{tor}}^{(L)} := \operatorname{span}\{\That_{\ell m}: 1\le \ell\le L,\; |m|\le\ell\}$. For a finite mode index set $\mathcal{I} \subset \{(\ell,m):\ell\ge 1, |m|\le\ell\}$, we write $\tr_\ell(\cdot) := \sum_{m=-\ell}^\ell (\cdot)_{\ell m,\ell m}$ whenever all $2\ell+1$ modes of degree $\ell$ belong to $\mathcal{I}$, $\tr_\perp\bsigma := \tr((\bI_3-\rhat\rhat^\top)\bsigma)$, $\bQ_\infty(r_{\max}) := \operatorname{diag}\!\left(\frac{\ell}{\ell+1}(r_{\max}/a)^{2\ell+1}\right)$, and $h_{\mathrm{cond}} := a - r_{\max}$ for the actual depth to the shallowest spherical conductor (reserving $h_{\max}$ for inferred burial-depth ceilings).

\paragraph{Periodic 3D MT geometry ($\Omega_{\mathrm{dom}}$) and termination regimes.}
Let $\T^2 := [0,L_x)\times[0,L_y)$ ($|\T^2| = L_x L_y$), insulating air $\Omega_- := \T^2\times(-\infty,0)$ ($z$ downward), horizontal average $\overline{\mathbf{f}}(z) := |\T^2|^{-1}\int_{\T^2}\mathbf{f}(x,y,z)\,dx\,dy$, and $90^\circ$ rotation $\bR := \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}$ ($\bR^\top = \bR^{-1} = -\bR$). We treat arbitrary bounded measurable $\bsigma \in L^\infty(\Omega_{\mathrm{dom}};\R^{3\times 3}_{\mathrm{sym}})$, $\bsigma \succeq 0$ a.e., under three explicit termination regimes (noting that non-terminating decaying profiles such as $\bsigma(z) = e^{-z}\bI_3$ on $(0,\infty)$ lie outside Regimes~(I)--(III)):
\begin{itemize}
\item \textbf{Regime~(I) (Conducting Basement):} $\Omega_{\mathrm{dom}} = \Omega_+ := \T^2\times(0,\infty)$ with $\exists H_0 \ge 0,\; \sigma_\infty > 0$ such that $\bsigma(\xvec) \succeq \sigma_\infty\bI_3$ a.e.\ for $z \ge H_0$.
\item \textbf{Regime~(II) (Finite-Conductance Slab over Insulating Basement):} $\Omega_{\mathrm{dom}} = \Omega_D := \T^2\times(0,D)$ with $\bsigma \equiv 0$ on the insulating basement $\Omega_{\mathrm{base}} := \T^2\times(D,\infty)$, and strictly positive DC effective horizontal conductance $\bS_{\mathrm{eff}}^{\mathrm{DC}} \succ 0$ defined by
\begin{equation}
\label{eq:Seff_DC_def}
\Evec_0^\top\bS_{\mathrm{eff}}^{\mathrm{DC}}\Evec_0 := \inf_{\psi\in C^\infty_{\mathrm{per}}(\overline{\Omega}_D;\R)}\frac{1}{|\T^2|}\int_{\Omega_D}(\Evec_0+\nabla\psi)^\top\bsigma(\Evec_0+\nabla\psi)\,dV \qquad (\Evec_0\in\R^2).
\end{equation}
\item \textbf{Regime~(III) (Finite-Depth PEC Termination at $z=L$):} $\Omega_{\mathrm{dom}} = \Omega_L := \T^2\times(0,L)$ ($L>0$) with perfect-electric-conductor bottom boundary condition $\Evec_h|_{z=L} = 0$ (optionally with an insulating overburden $\bsigma \equiv 0$ a.e.\ on $\T^2\times(0,h_0)$ for $0 \le h_0 < L$).
\end{itemize}
Let $\mathcal{D}_0$ denote smooth laterally periodic fields $\evec\in C^\infty_{\mathrm{per}}(\overline{\Omega}_{\mathrm{dom}};\C^3)$ (compactly supported in $z$ for Regime~(I); unrestricted at $z=D$ for Regime~(II); satisfying $\evec_h|_{z=L}=0$ for Regime~(III)). Each $\evec\in\mathcal{D}_0$ induces a \emph{unique divergence-free} (curl--curl energy-minimizing, zero horizontal-mean) upward-decaying harmonic anomalous air lift $\evec_{\mathrm{anom}}$ on $\Omega_-$ matching all $\mathbf{k}_\perp \neq (0,0)$ modes of $\evec_h|_{z=0}$:
\begin{equation}
\label{eq:air_lift}
\hat{\evec}_{\mathrm{anom},h,\mathbf{k}_\perp}(z) := \hat{\evec}_{h,\mathbf{k}_\perp}(0)\,e^{|\mathbf{k}_\perp|z}, \qquad
\hat{e}_{\mathrm{anom},z,\mathbf{k}_\perp}(z) := -\frac{i\mathbf{k}_\perp\cdot\hat{\evec}_{h,\mathbf{k}_\perp}(0)}{|\mathbf{k}_\perp|}\,e^{|\mathbf{k}_\perp|z} \qquad (z < 0),
\end{equation}
which obeys $\nabla\cdot\evec_{\mathrm{anom}} = 0$, $\Delta\evec_{\mathrm{anom}} = 0$, and $\nabla\times(\nabla\times\evec_{\mathrm{anom}}) = 0$ in $\Omega_-$ with exact Parseval curl energy $|\T^2|^{-1}\int_{\Omega_-}|\nabla\times\evec_{\mathrm{anom}}|^2\,dV = \sum_{\mathbf{k}_\perp\neq 0}|\mathbf{k}_\perp|^{-1}|\mathbf{k}_\perp\times\hat{\evec}_{h,\mathbf{k}_\perp}(0)|^2$. In Regime~(II), $\evec$ analogously induces the unique divergence-free downward-decaying harmonic basement lift $\evec_{\mathrm{base}}$ on $\Omega_{\mathrm{base}}$ matching all $\mathbf{k}_\perp\neq(0,0)$ modes of $\evec_h|_{z=D}$ via $\hat{\evec}_{\mathrm{base},h,\mathbf{k}_\perp}(z) := \hat{\evec}_{h,\mathbf{k}_\perp}(D)\,e^{-|\mathbf{k}_\perp|(z-D)}$ and $\hat{e}_{\mathrm{base},z,\mathbf{k}_\perp}(z) := +i|\mathbf{k}_\perp|^{-1}(\mathbf{k}_\perp\cdot\hat{\evec}_{h,\mathbf{k}_\perp}(D))\,e^{-|\mathbf{k}_\perp|(z-D)}$. Set $\Omega_{\mathrm{ins}} := \Omega_-\cup\Omega_{\mathrm{base}}$ in Regime~(II) and $\Omega_{\mathrm{ins}} := \Omega_-$ in Regimes~(I) and~(III), with active total domain $\Omega_{\mathrm{tot}} := \Omega_{\mathrm{dom}}\cup\Omega_{\mathrm{ins}}$ ($\R^3_{\mathrm{per}}$ in Regimes~(I)--(II); $\T^2\times(-\infty,L)$ in Regime~(III)). Throughout Part~(B), the subscript $\mathrm{ext}$ denotes these anomalous insulating extensions: $\evec_{\mathrm{ext}}|_{\Omega_-} := \evec_{\mathrm{anom}}$ ($\evec_{\mathrm{ext}}|_{\Omega_{\mathrm{base}}} := \evec_{\mathrm{base}}$ in Regime~(II)) and $\Hvec_{\mathrm{ext}}|_{\Omega_-} := \Hvec_{\mathrm{anom}}$ ($\Hvec_{\mathrm{ext}}|_{\Omega_{\mathrm{base}}} := \Hvec_{\mathrm{base}}$ in Regime~(II)), distinct from the external inducing fields $\Bvec_{\mathrm{ext}},\Avec_{\mathrm{ext}}$ of Part~(A). Fixing a reference scale $s_0 > 0$, define the Hermitian energy seminorm
\begin{equation}
\label{eq:XMT_norm}
\|\evec\|_{\mathcal{E}}^2 := \frac{1}{|\T^2|}\left(\int_{\Omega_{\mathrm{dom}}}|\nabla\times\evec|^2\,dV + \int_{\Omega_{\mathrm{ins}}}|\nabla\times\evec_{\mathrm{ext}}|^2\,dV + s_0\mu_0\int_{\Omega_{\mathrm{dom}}}\evec^\dagger\bsigma\evec\,dV\right),
\end{equation}
its nullspace $\mathcal{N} := \{\evec\in\mathcal{D}_0 : \|\evec\|_{\mathcal{E}} = 0\}$ (which quotients out compactly supported gradients $\nabla\psi$ inside insulating cavities), and the completed Hilbert space $\mathcal{X}_{\mathrm{MT}} := \overline{\mathcal{D}_0/\mathcal{N}}^{\|\cdot\|_{\mathcal{E}}}$ (with real subspace $\mathcal{X}_{\mathrm{MT},\R}$). Under a uniform inducing horizontal magnetic field $\Hvec_0 \in \C^2$ in $\Omega_-$, the array-averaged $2\times 2$ MT port impedance $\bZb(\omega)$ is defined by $\overline{\Evec}_h(0) = \bZb(\omega)\Hvec_0$, its rotated counterpart by $\bWb(\omega) := \bR\bZb(\omega) = \begin{pmatrix} -\overline{Z}_{yx} & -\overline{Z}_{yy} \\ \overline{Z}_{xx} & \overline{Z}_{xy} \end{pmatrix}$, and the array $C$-matrix by $\bCb(\omega) := \bWb(\omega)/(i\omega\mu_0)$. We reserve $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ for real galvanic distortion matrices to distinguish them from $\bCb(\omega)$, and write $\tr_h(\mathbf{A}) := \tr((\bI_3-\zhat\zhat^\top)\mathbf{A})$ for the horizontal $2\times 2$ trace of any $3\times 3$ matrix $\mathbf{A}$. Table~\ref{tab:assumptions} summarizes the exact hypotheses required by each main result.

\begin{table}[!htbp]
\centering
\caption{Summary of exact hypotheses per main result (all results assume linear MQS induction with $\mu\equiv\mu_0$ and bounded measurable $\bsigma=\bsigma^\top\succeq 0$ a.e.).}
\label{tab:assumptions}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{3.4cm}X@{}}
\toprule
\textbf{Result} & \textbf{Geometry / Termination} & \textbf{Conductivity / Sheet Class} & \textbf{Additional Structural Hypotheses} \\
\midrule
Master Lemma~\ref{lem:master}(A) & Sphere $B_a$, source-free exterior gap & $\bsigma\in L^\infty(B_a;\mathrm{Sym}_+)$; optional $\bS_{\mathrm{surf}}\in L^\infty(\Gamma;\mathrm{Sym}_+)$ if $r_{\max}=a$ & Dual \eqref{eq:L0A_dual}: $\bS_{\mathrm{surf}}\equiv 0$, $\bsigma\succeq\sigma_{\min}\bI_3>0$ a.e.\ on open $\Omega_c\subseteq B_a$, $\bsigma\equiv 0$ on $B_a\setminus\Omega_c$. \\
Master Lemma~\ref{lem:master}(B) & Periodic cell $\Omega_{\mathrm{dom}}$ (Regime~I, II, or~III) & $\bsigma\in L^\infty(\Omega_{\mathrm{dom}};\mathrm{Sym}_+)$ & Reg.~I: $\bsigma\succeq\sigma_\infty\bI_3$ ($z\ge H_0$; excludes e.g.\ $e^{-z}\bI_3$ on $(0,\infty)$); Reg.~II: $\bS_{\mathrm{eff}}^{\mathrm{DC}}\succ 0$; Reg.~III: PEC at $z=L$. Dual \eqref{eq:L0B_dual}: $\bsigma\succeq\sigma_{\min}\bI_3>0$ a.e. \\
Theorem~\ref{thm:1}(a) & Lemma~\ref{lem:master}(A) or~(B) & Same as Lemma~\ref{lem:master} & Necessary block PSD conditions on $\bK^{(0)},\bK^{(1)},\bG,\bH$ and collocated $\vvec^\dagger\bWb\vvec$. \\
Theorem~\ref{thm:1}(b) & Canonical 1D aniso.\ response (Reg.~I--III; unique local trace if $\bsigma\succeq\sigma_0\bI_3>0$ near $z=0$) or port of Lemma~\ref{lem:master}(B) & Same as Lemma~\ref{lem:master}(B) & $\det(\Reop\bZ)\neq 0$, invertible real distortion $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$. \\
Theorem~\ref{thm:1}(c) & (i) Port of Lemma~\ref{lem:master}(B); (ii) Planar 2D DC $\R^2$ & (i) Lemma~\ref{lem:master}(B); (ii) $\kappa=\sigma_{\max}/\sigma_{\min}>1$ & (i) Integrable surface trace $\Evec_h(\cdot,0)\in L^1(\T^2)$; (ii) Exact planar DC field reversal (finite-$\omega$ 3D MQS tested in \S\ref{sec:numerics}). \\
Theorem~\ref{thm:2}(a--c) & Lemma~\ref{lem:master}(A) or~(B) & $\supp\bsigma\subseteq\overline{B_{r_{\max}}}$ (sphere); $\bsigma\equiv 0$ on $(0,h_0)$ (MT) & Strict diagonal residual \eqref{eq:thm2_strict_schur}: $\bG\succ 0$; ordinary inverse \eqref{eq:thm2_mt_depth}: $\bK^{(1)}\succ 0$; \eqref{eq:thm2_mt_cond}: Regime~(II). \\
Theorem~\ref{thm:3}(a--c) & Sphere $B_a$ + surface sheet $\bS_{\mathrm{surf}}$ & $\bsigma_m\in L^\infty(B_a;\mathrm{Sym}_+)$, $\bS_{\mathrm{surf}}\in L^\infty(\Gamma;\mathrm{Sym}_+)$ & (b) $s>0$, any 3D mantle; (c) geometric cap requires radial isotropic $\sigma_m(r)\bI_3$; $L^2$-loop percolation requires $\bS_{\mathrm{surf}}\succeq S_0\bI_t>0$ a.e.\ on $\Omega_{\mathrm{oc}}$. \\
Theorem~\ref{thm:4}(a--c) & (a,b) Sphere, Lemma~\ref{lem:master}(A); (c) MT Regime~(III) & Same as Lemma~\ref{lem:master} & Sufficient for equality in (a): $\bsigma\succeq\sigma_0\bI_3$ on $(r_{\max}-\delta,r_{\max})$ or $\bS_{\mathrm{surf}}\succeq S_0\bI_t$ at $a$; (c) requires PEC bottom at $z=L$. \\
Theorem~\ref{thm:5}(a--b) & (a) Sphere, Lemma~\ref{lem:master}(A), $\bS_{\mathrm{surf}}\equiv 0$; (b) MT, Lemma~\ref{lem:master}(B) & Same as Lemma~\ref{lem:master} & (b) Reuss upper comparator requires $\underline{\sigma}_h$ to satisfy the same termination regime (e.g.\ $\int_0^D\underline{\sigma}_h\,dz>0$ in Reg.~II). \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Further Notation}
\label{sec:further}
For matrices, $\mathbf{A}^\dagger$ is the conjugate transpose and $\mathbf{A}^+$ the Moore--Penrose pseudoinverse; $\mathbf{A}\preceq\mathbf{B}$ means that $\mathbf{B}-\mathbf{A}$ is Hermitian and positive semidefinite (Loewner order), and PSD stands for positive semidefinite. $\mathrm{Sym}_+(V)$ is the set of symmetric positive semidefinite linear maps on $V$, $T\Gamma$ is the tangent bundle of $\Gamma$, and $\bI_t$ is the identity on tangent vectors. $\mathbf{1}_{\Omega}$ is the indicator function of a set $\Omega$; in Theorem~\ref{thm:2}(c), $\mathbf{1}=(1,\dots,1)^\top\in\R^N$, and $\otimes$ is the Kronecker product. For a function $f$ of the degree, $\bD_{f(\ell)}$ is the diagonal matrix with entry $f(\ell)$ for each mode $(\ell,m)$. For an operator or matrix partitioned into blocks $\mathcal{I}$ and $\mathcal{J}$, $\operatorname{Schur}_{\mathcal{J}}(\mathbf{A})=\mathbf{A}_{\mathcal{I}\mathcal{I}}-\mathbf{A}_{\mathcal{I}\mathcal{J}}\mathbf{A}_{\mathcal{J}\mathcal{J}}^{-1}\mathbf{A}_{\mathcal{J}\mathcal{I}}$. We write $\sigma_{\varphi\varphi}=\phihat^\top\bsigma\phihat$, and $\bsigma_{hh}$ for the horizontal $2\times2$ block of $\bsigma$. $\Evec_t^{\mathrm{tor}}$ and $\Evec_t^{\mathrm{pol}}$ are the parts of a tangential field in the closed spans of $\{\That_{\ell m}\}$ and $\{\Phat_{\ell m}\}$.

In Master Lemma~\ref{lem:master}(A) and the theorems on the sphere, $r_{\max}$ may be any radius with $\supp\bsigma\subseteq\overline{B_{r_{\max}}}$ (and $r_{\max}=a$ if there is a surface sheet); the depth $h_{\mathrm{cond}}$ refers to the smallest one. $\Bvec_{\mathrm{ext}}$ is the field of the inducing coefficients, continued to $B_a$, and $\Bvec_{\mathrm{ind}}$ is the field of the induced currents in all of $\R^3$. $\mathbf{E}_{\mathrm{pair}}$ is the electric field in $B_a$ together with its tangential part on $\Gamma$, made precise in Step~0A.1 of Section~\ref{sec:proof_L0}. In the periodic cell, $\Hvec_{\mathrm{anom}}=\Hvec-\Hvec_0$ in the air, and $\bCb_{\mathrm{shifted}}$ is the response of the ground below the depth $h_0$, measured at that depth.

A \emph{port} is a pair of field averages over a whole closed boundary or periodic cell, such as $\overline{\Evec}_h(0)$ and $\Hvec_0$. A medium is \emph{passive} if it only dissipates energy, that is, $\bsigma\succeq0$; a response is called passive if it satisfies the positivity conditions that follow. An \emph{atom} of a measure is a point with positive mass. A response is \emph{collocated} if the same mode is used for the source and for the measurement, or, in the periodic cell, the same direction after the electric field has been rotated by $90^\circ$. \emph{Galvanic distortion} is the change of the local electric field by small shallow structures; it is modeled by a real matrix that does not depend on frequency. A phase is \emph{out of quadrant} if it lies outside $[0^\circ,90^\circ]$; the literature uses the abbreviations PROQ (phase roll out of quadrant) and OOQ (out of quadrant). For an impedance tensor, the phases $\phi_{xy}$ and $\phi_{yx}$ are those of $Z_{xy}$ and $-Z_{yx}$, and the \emph{Swift skew} is $|Z_{xx}+Z_{yy}|/|Z_{xy}-Z_{yx}|$. DC means zero frequency. In Theorem~\ref{thm:1}(c)(ii), the spiral fills the annulus $r_0<r<R$ of the plane, $\Evec_0$ is the uniform field outside and $\Evec_{\mathrm{core}}$ the field in $r<r_0$; $\sigma_{\min}$ and $\sigma_{\max}$ are the principal conductivities in the annulus, or, for the laminate, the conductivities of its two phases, and then $\kappa_{\mathrm{eff}}$ takes the place of $\kappa$.

$Q_\ell^{\mathrm{1D}}[\sigma]$ is the scalar response of degree $\ell$ of a sphere with radially symmetric isotropic conductivity $\sigma(r)$, and $C_{\mathrm{1D}}[\sigma]$ and $W_{\mathrm{1D}}[\sigma]=i\omega\mu_0C_{\mathrm{1D}}[\sigma]$ are the scalar responses of layered isotropic ground with conductivity $\sigma(z)$ in the same termination regime. Three objects share the letter $\mathcal{S}$: in Theorem~\ref{thm:3}(a), $\mathcal{S}$ without index is the compact positive operator $\mathcal{K}\mathcal{K}^*$ of Step~0A.1 in Section~\ref{sec:proof_L0}, whose eigenvalues are relaxation times, and $\|\mathcal{S}\|$ is the longest of them (or $0$ if nothing conducts); $\mathcal{S}_{2\ell}$ and $\mathcal{S}_{10}$ are weighted conductances; and $\mathcal{S}_{\mathrm{ocean}}^{\mathrm{tor,tor}}$ is a matrix of the ocean sheet. The index of $\mathcal{S}_{10}$ is the mode $(\ell,m)=(1,0)$, not the degree $2\ell=10$. The letter $\mathcal{K}$ is an index set in Master Lemma~\ref{lem:master} and Theorem~\ref{thm:2}, and an operator in Section~\ref{sec:proof_L0}. The letter $\bY$ is the imaginary part of the impedance in Theorem~\ref{thm:1} and an admittance in Theorem~\ref{thm:3}. In Theorem~\ref{thm:3}, $\evec$ is the vector of the coefficients $e_{\ell m}$ in \eqref{eq:Hhalf_tor}, $\bY_{\mathrm{ext}}^{\mathrm{ocean+vac}}$ is the admittance of the ocean sheet over a ball that does not conduct, and the ocean and mantle functionals ($q_{\mathrm{ocean}}$ and $q_{\mathrm{mantle},s}$, with the surface potentials $\phi_s$) are defined in Step~3.2 of Section~\ref{sec:proof_T3}.

\subsection{Statement of Master Lemma 0 and Five Unified Three-Dimensional Laws}
\label{sec:statements}

\begin{masterlemma}[Unified 3D Curl--Curl Matrix Stieltjes Representation and Primal--Dual Principles]
\label{lem:master}
Let $\bsigma \in L^\infty(\Omega;\R^{3\times 3}_{\mathrm{sym}})$ satisfy $\bsigma(\xvec) \succeq 0$ a.e.
\begin{enumerate}
\item[(A)] \textbf{3D Spherical Planetary Induction ($B_a$, $\supp\bsigma \subseteq \overline{B_{r_{\max}}} \subseteq \overline{B_a}$, optionally with surface sheet $\bS_{\mathrm{surf}} \in L^\infty(S^2_a;\mathrm{Sym}_+(TS^2_a))$ when $r_{\max}=a$):} For any finite mode subset $\mathcal{I}$ of size $M$:
  \begin{enumerate}
  \item[(i)] \emph{Reciprocity and complex energy identity ($\omega > 0$):} $\bQt(\omega)^\top = \bQt(\omega)$, and for every $\beps \in \C^M$, with relaxed paired electric field $\mathbf{E}_{\mathrm{pair}} \in \mathcal{G}_{\bsigma,\bS}^\perp \subset \mathcal{L}_{\bsigma,\bS}$,
  \begin{equation}
  \label{eq:L0A_energy}
  \beps^\dagger \bQt(\omega)\beps = \frac{1}{a^3}\int_{\R^3}|\Bvec_{\mathrm{ind}}|^2\,dV + \frac{i\mu_0}{\omega a^3}\|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma,\bS}^2
  \end{equation}
  (where $\|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma,\bS}^2 = \int_{B_a}\Evec^\dagger\bsigma\Evec\,dV + \int_{S^2_a}\Evec_t^\dagger\bS_{\mathrm{surf}}\Evec_t\,dS$ for regular solutions).
  \item[(ii)] \emph{Grouped matrix Stieltjes--Herglotz spectral measure:} $\bQt(\omega)$ extends analytically to $\C\setminus i[0,\infty)$ with a unique discrete positive-semidefinite matrix-valued spectral measure $d\mathcal{M}(\tau) = \sum_{k\in\mathcal{K}}\bM_k\,\delta_{\tau_k}$ supported on an empty, finite, or countable set of distinct positive relaxation times $\{\tau_k\}_{k\in\mathcal{K}} \subset (0,\infty)$ (with $\tau_k \to 0$ if $\mathcal{K}$ is infinite, $\bM_k \in \R^{M\times M}_{\mathrm{sym}}$, $\bM_k \succeq 0$, $\bM_k \neq 0$):
  \begin{equation}
  \label{eq:L0A_stieltjes}
  \bQt(\omega) = \int_{(0,\infty)}\frac{i\omega\tau}{1+i\omega\tau}\,d\mathcal{M}(\tau) = \sum_{k\in\mathcal{K}}\frac{i\omega\tau_k}{1+i\omega\tau_k}\,\bM_k,
  \end{equation}
  whose total spectral mass obeys $\bM_{\mathrm{tot}} := \mathcal{M}((0,\infty)) = \sum_{k\in\mathcal{K}}\bM_k = \lim_{\omega\to\infty}\bQt(\omega) \preceq \bQ_\infty(r_{\max})$.
  \item[(iii)] \emph{Laplace-axis ($i\omega = s > 0$) primal--dual principles, monotonicity, and Poisson bridge:} For every $s > 0$ and $\beps \in \R^M$, with $\Avec_{\mathrm{ext}} := \sum_{(\ell,m)\in\mathcal{I}}\frac{a\,\tilde{\varepsilon}_{\ell m}}{(\ell+1)\sqrt{2\ell+1}}(r/a)^\ell(\rhat\times\nabla_{S^2}Y_{\ell m})$,
  \begin{equation}
  \label{eq:L0A_primal}
  \begin{aligned}
  \frac{a^3}{\mu_0}\beps^\top\bQt(-is)\beps = \min_{\Avec_{\mathrm{ind}}\in\mathcal{V}_{\R}}\inf_{\psi\in C^\infty(\overline{B}_a;\R)}\Bigl\{&\|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 + s\,\|(\Avec_{\mathrm{ind}}+\Avec_{\mathrm{ext}}+\nabla\psi, \\
  &\qquad\quad \Avec_{\mathrm{ind},t}+\Avec_{\mathrm{ext},t}+\nabla_\Gamma\psi)\|_{\bsigma,\bS}^2\Bigr\}
  \end{aligned}
  \end{equation}
  (equivalently realized by $P_{\bsigma,\bS}^\perp$ in $\mathcal{L}_{\bsigma,\bS}$). If additionally $\bS_{\mathrm{surf}} \equiv 0$ and $\bsigma \succeq \sigma_{\min}\bI_3 > 0$ a.e.\ on an open region $\Omega_c \subseteq B_a$ with $\bsigma \equiv 0$ on $B_a\setminus\Omega_c$, define the weakly divergence-free zero-extended current space $\mathcal{J}_0(\Omega_c) := \{\Jvec \in L^2(\Omega_c;\R^3) : \nabla\cdot(\Jvec\mathbf{1}_{\Omega_c}) = 0 \text{ in }\mathcal{D}'(\R^3)\}$ (equivalently $\int_{\Omega_c}\Jvec\cdot\nabla\psi\,dV = 0$ for all $\psi\in C^\infty(\overline{B}_a;\R)$, requiring no boundary smoothness on $\Omega_c$). Then
  \begin{equation}
  \label{eq:L0A_dual}
  \begin{aligned}
  \frac{a^3}{\mu_0}\beps^\top\bQt(-is)\beps = \max_{\Jvec\in\mathcal{J}_0(\Omega_c)}
  \biggl\{&2\int_{\Omega_c}\Avec_{\mathrm{ext}}\cdot\Jvec\,dV \\
  &- \mu_0\int_{\R^3}|\Hvec[\Jvec]|^2\,dV - \frac{1}{s}\int_{\Omega_c}\Jvec^\top\bsigma^{-1}\Jvec\,dV\biggr\},
  \end{aligned}
  \end{equation}
  where $\Hvec[\Jvec](\xvec) := (4\pi)^{-1}\nabla\times\int_{\Omega_c}\Jvec(\yvec)|\xvec-\yvec|^{-1}\,dV_{\yvec}$. Hence $(\bsigma_1,\bS_1) \preceq (\bsigma_2,\bS_2)$ a.e.\ implies $\bQt_1(-is) \preceq \bQt_2(-is)$ for all $s > 0$. Moreover,
  \begin{equation}
  \label{eq:L0A_poisson}
  \bQt(-is) = \frac{2s}{\pi}\int_0^\infty \frac{\Reop\bQt(\omega)}{\omega^2+s^2}\,d\omega \qquad (\forall s > 0).
  \end{equation}
  \end{enumerate}
\item[(B)] \textbf{3D Laterally Periodic MT Cell ($\Omega_{\mathrm{dom}}$, Regime~(I), (II), or~(III)):}
  \begin{enumerate}
  \item[(i)] \emph{Zero array Swift skew and Poynting identity ($\omega > 0$):} The port response $\bZb(\omega)$ is uniquely well-defined and obeys $\overline{Z}_{xx}(\omega)+\overline{Z}_{yy}(\omega)=0$ identically, so $\bWb(\omega)^\top = \bWb(\omega)$, $\bCb(\omega)^\top = \bCb(\omega)$, and for all $\Hvec_0 \in \C^2$,
  \begin{equation}
  \label{eq:L0B_energy}
  \Hvec_0^\dagger\bWb(\omega)\Hvec_0 = \frac{1}{|\T^2|}\int_{\Omega_{\mathrm{dom}}}\Evec^\dagger\bsigma\Evec\,dV + \frac{i\omega\mu_0}{|\T^2|}\left(\int_{\Omega_{\mathrm{dom}}}|\Hvec|^2\,dV + \int_{\Omega_{\mathrm{ins}}}|\Hvec_{\mathrm{ext}}|^2\,dV\right).
  \end{equation}
  \item[(ii)] \emph{$2\times 2$ matrix Stieltjes representation and regime limits:} $\bCb(\omega)$ extends analytically to $\C\setminus i[0,\infty)$ with unique representation
  \begin{equation}
  \label{eq:L0B_stieltjes}
  \bCb(\omega) = \bA_0 + \int_{[0,\infty)}\frac{d\bM(\lambda)}{\lambda+i\omega}, \qquad \bA_0 \in \R^{2\times 2}_{\mathrm{sym}},\; \bA_0 \succeq 0,\; d\bM(\lambda) \succeq 0,
  \end{equation}
  and $\int_{[0,\infty)}(1+\lambda)^{-1}d\bM(\lambda) < \infty$. In Regime~(I), $\bM_0 = 0$ (while $\bCb(-is)\to\infty$ as $s\downarrow 0$). In Regime~(II), the $\lambda=0$ atom is $\bM_0 = (\mu_0\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top)^{-1} \succ 0$. In Regime~(III), $\bM_0 = 0$ and the static limit is exact and conductivity-independent: $\bCb(0) := \lim_{\omega\to 0^+}\bCb(\omega) = \lim_{s\downarrow 0}\bCb(-is) = L\,\bI_2$.
  \item[(iii)] \emph{Laplace-axis ($i\omega = s > 0$) primal--dual principles and overburden shift:} For all $s > 0$ and $\Hvec_0 \in \R^2$,
  \begin{equation}
  \label{eq:L0B_primal}
  \begin{aligned}
  \Hvec_0^\top\bCb(-is)\Hvec_0 = \max_{\evec\in\mathcal{X}_{\mathrm{MT},\R}}
  \biggl\{&2(\overline{\evec}_h(0)\times\Hvec_0)\cdot\zhat - \frac{1}{|\T^2|}\int_{\Omega_{\mathrm{dom}}}|\nabla\times\evec|^2 \\
  &- \frac{1}{|\T^2|}\int_{\Omega_{\mathrm{ins}}}|\nabla\times\evec_{\mathrm{ext}}|^2 - \frac{s\mu_0}{|\T^2|}\int_{\Omega_{\mathrm{dom}}}\evec^\top\bsigma\evec\biggr\}.
  \end{aligned}
  \end{equation}
  When $\bsigma \succeq \sigma_{\min}\bI_3 > 0$ a.e.\ on $\Omega_{\mathrm{dom}}$, define on the active domain $\Omega_{\mathrm{tot}} = \Omega_{\mathrm{dom}}\cup\Omega_{\mathrm{ins}}$ ($\R^3_{\mathrm{per}}$ in Regimes~(I)--(II); $\T^2\times(-\infty,L)$ in Regime~(III), with $\Hvec_h|_{z=L}$ free at the PEC wall) the globally compatible magnetic-field class $\mathcal{H}_{\mathrm{adm}}(\Hvec_0)$ consisting of fields $\Hvec \in H_{\mathrm{loc}}(\mathrm{curl},\Omega_{\mathrm{tot}};\R^3)$ (enforcing tangential continuity across $z=0$, and across $z=D$ in Regime~(II)) with $\nabla\cdot\Hvec = 0$ in $\mathcal{D}'(\Omega_{\mathrm{tot}})$, $\Hvec = \Hvec_0 + \Hvec_{\mathrm{anom}}$ in $\Omega_-$ ($\nabla\times\Hvec_{\mathrm{anom}}=0$, $\Hvec_{\mathrm{anom}}\in L^2(\Omega_-)$), $\Hvec,\nabla\times\Hvec \in L^2(\Omega_{\mathrm{dom}})$ (and in Regime~(II), $\Hvec = \Hvec_{\mathrm{base}}\in L^2(\Omega_{\mathrm{base}})$ with $\nabla\times\Hvec_{\mathrm{base}}=0$, $\overline{\Hvec}_h|_{z=D}=0$). Then
  \begin{equation}
  \label{eq:L0B_dual}
  \begin{aligned}
  \Hvec_0^\top\bCb(-is)\Hvec_0 = \min_{\Hvec\in\mathcal{H}_{\mathrm{adm}}(\Hvec_0)}
  \frac{1}{|\T^2|}\biggl\{&\int_{\Omega_{\mathrm{dom}}}|\Hvec|^2 + \int_{\Omega_{\mathrm{ins}}}|\Hvec_{\mathrm{ext}}|^2 \\
  &+ \frac{1}{s\mu_0}\int_{\Omega_{\mathrm{dom}}}(\nabla\times\Hvec)^\top\bsigma^{-1}(\nabla\times\Hvec)\biggr\}.
  \end{aligned}
  \end{equation}
  Hence $\bsigma_1 \preceq \bsigma_2$ a.e.\ on $\Omega_{\mathrm{dom}}$ implies $\bCb_1(-is) \succeq \bCb_2(-is)$. If $\bsigma \equiv 0$ a.e.\ on $\T^2\times(0,h_0)$, then $\bCb(\omega) = h_0\,\bI_2 + \bCb_{\mathrm{shifted}}(\omega)$ identically, so $\bA_0 \succeq h_0\,\bI_2$; if additionally $\bsigma \succeq \sigma_0\bI_3 > 0$ a.e.\ on $\T^2\times(h_0,h_0+\delta)$ for some $\delta>0$, then $\bA_0 = h_0\,\bI_2$. Moreover,
  \begin{equation}
  \label{eq:L0B_poisson}
  \bCb(-is) = \frac{1}{s}\,\bM_0 + \frac{2s}{\pi}\int_0^\infty \frac{\Reop\bCb(\omega)}{\omega^2+s^2}\,d\omega \qquad (\forall s > 0)
  \end{equation}
  (retaining the Regime-(II) zero-frequency atom $\bM_0$, which contributes zero to $\Reop\bCb(\omega)$).
  \end{enumerate}
\end{enumerate}
\end{masterlemma}

\begin{theorem}[Necessary 3D Stieltjes--Pick Conditions, Galvanic-Immune Phase-Tensor Bounds, and Port-Flux / Spiral Obstructions]
\label{thm:1}
Under the hypotheses of Master Lemma~\ref{lem:master}:
\begin{enumerate}
\item[(a)] \textbf{Multi-frequency necessary matrix Stieltjes--Pick conditions:} For any $N$ frequencies $\omega_1,\dots,\omega_N > 0$, the periodic array-MT response $\bCb(\omega_k)$ obeys $\overline{Z}_{xx}(\omega_k)+\overline{Z}_{yy}(\omega_k)=0$ and the assembled $2N\times 2N$ block Hermitian matrices $\bK^{(0)} := [K^{(0)}_{jk}]_{j,k=1}^N \succeq 0$ and $\bK^{(1)} := [K^{(1)}_{jk}]_{j,k=1}^N \succeq 0$ are positive semidefinite, where
\begin{equation}
\label{eq:thm1_K}
K^{(0)}_{jk} := \frac{i\left(\bCb(\omega_j) - \bCb(\omega_k)^\dagger\right)}{\omega_j+\omega_k}, \qquad
K^{(1)}_{jk} := \frac{\omega_j\bCb(\omega_j) + \omega_k\bCb(\omega_k)^\dagger}{\omega_j+\omega_k}.
\end{equation}
In particular, $\Reop\bWb(\omega) \succeq 0$ and $\Imop\bWb(\omega) \succeq 0$, so every collocated quadratic form $\vvec^\dagger\bWb(\omega)\vvec$ ($\vvec\in\C^2$) has phase in $[0^\circ,90^\circ]$ whenever nonzero (including the signed off-diagonal array impedances $\overline{Z}_{xy}(\omega)=\overline{W}_{22}(\omega)$ and $-\overline{Z}_{yx}(\omega)=\overline{W}_{11}(\omega)$, though not arbitrary cross entries $\overline{Z}_{xx}=-\overline{Z}_{yy}$). Analogously, for any $M$-mode spherical GDS matrix $\mathbf{F}(\omega) := \bQt(\omega)/(i\omega)$, the assembled $MN\times MN$ block Hermitian matrices $\bG := [\bG_{jk}]_{j,k=1}^N \succeq 0$ and $\bH := [\bH_{jk}]_{j,k=1}^N \succeq 0$ are positive semidefinite, where
\begin{equation}
\label{eq:thm1_GH}
\bG_{jk} := \frac{\omega_k\bQt(\omega_j) + \omega_j\bQt(\omega_k)^\dagger}{\omega_j+\omega_k}, \qquad
\bH_{jk} := \frac{\omega_j\mathbf{F}(\omega_j) + \omega_k\mathbf{F}(\omega_k)^\dagger}{\omega_j+\omega_k} = \frac{i\left(\bQt(\omega_k)^\dagger - \bQt(\omega_j)\right)}{\omega_j+\omega_k}.
\end{equation}
\item[(b)] \textbf{Galvanic-distortion-immune necessary spectral condition:} Let $\bZ_{\mathrm{obs}}(\omega) = \mathbf{C}_{\mathrm{gal}}\bZ(\omega)$ with invertible real galvanic distortion $\mathbf{C}_{\mathrm{gal}} \in \mathrm{GL}_2(\R)$, where $\bZ = \bX + i\bY$ ($\det\bX \neq 0$) is either the \emph{canonical horizontally uniform 1D response} of a vertically stratified anisotropic Earth $\bsigma(z) = \bsigma(z)^\top \succeq 0$ a.e.\ obeying Regime~(I), (II), or~(III) (arbitrary depth-varying principal conductivities and strike angles $\theta(z)$; this canonical response is also the unique local response whenever $\bsigma(z)\succeq\sigma_0\bI_3>0$ a.e.\ on some surface layer $(0,\delta)$, whereas an insulating overburden $\bsigma\equiv 0$ on $(0,h)$ admits zero-energy curl-free gradient modes $\delta\Evec = \nabla[\chi(z)g(x,y)]$ that alter local $\Evec_h(x,y,0)$ while leaving $\Hvec$, currents, and $\bZb(\omega)$ invariant) or the laterally periodic array-averaged port impedance $\bZb(\omega)$ of Master Lemma~\ref{lem:master}(B). Then the Caldwell--Bibby--Brown phase tensor $\bPhi := \bX_{\mathrm{obs}}^{-1}\bY_{\mathrm{obs}} = \bX^{-1}\bY$ is similar to a real symmetric positive-semidefinite matrix, which holds if and only if
\begin{equation}
\label{eq:thm1_phi}
\begin{gathered}
\det\bPhi \ge 0, \qquad \tr\bPhi \ge 0, \qquad (\tr\bPhi)^2 \ge 4\det\bPhi, \\
\text{and}\qquad (\tr\bPhi)^2 = 4\det\bPhi \implies \bPhi = \tfrac{1}{2}(\tr\bPhi)\bI_2
\end{gathered}
\end{equation}
(excluding defective Jordan and nilpotent blocks). Equivalently, for $\bPhi \neq 0$ with singular values $\Phi_{\max} \ge \Phi_{\min} \ge 0$ (where $\det\bPhi \ge 0$ guarantees $(\tr\bPhi)^2 + (\Phi_{12}-\Phi_{21})^2 = (\Phi_{\max}+\Phi_{\min})^2 > 0$, so the skew angle $2\beta := \operatorname{atan2}(\Phi_{12}-\Phi_{21},\,\tr\bPhi) \in (-\pi,\pi]$ is uniquely defined),
\begin{equation}
\label{eq:thm1_beta}
\begin{gathered}
\det\bPhi \ge 0, \qquad \cos(2\beta) > 0, \qquad \text{and either} \\
|\sin(2\beta)| < \frac{\Phi_{\max}-\Phi_{\min}}{\Phi_{\max}+\Phi_{\min}} \qquad \text{or} \qquad \bigl(\Phi_{\max} = \Phi_{\min} \;\text{and}\; \beta = 0\bigr)
\end{gathered}
\end{equation}
(i.e.\ $|\sin(2\beta)| \le (\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$ with equality permitted \emph{only} for positive scalar matrices $\bPhi = \lambda\bI_2$, $\lambda > 0$; while $\bPhi = 0$ satisfies \eqref{eq:thm1_phi} trivially with $\beta$ undefined). Violation of \eqref{eq:thm1_phi}--\eqref{eq:thm1_beta} at a single MT station excludes the canonical horizontally uniform response of every passive 1D anisotropic Earth in Regimes~(I)--(III) under arbitrary $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ (as well as every local 1D response when $\bsigma$ is uniformly positive near $z=0$, and any periodic 3D array port), flagging lateral (2D or 3D) inductive heterogeneity---including ``hidden lateral-induction'' states where $\det\bPhi > 0$, $\tr\bPhi > 0$, and both off-diagonal phases lie strictly inside $(0^\circ, 90^\circ)$. (2D TE and 2D anisotropic structures \cite{Parker2010,HeisePous2003} can also violate \eqref{eq:thm1_phi}--\eqref{eq:thm1_beta}.)
\item[(c)] \textbf{Uniform-$\Hvec_0$ port-flux balance and planar DC logarithmic-spiral obstruction:}
  \begin{enumerate}
  \item[(i)] \emph{Global uniform-$\Hvec_0$ port-flux balance:} On any periodic 3D cell, for any chosen integrable surface-trace representative $\Evec_h(\cdot,0)\in L^1(\T^2)$ of the solution class in $\mathcal{X}_{\mathrm{MT}}$, defining the uniform-field port densities $s_{\mathrm{Re}}(\xvec_h) := \Reop[(\Evec_h(\xvec_h,0)\times\Hvec_0^*)\cdot\zhat]$ and $s_{\mathrm{Im}}(\xvec_h) := \Imop[(\Evec_h(\xvec_h,0)\times\Hvec_0^*)\cdot\zhat]$ with negative sets $\Sigma_-^{\mathrm{Re}} := \{s_{\mathrm{Re}}<0\}$ and $\Sigma_-^{\mathrm{Im}} := \{s_{\mathrm{Im}}<0\}$,
  \begin{equation}
  \label{eq:thm1_flux}
  \begin{aligned}
  \int_{\T^2\setminus\Sigma_-^{\mathrm{Re}}} s_{\mathrm{Re}}\,dS &= \int_{\Sigma_-^{\mathrm{Re}}} |s_{\mathrm{Re}}|\,dS + \int_{\Omega_{\mathrm{dom}}}\Evec^\dagger\bsigma\Evec\,dV, \\
  \int_{\T^2\setminus\Sigma_-^{\mathrm{Im}}} s_{\mathrm{Im}}\,dS &= \int_{\Sigma_-^{\mathrm{Im}}} |s_{\mathrm{Im}}|\,dS + \omega\mu_0\left(\int_{\Omega_{\mathrm{dom}}}|\Hvec|^2\,dV + \int_{\Omega_{\mathrm{ins}}}|\Hvec_{\mathrm{ext}}|^2\,dV\right).
  \end{aligned}
  \end{equation}
  (Because $s_{\mathrm{Re}},s_{\mathrm{Im}}$ pair $\Evec_h(\xvec_h,0)$ with the uniform field $\Hvec_0$ rather than the total local field $\Hvec_h = \Hvec_0+\Hvec_{\mathrm{anom}}$, the sets $\Sigma_-^{\mathrm{Re}},\Sigma_-^{\mathrm{Im}}$ need not coincide pointwise with local out-of-quadrant impedance patches; likewise, under an insulating overburden admitting zero-energy gradient modes, the integrated balance \eqref{eq:thm1_flux} holds for every integrable representative while the pointwise negative sets depend on the representative, being uniquely determined whenever $\bsigma\succeq\sigma_0\bI_3>0$ near $z=0$.)
  \item[(ii)] \emph{Planar DC logarithmic-spiral contrast obstruction:} Building directly on the externally neutral spiral rotator of Cherkaev \& Pruss \cite{CherkaevPruss2013}, for \emph{every} local conductivity-contrast ratio $\kappa = \sigma_{\max}/\sigma_{\min} > 1$ (arbitrarily close to $1$), the planar 2D DC annular spiral rotator ($R/r_0 = \exp(\pi\frac{\kappa+1}{\kappa-1})$ in uniform host $\sigma_g\bI_2$) produces zero exterior potential perturbation and exact interior electric-field reversal $\Evec_{\mathrm{core}} = -\alpha\Evec_0$ with amplified magnitude
  \begin{equation}
  \label{eq:thm1_alpha}
  \alpha = \left(\frac{R}{r_0}\right)^{1-\frac{2\sqrt{\kappa}}{\kappa+1}} = \left(\frac{r_0}{R}\right)^{\frac{2\sqrt{\kappa}}{\kappa+1}-1} = \exp\!\left(\pi\frac{\sqrt{\kappa}-1}{\sqrt{\kappa}+1}\right) > 1.
  \end{equation}
  By rank-1 lamination \cite{Milton2002}, the anisotropic annulus can be homogenized from two isotropic phases of contrast $\kappa_{\mathrm{iso}} = \sigma_{\max}/\sigma_{\min} > 1$ yielding effective tensor contrast $\kappa_{\mathrm{eff}} = (\kappa_{\mathrm{iso}}+1)^2/(4\kappa_{\mathrm{iso}}) > 1$, provided the core and exterior carry the geometric-mean conductivity $\sigma_g = \sqrt{\sigma_{\min}\sigma_{\max}}$. Thus no local contrast threshold $\kappa_c > 1$ prevents complete electric-field sign reversal in planar steady conduction; the finite-frequency 3D MQS realization of PROQ and negative uniform-$\Hvec_0$ port flux ($s_{\mathrm{Re}} < 0$) is demonstrated directly in Section~\ref{sec:numerics}.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact 3D Multi-Mode Burial-Depth Ceiling and Global Tangential-Conductance Floor]
\label{thm:2}
Under Master Lemma~\ref{lem:master}:
\begin{enumerate}
\item[(a)] \textbf{3D spherical multi-mode burial-depth / ice-shell thickness ceiling:} With $\supp\bsigma \subseteq \overline{B_{r_{\max}}} \subseteq \overline{B_a}$, $N$ frequencies $\omega_1,\dots,\omega_N > 0$, stacked block $\qvec := [\bQt(\omega_1);\dots;\bQt(\omega_N)]$, and $\bG$ from \eqref{eq:thm1_GH}:
\begin{equation}
\label{eq:thm2_depth_block}
\begin{pmatrix} \bQ_\infty(r_{\max}) & \qvec^\dagger \\ \qvec & \bG \end{pmatrix}
\succeq \begin{pmatrix} \bM_{\mathrm{tot}} & \qvec^\dagger \\ \qvec & \bG \end{pmatrix} \succeq 0,
\qquad \text{hence} \qquad
\bQ_\infty(r_{\max}) \succeq \bM_{\mathrm{tot}} \succeq \qvec^\dagger \bG^+ \qvec,
\end{equation}
where $\bG^+$ is the Moore--Penrose pseudoinverse (for physically generated responses, $\ran\qvec \subseteq \ran\bG$ holds automatically from the augmented PSD block; for empirical data, $\bG \succeq 0$ and $\ran\qvec \subseteq \ran\bG$ are necessary feasibility conditions). At $N=1$ and any mode $(\ell,m)$ with $\Reop Q_{\ell m,\ell m}(\omega) > 0$, the actual shallowest conductor depth $h_{\mathrm{cond}} := a - r_{\max}$ obeys the burial-depth ceiling
\begin{equation}
\label{eq:thm2_depth_scalar}
h_{\mathrm{cond}} := a - r_{\max} \le h_{\max}^{(1)} := a\left[1 - \left(\frac{\ell+1}{\ell}\frac{|Q_{\ell m,\ell m}(\omega)|^2}{\Reop Q_{\ell m,\ell m}(\omega)}\right)^{\frac{1}{2\ell+1}}\right].
\end{equation}
For any target mode $\alpha = (\ell,m)\in\mathcal{I}$, partition the $NM$ stacked rows of $\qvec$ and $\bG$ into $\mathcal{R}_\alpha := \{(j,\alpha): j=1,\dots,N\}$ and its complement $\mathcal{R}_{\setminus\alpha}$ (the remaining $N(M-1)$ frequency--mode rows). Whenever $\bG \succ 0$, block-Schur elimination yields
\begin{equation}
\label{eq:thm2_strict_schur}
\left(\qvec^\dagger\bG^{-1}\qvec\right)_{\alpha\alpha} = \qvec_{\mathcal{R}_\alpha,\alpha}^\dagger\bG_{\mathcal{R}_\alpha,\mathcal{R}_\alpha}^{-1}\qvec_{\mathcal{R}_\alpha,\alpha} + \mathbf{r}_\alpha^\dagger\mathbf{S}_{\setminus\alpha}^{-1}\mathbf{r}_\alpha,
\end{equation}
where
\[
\begin{aligned}
\mathbf{S}_{\setminus\alpha} &:= \bG_{\mathcal{R}_{\setminus\alpha},\mathcal{R}_{\setminus\alpha}} - \bG_{\mathcal{R}_{\setminus\alpha},\mathcal{R}_\alpha}\bG_{\mathcal{R}_\alpha,\mathcal{R}_\alpha}^{-1}\bG_{\mathcal{R}_\alpha,\mathcal{R}_{\setminus\alpha}} \succ 0, \\
\mathbf{r}_\alpha &:= \qvec_{\mathcal{R}_{\setminus\alpha},\alpha} - \bG_{\mathcal{R}_{\setminus\alpha},\mathcal{R}_\alpha}\bG_{\mathcal{R}_\alpha,\mathcal{R}_\alpha}^{-1}\qvec_{\mathcal{R}_\alpha,\alpha}.
\end{aligned}
\]
Thus when $\bG \succ 0$, multi-mode coupling strictly increases the conditional diagonal lower bound on $(\bM_{\mathrm{tot}})_{\alpha\alpha}$ if and only if $\mathbf{r}_\alpha \neq 0$ (which at single frequency $N=1$ reduces to $\Imop(Q_{\ell m,\ell m}(\omega)^*\widetilde{Q}_{\ell m,\ell'm'}(\omega)) \neq 0$ for some coupled mode $(\ell',m')\neq(\ell,m)$). In general (including singular $\bG$ and $N > 1$), let $\mathcal{H}_{\mathrm{act}} := \bigoplus_{k\in\mathcal{K}}\operatorname{ran}\bM_k$ denote the external $\ell^2$-orthogonal direct sum of the nonzero subspaces $\operatorname{ran}\bM_k \subseteq \C^M$ (of dimension $d_{\mathrm{act}} := \sum_{k\in\mathcal{K}}\operatorname{rank}\bM_k \in \{0,1,\dots\}\cup\{\infty\}$), and define the frequency--mode feature vectors $\mathbf{u}_{j,\beta} := \bigl(\phi_j(\tau_k)^*\bM_k^{1/2}\evec_\beta\bigr)_{k\in\mathcal{K}} \in \mathcal{H}_{\mathrm{act}}$ for $j\in\{1,\dots,N\}$ and $\beta\in\mathcal{I}$, where $\phi_j(\tau) := i\omega_j\tau/(1+i\omega_j\tau)$ and $\{\evec_\beta\}_{\beta\in\mathcal{I}}$ is the standard basis of $\C^M$. For any candidate support radius $r_* \in [0,a]$ feasible for the single-mode diagonal constraints, the full matrix inequality $\bQ_\infty(r)\succeq\qvec^\dagger\bG^+\qvec$ strictly tightens the inferred minimum support radius above $r_*$ \emph{if and only if} $\lambda_{\min}(\bQ_\infty(r_*) - \qvec^\dagger\bG^+\qvec) < 0$. In particular, when the $N$ single-mode feature vectors $\{\mathbf{u}_{j,\alpha}\}_{j=1}^N$ of rows $\mathcal{R}_\alpha$ already span $\mathcal{H}_{\mathrm{act}}$ (requiring $d_{\mathrm{act}} \le N$), the single-mode bound already saturates $(\bM_{\mathrm{tot}})_{\alpha\alpha}$, the joint bound equals $\bM_{\mathrm{tot}}$, and $\operatorname{rank}\bG = d_{\mathrm{act}} \le N$: thus $\bG$ is singular whenever $M > 1$ or $d_{\mathrm{act}} < N$ (e.g.\ a uniform surface sheet with $d_{\mathrm{act}}=1$ observed on $M=1$ dipole at $N\ge 2$ distinct frequencies, or vacuum $d_{\mathrm{act}}=0$), and is invertible ($\bG \succ 0$) \emph{if and only if} $M = 1$ and $d_{\mathrm{act}} = N$ (e.g.\ a uniform surface sheet observed on $M=1$ dipole at $N=1$ frequency, or a two-atom scalar measure at $N=2$ distinct frequencies). Remark~\ref{rem:thm2_examples} illustrates each coupling and saturation regime explicitly.
\item[(b)] \textbf{3D spherical global tangential-conductance floor and depth--conductance trade-off:} Let $\bL_1 := \lim_{\omega\to 0}\bQt(\omega)/(i\omega) = \int_{(0,\infty)}\tau\,d\mathcal{M}(\tau) \succeq 0$, $\fvec := [\mathbf{F}(\omega_1);\dots;\mathbf{F}(\omega_N)]$, and $\bH$ from \eqref{eq:thm1_GH}. Then
\begin{equation}
\label{eq:thm2_L1}
\begin{pmatrix} \bL_1 & \fvec^\dagger \\ \fvec & \bH \end{pmatrix} \succeq 0, \qquad \text{hence} \qquad \bL_1 \succeq \fvec^\dagger \bH^+ \fvec
\end{equation}
(with $\ran\fvec \subseteq \ran\bH$ automatic for physical data). Defining $\bar{\sigma}_\perp(r) := \frac{1}{4\pi}\int_{S^2}\frac{1}{2}\tr_\perp\bsigma(r,\rhat)\,d\Omega$, $\bar{\sigma}_{\varphi\varphi}(r) := \frac{1}{4\pi}\int_{S^2}\sigma_{\varphi\varphi}(r,\rhat)\,d\Omega$, $\bar{S}_{\mathrm{surf}} := \frac{1}{4\pi}\int_{S^2}\frac{1}{2}\tr_\perp\bS_{\mathrm{surf}}\,d\Omega$ (present only when $r_{\max}=a$, else $0$),
the radially weighted conductance $\mathcal{S}_{2\ell}[\bsigma,\bS_{\mathrm{surf}}] := \frac{1}{4\pi a^2}\int_{B_a}(r/a)^{2\ell}\frac{1}{2}\tr_\perp\bsigma\,dV + \bar{S}_{\mathrm{surf}} = \int_0^{r_{\max}}(r/a)^{2\ell+2}\bar{\sigma}_\perp(r)\,dr + \bar{S}_{\mathrm{surf}}$,
the radial-mean conductance $\bar{S}_{\mathrm{rad}} := \int_0^{r_{\max}}\bar{\sigma}_\perp(r)\,dr + \bar{S}_{\mathrm{surf}}$, and the volume-normalized conductance $\bar{S}_{\mathrm{vol}} := \frac{1}{4\pi a^2}\int_{B_a}\frac{1}{2}\tr_\perp\bsigma\,dV + \bar{S}_{\mathrm{surf}}$, summing over all $2\ell+1$ modes of degree $\ell$ yields (with $r_{\max} > 0$ when dividing by $(r_{\max}/a)^{2\ell}$; if $r_{\max}=0$, $\bQt\equiv 0$ trivially)
\begin{equation}
\label{eq:thm2_cond}
\begin{aligned}
\left(\frac{r_{\max}}{a}\right)^{2\ell+2}\bar{S}_{\mathrm{rad}} &\ge \mathcal{S}_{2\ell}[\bsigma,\bS_{\mathrm{surf}}] \ge \frac{\ell+1}{\mu_0\ell a}\tr_\ell(\bL_1) \ge \frac{\ell+1}{\mu_0\ell a}\tr_\ell\!\left(\fvec^\dagger\bH^+\fvec\right), \\
\bar{S}_{\mathrm{vol}} &\ge \left(\frac{a}{r_{\max}}\right)^{2\ell}\mathcal{S}_{2\ell}[\bsigma,\bS_{\mathrm{surf}}].
\end{aligned}
\end{equation}
For single-mode zonal dipole observations $Q_{10}(\omega) = \frac{1}{2}A\,e^{i\phi}$ ($0 < A < 1$, $\Imop Q_{10}(\omega) > 0$) and $\bar{S}_{\mathrm{surf},\varphi\varphi} := \frac{1}{4\pi}\int_{S^2}S_{\mathrm{surf},\varphi\varphi}\,d\Omega$,
\begin{equation}
\label{eq:thm2_zonal}
\begin{aligned}
\mathcal{S}_{10}[\bsigma,\bS_{\mathrm{surf}}] &:= \frac{3}{8\pi a^2}\!\int_{B_a}\!\left(\frac{r}{a}\right)^2\!\sin^2\theta\,\sigma_{\varphi\varphi}\,dV + \frac{3}{8\pi}\!\int_{S^2}\!\sin^2\theta\,S_{\mathrm{surf},\varphi\varphi}\,d\Omega \\
&\ge \frac{6}{\mu_0 a}\frac{|Q_{10}(\omega)|^2}{\omega\Imop Q_{10}(\omega)} = \frac{3A}{\mu_0 a\omega\sin\phi} \ge \frac{3A}{\mu_0 a\omega\sqrt{1-A^2}}, \\
\int_0^{r_{\max}}\left(\frac{r}{a}\right)^4\bar{\sigma}_{\varphi\varphi}(r)\,dr + \bar{S}_{\mathrm{surf},\varphi\varphi} &\ge \frac{2}{3}\mathcal{S}_{10}[\bsigma,\bS_{\mathrm{surf}}] \\
&\ge \frac{4}{\mu_0 a}\frac{|Q_{10}(\omega)|^2}{\omega\Imop Q_{10}(\omega)} \ge \frac{2A}{\mu_0 a\omega\sqrt{1-A^2}},
\end{aligned}
\end{equation}
where the final phase-free conductance floor follows from $\cos\phi \ge A$ (imposed by $r_{\max} \le a$). The augmented PSD constraints and Moore--Penrose Schur inequalities in \eqref{eq:thm2_depth_block}--\eqref{eq:thm2_cond} and \eqref{eq:thm2_zonal} are approached arbitrarily closely within $L^\infty(B_a)$ by thin high-conductivity shells of radius $r_0 = r_{\max}$ and conductance $S > 0$ (and attained simultaneously in the enlarged Radon-measure thin-shell class, including $r_0 = a$ surface sheets where $\cos\phi=A$ saturates the phase-free conductance floor; note that for $N > 1$, a single uniform thin shell has $\operatorname{rank}\bG,\operatorname{rank}\bH \le M < NM$, so saturation holds in the Moore--Penrose / augmented-PSD sense rather than via ordinary inverses); the $2/3$ factor in \eqref{eq:thm2_zonal} is approached in the limit of thin conducting bands concentrated near $\theta = \pi/2$.
\item[(c)] \textbf{3D periodic MT matrix $h_{\max}$ and $S_{\min}$:} Under Master Lemma~\ref{lem:master}(B) with $\bK^{(0)},\bK^{(1)}$ from \eqref{eq:thm1_K}: if $\bsigma \equiv 0$ a.e.\ on $\T^2\times(0,h_0)$, then $\bK^{(1)} \succeq \mathbf{1}\mathbf{1}^\top \otimes \bA_0 \succeq \mathbf{1}\mathbf{1}^\top\otimes h_0\bI_2$ unconditionally (including singular $N>1$ thin-sheet matrices $\bK^{(1)} = \mathbf{1}\mathbf{1}^\top\otimes h_0\bI_2$ and the zero-depth case $\bK^{(1)}=0$), and whenever $\bK^{(1)} \succ 0$,
\begin{equation}
\label{eq:thm2_mt_depth}
h_0\,\bI_2 \preceq \bA_0 \preceq \left(\sum_{j,k=1}^N \big[(\bK^{(1)})^{-1}\big]_{jk}\right)^{-1} \qquad \big(\text{at }N=1:\; h_0\,\bI_2 \preceq \Reop\bCb(\omega)\big).
\end{equation}
In Regime~(II), with $\overline{\bS}_{\mathrm{arith}} := |\T^2|^{-1}\int_{\Omega_D}\bsigma_{hh}\,dV$ and $\evec_0 := [\omega_1^{-1}\bI_2;\dots;\omega_N^{-1}\bI_2]$ (with $\ran\evec_0 \subseteq \ran\bK^{(0)}$ automatic for physical data),
\begin{equation}
\label{eq:thm2_mt_cond}
\begin{aligned}
\bK^{(0)} \succeq \evec_0\bM_0\evec_0^\top &\implies \overline{\bS}_{\mathrm{arith}} \succeq \bS_{\mathrm{eff}}^{\mathrm{DC}} = \bR^\top(\mu_0\bM_0)^{-1}\bR \succeq \frac{1}{\mu_0}\bR^\top\!\left(\evec_0^\top (\bK^{(0)})^+\evec_0\right)\bR \\
&\qquad \big(\text{at }N=1,\;\Reop\bWb\succ 0:\; \bS_{\mathrm{eff}}^{\mathrm{DC}} \succeq \bR^\top(\Reop\bWb(\omega))^{-1}\bR\big),
\end{aligned}
\end{equation}
where the augmented-PSD and Moore--Penrose inequalities are approached arbitrarily closely within $L^\infty$ (and attained simultaneously in the sheet-measure class) by a uniform thin horizontal sheet at depth $h_0$ (noting that for $N > 1$, $\bK^{(1)}$ is rank-2 singular and $\bK^{(1)}=0$ at $h_0=0$, so \eqref{eq:thm2_mt_depth} applies in the ordinary-inverse form only when $\bK^{(1)}\succ 0$).
\end{enumerate}
\end{theorem}

\begin{remark}[Worked 3D coupling and saturation regimes for Theorem~\ref{thm:2}(a)]
\label{rem:thm2_examples}
Even under single-mode spanning saturation ($\operatorname{span}\{\mathbf{u}_{j,\alpha}\}_{j=1}^N = \mathcal{H}_{\mathrm{act}}$), strict tightening of $r_{\max}$ is neither guaranteed nor ruled out by $(\bM_{\mathrm{tot}})_{\alpha\alpha} < Q_{\infty,\alpha\alpha}(r_{\max})$ alone (complete derivations in Step~2.1):
\begin{enumerate}
\item[(i)] \emph{Physical $45^\circ$-tilted rank-1 surface sheet:} For a vacuum interior bearing $\bS = S_0\phihat'\phihat'^\top$ about symmetry axis $\uvec = (\xhat+\zhat)/\sqrt{2}$, observing only the uncoupled $(x,y)$ dipole pair gives $\bQt(\omega) = \operatorname{diag}(\frac{1}{4},0)\frac{i\omega\tau}{1+i\omega\tau}$ ($M_{xx} = \frac{1}{4} < \frac{1}{2}$, yet single-mode and joint bounds both yield $r_{\max}/a \ge 2^{-1/3}$); by contrast, observing the coupled $(x,z)$ dipole pair of the same sheet gives $\bQt(\omega) = \frac{1}{2}\vvec_+\vvec_+^\top\frac{i\omega\tau}{1+i\omega\tau}$ ($\vvec_+ = (1,1)^\top/\sqrt{2}$, $\lambda_{\max}(\bM_{\mathrm{tot}}) = \frac{1}{2}$, tightening $r_{\max}/a$ from $2^{-1/3}$ to $1$).
\item[(ii)] \emph{Two-atom $2\times 2$ spectral measures (zero vs.\ strict tightening):} Two distinct-phase dipole atoms $\bM_\pm = 0.2\,\vvec_\pm\vvec_\pm^\top$ ($\vvec_\pm = (1,\pm 1)^\top/\sqrt{2}$, $\tau_+ \neq \tau_-$) observed at $N \ge 2$ distinct frequencies produce nontrivial off-diagonal phase coupling with $\operatorname{rank}\bG = 2 < 2N$, $\bM_{\mathrm{tot}} = 0.2\,\bI_2$, and zero radius improvement (whereas at $N=1$, single-mode rows do not span both atoms, so e.g.\ at $\omega=1,\tau_+=1,\tau_-=2$ the single-mode bound is $\frac{5}{26}\approx 0.1923 < 0.2$ while the $2\times 2$ joint bound recovers $0.2\,\bI_2$ and strictly improves $r_{\max}$). By contrast, the two-atom $30^\circ/60^\circ$ dipole sum $\bM_1 = 0.2\nvec_1\nvec_1^\top$, $\bM_2 = 0.2\nvec_2\nvec_2^\top$ ($\nvec_1=(\cos 30^\circ,\sin 30^\circ)^\top$, $\nvec_2=(\cos 60^\circ,\sin 60^\circ)^\top$, $\tau_1\neq\tau_2$, observed at $N\ge 2$ distinct frequencies so single-mode rows saturate $(\bM_{\mathrm{tot}})_{11}=0.2$) has $\lambda_{\max}(\bM_{\mathrm{tot}}) = \frac{2+\sqrt{3}}{10} \approx 0.3732$, triggering $\lambda_{\min}(\bQ_\infty(r_*) - \qvec^\dagger\bG^+\qvec) < 0$.
\item[(iii)] \emph{Same-phase higher-degree tightening ($\mathbf{r}_\alpha = 0$):} Conversely, even when $\mathbf{r}_\alpha = 0$---such as same-phase zonal coupling $\widetilde{Q}_{20,10} = 2(d/a)\widetilde{Q}_{10,10}$ (abbreviated $\widetilde{Q}_{21}$) at $N=1$---the off-diagonal and higher-degree entries of $\qvec^\dagger\bG^+\qvec$ can still violate $\bQ_\infty(r_*)\succeq\qvec^\dagger\bG^+\qvec$ and strictly tighten the joint feasible ceiling.
\end{enumerate}
\end{remark}

\begin{theorem}[Non-Perturbative 3D Price--Ashour Ocean--Continent Thin-Sheet Screening Sandwich]
\label{thm:3}
Let a spherical planet $B_a$ have arbitrary 3D anisotropic mantle conductivity $\bsigma_m \in L^\infty(B_a;\R^{3\times 3}_{\mathrm{sym}})$, $\bsigma_m \succeq 0$, overlain on $\Gamma = S^2_a$ by an arbitrary 3D heterogeneous anisotropic surface ocean--continent sheet $\bS_{\mathrm{surf}} \in L^\infty(\Gamma;\mathrm{Sym}_+(T\Gamma))$ ($\bS_{\mathrm{surf}} = 0$ on continents permitted).
\begin{enumerate}
\item[(a)] \textbf{Weighted-space surface admittance and symmetric Cayley transform:} At every Laplace frequency $i\omega = s > 0$, the uniform compact-operator estimate $0 \preceq \bQt(-is) \preceq \theta_s\,\bQ_\infty(a)$ ($\theta_s := \frac{s\|\mathcal{S}\|}{1+s\|\mathcal{S}\|} < 1$) makes the external surface admittance $\bY_{\mathrm{ext}}(-is)$ (mapping $\Evec_t^{\mathrm{tor}}(a) \mapsto \rhat\times\Hvec_t(a^+)$, equivalently $-\Evec_t^{\mathrm{tor}}(a) \mapsto -\rhat\times\Hvec_t(a^+)$) a bounded, symmetric, coercive isomorphism $\bY_{\mathrm{ext}}(-is) : \mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma) \to \mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$---equivalently a densely defined positive self-adjoint operator on the closed toroidal subspace $\mathcal{H}_{\mathrm{tor}}(\Gamma) \subsetneq L^2_t(\Gamma)$ with form domain $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ from \eqref{eq:Hhalf_tor}---satisfying the exact weighted symmetric Cayley transform
\begin{equation}
\label{eq:thm3_cayley}
\bY_{\mathrm{ext}}(-is) = \frac{1}{s\mu_0 a}\,\bD_{\sqrt{\ell(\ell+1)}}\!\left[\bD_{2\ell+1}^{1/2}\left(\bI+\bQt(-is)\right)^{-1}\bD_{2\ell+1}^{1/2} - \bD_{\ell+1}\right]^{-1}\!\bD_{\sqrt{\ell(\ell+1)}}.
\end{equation}
On any finite mode set $\mathcal{I}$ (with complement $\mathcal{J} := \mathcal{I}^c$) and any real frequency $\omega > 0$ (with $s \mapsto i\omega$), both $\bI+\bQt_{\mathcal{I}\mathcal{I}}(\omega)$ and $\bD_\ell - \bD_{\ell+1}\bQt_{\mathcal{I}\mathcal{I}}(\omega)$ are strictly invertible, so \eqref{eq:thm3_cayley} applied to $\bQt_{\mathcal{I}\mathcal{I}}(\omega)$ is well-defined algebraically. On the Laplace axis $s > 0$, writing $\bY := \bY_{\mathrm{ext}}(-is)$ and $\bD_{\mathrm{ext}} := \operatorname{diag}(\frac{\ell}{s\mu_0 a})$, block elimination of $\mathcal{J}$ on $\mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})}\oplus(\mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})})^\perp$ (with $\beps_{\mathcal{J}}=0$) identifies \eqref{eq:thm3_cayley} applied to the truncated block $\bQt_{\mathcal{I}\mathcal{I}}(-is)$ with the effective eliminated admittance
\begin{equation}
\label{eq:thm3_schur_eff}
\bY_{\mathrm{eff},\mathcal{I}}(-is) = \bY_{\mathcal{I}\mathcal{I}} - \bY_{\mathcal{I}\mathcal{J}}\left(\bY_{\mathcal{J}\mathcal{J}}+\bD_{\mathrm{ext},\mathcal{J}}\right)^{-1}\bY_{\mathcal{J}\mathcal{I}} = \operatorname{Schur}_{\mathcal{J}}\!\left(\bY+\bD_{\mathrm{ext}}\right) - \bD_{\mathrm{ext},\mathcal{I}} \;\preceq\; \bY_{\mathcal{I}\mathcal{I}},
\end{equation}
which coincides with the principal restriction $\bY_{\mathcal{I}\mathcal{I}} = \bY_{\mathrm{ext}}(-is)|_{\mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})}}$ whenever modes in $\mathcal{I}$ decouple from $\mathcal{J}$ (e.g.\ in vacuum $\bQt=0$, $\operatorname{Schur}_{\mathcal{J}}(\bY+\bD_{\mathrm{ext}}) - \bD_{\mathrm{ext},\mathcal{I}} = \operatorname{diag}(\frac{2\ell+1}{s\mu_0 a} - \frac{\ell}{s\mu_0 a}) = \operatorname{diag}(\frac{\ell+1}{s\mu_0 a})$). For a uniform shell $S$ at $r=a$ over vacuum, $Y_{\mathrm{ext},\ell}(-is) = \frac{\ell+1}{s\mu_0 a} + S$.
\item[(b)] \textbf{Non-perturbative 3D ocean--mantle Schur screening sandwich ($\forall s > 0$):} Define on $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ the quadratic forms corresponding to the galvanically shorted isolated-ocean conductance $\bS_{\mathrm{eff}}^{\mathrm{ocean}} := \bY_{\mathrm{ext}}^{\mathrm{ocean+vac}}(-is) - \operatorname{diag}(\frac{\ell+1}{s\mu_0 a})$, the pure toroidal projection $[\mathcal{S}_{\mathrm{ocean}}^{\mathrm{tor,tor}}]_{\alpha\beta} := \int_{S^2}\That_\alpha^\top\bS_{\mathrm{surf}}\That_\beta\,d\Omega$, the isolated-mantle external admittance $\bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is)$ ($\bS_{\mathrm{surf}}=0$), and the poloidal-clamped mantle admittance $\mathcal{Y}_{\mathrm{mantle}}^{\mathrm{tor,tor}}(-is)$ ($\Evec_t^{\mathrm{pol}}|_\Gamma=0$). Then in the quadratic-form sense on $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$---and hence for every finite principal restriction $\bY_{\mathrm{ext}}^{(L)}(-is) := \bY_{\mathrm{ext}}(-is)|_{\mathcal{H}_{\mathrm{tor}}^{(L)}}$:
\begin{equation}
\label{eq:thm3_sandwich}
\bS_{\mathrm{eff}}^{\mathrm{ocean}} + \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is) \;\preceq\; \bY_{\mathrm{ext}}^{\mathrm{tot}}(-is) \;\preceq\; \mathcal{S}_{\mathrm{ocean}}^{\mathrm{tor,tor}} + \mathcal{Y}_{\mathrm{mantle}}^{\mathrm{tor,tor}}(-is) \qquad (\forall s > 0).
\end{equation}
Equality holds on a mode $\Evec_t^{\mathrm{tor}}\in\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ in the lower bound if and only if the constituent ocean and mantle functionals admit a common minimizing sequence $\{\phi_{s,n}\}\subset C^\infty(\Gamma;\R)$ (in particular, equality can occur even for heterogeneous sheets when an insulating outer mantle decouples surface poloidal potentials, or---for a radial isotropic mantle, where $\phi_s \equiv 0$ minimizes $q_{\mathrm{mantle},s}$---whenever $\nabla_\Gamma\cdot(\bS_{\mathrm{surf}}\Evec_t^{\mathrm{tor}}) = 0$, as for an axisymmetric scalar sheet $S(\theta)$ excited by zonal $\That_{10}$). (Observe the distinction among three finite-dimensional objects on $\mathcal{I} = \{\ell\le L\}$: the principal restriction $\bY_{\mathrm{ext}}^{(L)}$ enforces $\evec_{\mathcal{J}}=0$ and preserves \eqref{eq:thm3_sandwich} directly; applying \eqref{eq:thm3_cayley} to the truncated block $\bQt_{\mathcal{I}\mathcal{I}}(-is)$ yields $\bY_{\mathrm{eff},\mathcal{I}}(-is) = \bY_{\mathrm{ext}}^{(L)} - \bY_{\mathcal{I}\mathcal{J}}(\bY_{\mathcal{J}\mathcal{J}}+\bD_{\mathrm{ext},\mathcal{J}})^{-1}\bY_{\mathcal{J}\mathcal{I}}$ via \eqref{eq:thm3_schur_eff} under $\beps_{\mathcal{J}}=0$; and for any conforming finite-$L$ Galerkin discretization on $\mathbf{V}_h \subset H(\mathrm{curl},B_a;\R)$ whose tangential trace space on $\Gamma$ is $\mathcal{H}_{\mathrm{tor}}^{(L)} \oplus \nabla_\Gamma\Phi_h$ for a shared discrete surface-potential space $\Phi_h \subseteq H^1(\Gamma;\R)$ admitting compatible curl-free interior lifts $\nabla\tilde{\phi}_h\in\mathbf{V}_h$, its discrete admittance $\bY_{\mathrm{ext},h}^{\mathrm{tot}}(-is)$ obeys the discrete analogue of \eqref{eq:thm3_sandwich} identically on $\mathcal{H}_{\mathrm{tor}}^{(L)}$ with discrete shorted ocean conductance $\bS_{\mathrm{eff},h}^{\mathrm{ocean}} := \bY_{\mathrm{ext},h}^{\mathrm{ocean+vac}}(-is) - \bY_{\mathrm{ext},h}^{\mathrm{vac}}(-is)$, which coincides with subtracting the exact continuum vacuum admittance $\operatorname{diag}(\frac{\ell+1}{s\mu_0 a})$ whenever $\mathbf{V}_h$ contains the exact radial vacuum-harmonic toroidal basis functions $(r/a)^\ell\That_{\ell m}$.)
\item[(c)] \textbf{1D-mantle coast-effect enclosure, measurable rigidity, and percolation characterization:} Whenever $\bsigma_m = \sigma_m(r)\bI_3$ is radially symmetric isotropic, $\mathcal{Y}_{\mathrm{mantle}}^{\mathrm{tor,tor}}(-is) = \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is)$ identically, yielding the mantle-parameter-free coast-effect anomaly enclosure
\begin{equation}
\label{eq:thm3_1dmantle}
0 \;\preceq\; \bY_{\mathrm{ext}}^{\mathrm{tot}}(-is) - \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is) - \bS_{\mathrm{eff}}^{\mathrm{ocean}} \;\preceq\; \Delta\bS_{\mathrm{coast}} := \mathcal{S}_{\mathrm{ocean}}^{\mathrm{tor,tor}} - \bS_{\mathrm{eff}}^{\mathrm{ocean}},
\end{equation}
and two-sided sub-oceanic mantle resolution bounds $\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is) - \mathcal{S}_{\mathrm{ocean}}^{\mathrm{tor,tor}} \preceq \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is) \preceq \bY_{\mathrm{ext}}^{\mathrm{tot}}(-is) - \bS_{\mathrm{eff}}^{\mathrm{ocean}}$. For any $\bS_{\mathrm{surf}}\in L^\infty(\Gamma;\mathrm{Sym}_+(T\Gamma))$, $\Delta\bS_{\mathrm{coast}} = 0$ on $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ if and only if $\bS_{\mathrm{surf}} = S_0\bI_t$ is constant isotropic a.e.\ on $\Gamma$. Moreover, for any $\Evec_t^{\mathrm{tor}}\in\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$, $\evec^\top\bS_{\mathrm{eff}}^{\mathrm{ocean}}\evec > 0$ if and only if there exists a weakly divergence-free surface current $\mathbf{K}\in L^2_t(\Gamma)$ ($\nabla_\Gamma\cdot\mathbf{K}=0$) of finite complementary ohmic energy $\int_\Gamma \mathbf{K}^\top\bS_{\mathrm{surf}}^+\mathbf{K}\,dS < \infty$ ($\mathbf{K}\in\ran\bS_{\mathrm{surf}}$ a.e.) with $\int_\Gamma \Evec_t^{\mathrm{tor}}\cdot\mathbf{K}\,dS \neq 0$. Whenever $\bS_{\mathrm{surf}}$ is uniformly elliptic on its conducting support $\Omega_{\mathrm{oc}}\subseteq\Gamma$ ($\bS_{\mathrm{surf}} \succeq S_0\bI_t$ a.e.\ on $\Omega_{\mathrm{oc}}$ for some constant $S_0 > 0$, with $\bS_{\mathrm{surf}} = 0$ a.e.\ on $\Gamma\setminus\Omega_{\mathrm{oc}}$), this holds iff $\Omega_{\mathrm{oc}}$ supports a nonzero $L^2$ divergence-free current loop coupling to $\Evec_t^{\mathrm{tor}}$ (note that isotropy alone without a uniform lower bound $S_0>0$ does not suffice, as conductance pinching to zero along a strait can force $\int_\Gamma |\mathbf{K}|^2/S\,dS = \infty$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact 3D Broadband Causal Induction Sum Rules]
\label{thm:4}
Under Master Lemma~\ref{lem:master}:
\begin{enumerate}
\item[(a)] \textbf{Conductivity-independent planetary broadband heating / quadrature sum rule:} For $\supp\bsigma \subseteq \overline{B_{r_{\max}}} \subseteq \overline{B_a}$,
\begin{equation}
\label{eq:thm4_heat}
\frac{2}{\pi}\int_0^\infty \Imop\bQt(\omega)\,\frac{d\omega}{\omega} = \bM_{\mathrm{tot}} \;\preceq\; \bQ_\infty(r_{\max}) = \operatorname{diag}\!\left(\frac{\ell}{\ell+1}\left(\frac{r_{\max}}{a}\right)^{2\ell+1}\right),
\end{equation}
with exact equality $\bM_{\mathrm{tot}} = \bQ_\infty(r_{\max})$ whenever $\bsigma(\xvec) \succeq \sigma_0\bI_3 > 0$ on a shell $r_{\max}-\delta < r < r_{\max}$ (or on a uniformly conducting surface thin sheet $\bS_{\mathrm{surf}} \succeq S_0\bI_t > 0$ at $r_{\max}=a$), independently of conductivity magnitude or internal 3D heterogeneity.
\item[(b)] \textbf{3D heterogeneity-suppression sum rule:} For every spherical harmonic degree $\ell \ge 1$,
\begin{equation}
\label{eq:thm4_het}
\frac{2}{\pi}\int_0^\infty \frac{\Reop\bQt(\omega)}{\omega^2}\,d\omega = \bL_1, \qquad
\frac{2}{\pi}\int_0^\infty \frac{\tr_\ell\Reop\bQt(\omega)}{\omega^2}\,d\omega \;\le\; \frac{\mu_0\ell a}{\ell+1}\,\mathcal{S}_{2\ell}[\bsigma,\bS_{\mathrm{surf}}],
\end{equation}
with exact equality for \emph{every} 1D radially symmetric isotropic profile $(\sigma(r)\bI_3, S_0\bI_t)$ and strict inequality whenever 3D lateral heterogeneity or anisotropy breaks the combined bulk--surface weak orthogonality condition $\int_{B_a}(\nabla\psi)^\top\bsigma\Avec_{\mathrm{ext},\ell m}\,dV + \int_\Gamma(\nabla_\Gamma\psi)^\top\bS_{\mathrm{surf}}\Avec_{\mathrm{ext},\ell m}\,dS = 0$ ($\forall\psi\in C^\infty(\overline{B}_a)$) for some $m$.
\item[(c)] \textbf{3D periodic array-MT broadband penetration-depth sum rule (Regime~(III)):} Under Master Lemma~\ref{lem:master}(B) in Regime~(III) (PEC bottom at $z=L>0$, arbitrary $\bsigma\in L^\infty(\Omega_L;\R^{3\times 3}_{\mathrm{sym}})$, $\bsigma\succeq 0$), the static limit $\bCb(0) = L\,\bI_2$ is exact and finite ($\bM_0 = 0$), and
\begin{equation}
\label{eq:thm4_mt}
\frac{2}{\pi}\int_0^\infty \frac{-\Imop\bCb(\omega)}{\omega}\,d\omega = \bCb(0) - \bA_0 = L\,\bI_2 - \bA_0.
\end{equation}
If additionally $\bsigma \equiv 0$ a.e.\ on $\T^2\times(0,h_0)$ ($0\le h_0 < L$), then $\frac{2}{\pi}\int_0^\infty \omega^{-1}(-\Imop\bCb(\omega))\,d\omega \preceq (L-h_0)\,\bI_2$, with exact equality $(L-h_0)\,\bI_2$ whenever $\bsigma \succeq \sigma_0\bI_3 > 0$ a.e.\ on a top conducting layer $\T^2\times(h_0,h_0+\delta)$. Over any finite frequency band $[\omega_1,\omega_2]$, $\bCb(0)-\bA_0 \succeq \frac{2}{\pi}\int_{\omega_1}^{\omega_2}\omega^{-1}(-\Imop\bCb(\omega))\,d\omega$. (By contrast, in Regime~(I) any bounded conductivity $\bsigma\preceq \|\bsigma\|_\infty\bI_3$ a.e.\ obeys $\bCb(-is)\succeq (s\mu_0\|\bsigma\|_\infty)^{-1/2}\bI_2 \to \infty$ as $s\downarrow 0$, so the unsubtracted integral diverges and a finite-depth PEC termination is required for a finite static limit.)
\end{enumerate}
\end{theorem}

\begin{theorem}[Non-Perturbative 3D Voigt--Reuss Radial- and Horizontal-Average Induction Envelope]
\label{thm:5}
Under Master Lemma~\ref{lem:master}, with zero small-contrast or scale-separation assumptions:
\begin{enumerate}
\item[(a)] \textbf{3D spherical planetary Voigt--Reuss radial-average envelope ($\bS_{\mathrm{surf}} = 0$):} Define the radial arithmetic mean $\bar{\sigma}_\perp(r)$ and the regularized tangential harmonic mean $\underline{\sigma}_\perp(r)$ by
\begin{equation}
\label{eq:thm5_sph_means}
\bar{\sigma}_\perp(r) := \frac{1}{4\pi}\int_{S^2}\frac{\tr_\perp\bsigma(r,\rhat)}{2}\,d\Omega, \qquad
\underline{\sigma}_\perp(r) := \lim_{\varepsilon\downarrow 0}\left(\frac{1}{4\pi}\int_{S^2}\frac{\tr_\perp\!\left((\bsigma(r,\rhat)+\varepsilon\bI_3)^{-1}\right)}{2}\,d\Omega\right)^{-1},
\end{equation}
where the pointwise monotone decreasing limit $\underline{\sigma}_\perp(r) \ge 0$ exists for a.e.\ $r\in(0,a)$ (vanishing wherever $\tr_\perp((\bsigma+\varepsilon\bI_3)^{-1})$ fails to remain uniformly $L^1(S^2)$-bounded as $\varepsilon\downarrow 0$, while remaining strictly positive for rank-deficient tensors such as $\bsigma=\operatorname{diag}(1,1,0)$ in tangent--normal coordinates). Then for every $s > 0$ and every degree $\ell \ge 1$,
\begin{equation}
\label{eq:thm5_sph}
(2\ell+1)\,Q_\ell^{\mathrm{1D}}\!\left[\underline{\sigma}_\perp\right](-is) \;\le\; \tr_\ell\!\left(\bQt_{\mathrm{3D}}(-is)\right) \;\le\; (2\ell+1)\,Q_\ell^{\mathrm{1D}}\!\left[\bar{\sigma}_\perp\right](-is),
\end{equation}
linked directly to real-frequency data by the Poisson bridge \eqref{eq:L0A_poisson}. Consequently: (i) at every Laplace frequency $s>0$, the 1D radial model $\sigma_{\mathrm{1D}}(r)\equiv\bar{\sigma}_\perp(r)$ does not underpredict $\tr_\ell(\bQt_{\mathrm{3D}}(-is))$ (with equality for radial isotropic media); and (ii) any 1D radial isotropic model $\sigma_{\mathrm{1D}}(r)$ matching the zero-frequency trace slope $\tr_\ell(\bL_1) = \lim_{s\downarrow 0}s^{-1}\tr_\ell(\bQt_{\mathrm{3D}}(-is)) = \frac{2}{\pi}\int_0^\infty\omega^{-2}\tr_\ell(\Reop\bQt_{\mathrm{3D}}(\omega))\,d\omega$ (Theorem~\ref{thm:4}(b)) obeys $\mathcal{S}_{2\ell}[\sigma_{\mathrm{1D}}] \le \mathcal{S}_{2\ell}[\bsigma]$ (with strict inequality under 3D galvanic deflection, whereas unweighted volume averages can exceed $\int_0^a\bar{\sigma}_\perp r^2\,dr$ if conductivity is redistributed deep near $r\to 0$; by contrast, matching a single nonzero response value $q \in (0, Q_\infty(a))$ at one positive Laplace frequency $s>0$ imposes no finite upper bound on $\mathcal{S}_{2\ell}[\sigma_{\mathrm{1D}}]$ even within the sheet-free bounded isotropic class, since choosing $r_n\downarrow r_*$ with $Q_\infty(r_*)=q$ yields constant-core profiles $\sigma_n(r) = c_n\mathbf{1}_{[0,r_n]}(r)$ matching $q$ exactly with $c_n\to\infty$ and $\mathcal{S}_{2\ell}[\sigma_n]\to\infty$, the sole exception within the radial isotropic fitted model being $q=0$, whereas rank-1 anisotropic tensors such as $\bsigma=\mathbf{e}_x\mathbf{e}_x^\top$ can have zero response with $\mathcal{S}_{2\ell}[\bsigma]>0$).
\item[(b)] \textbf{3D periodic MT Voigt--Reuss horizontal-average envelope (Regimes~(I), (II), or~(III)):} Define on $\Omega_{\mathrm{dom}}$ for a.e.\ $z$
\begin{equation}
\label{eq:thm5_mt_means}
\begin{aligned}
\bar{\sigma}_h(z) &:= \frac{1}{|\T^2|}\int_{\T^2}\frac{\tr_h(\bsigma(x,y,z))}{2}\,dS, \\
\underline{\sigma}_h(z) &:= \lim_{\varepsilon\downarrow 0}\left(\frac{1}{|\T^2|}\int_{\T^2}\frac{\tr_h\!\left((\bsigma(x,y,z)+\varepsilon\bI_3)^{-1}\right)}{2}\,dS\right)^{-1},
\end{aligned}
\end{equation}
using the horizontal $2\times 2$ block of the full $3\times 3$ regularized inverse $(\bsigma+\varepsilon\bI_3)^{-1}$ (essential for 3D dipping anisotropy where $\sigma_{xz},\sigma_{yz} \neq 0$, and giving the finite limit $\underline{\sigma}_h = 1$ for $\bsigma = \operatorname{diag}(1,1,0)$). Whenever $\underline{\sigma}_h$ satisfies the same termination regime (automatic in Regime~(III) for every $\underline{\sigma}_h \ge 0$, in Regime~(I) since $\underline{\sigma}_h(z)\ge\sigma_\infty$ a.e.\ on $z\ge H_0$, and in Regime~(II) whenever $\int_0^D\underline{\sigma}_h(z)\,dz > 0$---note that a Regime-(II) slab pierced by a full-thickness insulating vertical hole has $\bS_{\mathrm{eff}}^{\mathrm{DC}}\succ 0$ yet $\underline{\sigma}_h\equiv 0$, in which case the lower Voigt bound still holds while the finite-conductance Reuss comparator does not exist in Regime~(II)), every $s > 0$ obeys
\begin{equation}
\label{eq:thm5_mt}
\begin{aligned}
2\,C_{\mathrm{1D}}\!\left[\bar{\sigma}_h\right](-is) &\le \tr\bCb_{\mathrm{3D}}(-is) \le 2\,C_{\mathrm{1D}}\!\left[\underline{\sigma}_h\right](-is), \\
2\,W_{\mathrm{1D}}\!\left[\bar{\sigma}_h\right](-is) &\le \tr\bWb_{\mathrm{3D}}(-is) \le 2\,W_{\mathrm{1D}}\!\left[\underline{\sigma}_h\right](-is).
\end{aligned}
\end{equation}
Both envelopes collapse to exact equality for every 1D radially or horizontally stratified isotropic Earth.
\end{enumerate}
\end{theorem}

\section{Proof of Master Lemma~0}
\label{sec:proof_L0}

\subsection{Proof of Master Lemma~0(A): Spherical Planetary Induction}

\begin{proof}
We proceed in four numbered steps, formulating the weak Amp\`ere system directly in $\mathcal{V}\times\mathcal{L}_{\bsigma,\bS}$ so that energy and reciprocity hold for arbitrary PSD $L^\infty$ coefficients without assuming classical boundary traces of $\Evec$.

\textbf{Step 0A.1 (Weak Amp\`ere system, compact operator $\mathcal{S}$, and direct derivation of reciprocity and complex energy).}
Applying $\nabla\times(\rvec\times\nabla u) = \rvec\Delta u - \nabla(r\partial_r u + u)$ to $u = (\ell+1)^{-1}V_{\mathrm{ext},\ell m}$ gives $\nabla\times\Avec_{\mathrm{ext}} = \Bvec_{\mathrm{ext}}$ in $B_a$, with $\rhat\cdot\Avec_{\mathrm{ext}}\equiv 0$ and $\nabla\cdot\Avec_{\mathrm{ext}}\equiv 0$. Set $\mathbf{a}_{\mathrm{ext}} := (\Avec_{\mathrm{ext}}|_{B_a}, \Avec_{\mathrm{ext},t}|_\Gamma)\in\mathcal{L}_{\bsigma,\bS}$ and $\gvec_{\mathrm{ext}} := P_{\bsigma,\bS}^\perp\mathbf{a}_{\mathrm{ext}}$. Write $\Bvec_{\mathrm{ind}} = \nabla\times\Avec_{\mathrm{ind}}$ with $\Avec_{\mathrm{ind}}\in\mathcal{V}$. The weak MQS Faraday--Amp\`ere system in $\mathcal{V}\times\mathcal{G}_{\bsigma,\bS}$ seeks $\Avec_{\mathrm{ind}}\in\mathcal{V}$ and a relaxed gradient element $\mathbf{g}_{\mathrm{grad}}\in\mathcal{G}_{\bsigma,\bS}$ (representing the weak potential-gradient pair $(\nabla\psi,\nabla_\Gamma\psi)$ in the completed space $\mathcal{L}_{\bsigma,\bS}$, which need not stem from a single unweighted $H^1$ potential when $\bsigma$ or $\bS_{\mathrm{surf}}$ degenerates) such that the relaxed paired electric field $\mathbf{E}_{\mathrm{pair}} := -i\omega\bigl((\Avec_{\mathrm{ind}}|_{B_a},\Avec_{\mathrm{ind},t}|_\Gamma) + \mathbf{a}_{\mathrm{ext}} + \mathbf{g}_{\mathrm{grad}}\bigr) \in \mathcal{L}_{\bsigma,\bS}$ satisfies weak current continuity $\langle \mathbf{h}, \mathbf{E}_{\mathrm{pair}}\rangle_{\bsigma,\bS} = 0$ for all $\mathbf{h}\in\mathcal{G}_{\bsigma,\bS}$ (reducing for regular fields with surface jump $\mathbf{K} = \rhat\times(\Hvec_t(a^+)-\Hvec_t(a^-)) = \bS_{\mathrm{surf}}\Evec_t$ and $\nabla_\Gamma\cdot(\rhat\times\mathbf{F}) = -\rhat\cdot(\nabla\times\mathbf{F})$ to $\nabla\cdot(\bsigma\Evec)=0$ in $B_a$ and $\nabla_\Gamma\cdot(\bS_{\mathrm{surf}}\Evec_t) = +\rhat\cdot(\bsigma\Evec^-)$ on $\Gamma$) and the weak Amp\`ere law
\begin{equation}
\label{eq:weak_ampere}
\langle\vvec,\Avec_{\mathrm{ind}}\rangle_{\mathcal{V}} + i\omega\langle\mathcal{K}\vvec,\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}\rangle_{\bsigma,\bS} = 0 \qquad (\forall\vvec\in\mathcal{V}),
\end{equation}
where $\mathcal{K}:\mathcal{V}\to\mathcal{G}_{\bsigma,\bS}^\perp$ is $\mathcal{K}\Avec := P_{\bsigma,\bS}^\perp(\Avec|_{B_a},\Avec_t|_\Gamma)$ and weak current continuity uniquely fixes $\mathbf{E}_{\mathrm{pair}} = -i\omega(\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}})\in\mathcal{G}_{\bsigma,\bS}^\perp$. By the Hardy--Sobolev embedding $\mathcal{V}\hookrightarrow H^1(B_a)$ and the Rellich--Kondrachov compact embeddings $H^1(B_a)\hookrightarrow\hookrightarrow L^2(B_a)$ and $H^1(B_a)\to H^{1/2}(\Gamma)\hookrightarrow\hookrightarrow L^2(\Gamma)$ (with bounded $\bsigma,\bS_{\mathrm{surf}}$), $\mathcal{K}$ is compact, so $\mathcal{T} := \mathcal{K}^*\mathcal{K}$ on $\mathcal{V}$ and $\mathcal{S} := \mathcal{K}\mathcal{K}^*$ on $\mathcal{G}_{\bsigma,\bS}^\perp$ are compact, self-adjoint, and positive semidefinite. Thus \eqref{eq:weak_ampere} has the unique solution $\Avec_{\mathrm{ind}} = -i\omega(I+i\omega\mathcal{T})^{-1}\mathcal{K}^*\gvec_{\mathrm{ext}}$ and $\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}} = (I+i\omega\mathcal{S})^{-1}\gvec_{\mathrm{ext}}$.

To prove that $\Bvec_{\mathrm{ind}} = -\nabla V_{\mathrm{ind}}$ on $r > a$ with zero monopole, let $\boldsymbol{\Phi} \in C^\infty_c(\R^3\setminus\overline{B}_a;\C^3)$ be an \emph{arbitrary} (not necessarily divergence-free) exterior test field and form its global Helmholtz--Leray decomposition $\boldsymbol{\Phi} = \vvec + \nabla\psi$, where $\psi(\xvec) := -(4\pi)^{-1}\int_{\R^3}(\nabla\cdot\boldsymbol{\Phi}(\yvec))|\xvec-\yvec|^{-1}\,dV_{\yvec} \in C^\infty(\R^3;\C)$ solves $\Delta\psi = \nabla\cdot\boldsymbol{\Phi}$. Because $\int_{\R^3}(\nabla\cdot\boldsymbol{\Phi})\,dV = 0$, the monopole vanishes and $\psi = O(|\xvec|^{-2})$, $\nabla\psi = O(|\xvec|^{-3})$, $\nabla^2\psi = O(|\xvec|^{-4})$ as $|\xvec|\to\infty$, so $\vvec := \boldsymbol{\Phi}-\nabla\psi \in \mathcal{V}$ satisfies $\nabla\times\vvec = \nabla\times\boldsymbol{\Phi}$ and $(\vvec|_{B_a},\vvec_t|_\Gamma) = -(\nabla\psi|_{B_a},\nabla_\Gamma(\psi|_\Gamma)) \in \mathcal{G}_{\bsigma,\bS}$, whence $\mathcal{K}\vvec = 0$. Testing \eqref{eq:weak_ampere} with $\vvec$ therefore annihilates the current pairing and yields $\int_{\R^3\setminus\overline{B}_a}(\nabla\times\boldsymbol{\Phi})^\dagger\Bvec_{\mathrm{ind}}\,dV = 0$ for all $\boldsymbol{\Phi}\in C^\infty_c(\R^3\setminus\overline{B}_a;\C^3)$, so $\nabla\times\Bvec_{\mathrm{ind}} = 0$ in $\mathcal{D}'(\R^3\setminus\overline{B}_a)$. Since $\R^3\setminus\overline{B}_a$ is simply connected and $\nabla\cdot\Bvec_{\mathrm{ind}} = 0$, Weyl's lemma yields a smooth decaying harmonic potential $V_{\mathrm{ind}}$ on $r > a$ with $\Bvec_{\mathrm{ind}} = -\nabla V_{\mathrm{ind}}$ (square-integrability excludes growing $r^\ell$ modes, and global flux conservation $\int_{S^2_R}\Bvec_{\mathrm{ind}}\cdot\rhat\,dS = \int_{B_R}(\nabla\cdot\Bvec_{\mathrm{ind}})\,dV = 0$ for $R > a$ excludes the $1/r$ monopole), giving exact multipole coefficients $\tilde{\iota}_{\ell m} = \sqrt{2\ell+1}\,\iota_{\ell m}$. If $r_{\max} = 0$, then $\bsigma \equiv 0$ a.e.\ and $\bS_{\mathrm{surf}} \equiv 0$, so $\mathcal{L}_{\bsigma,\bS} = \{0\}$, $\Avec_{\mathrm{ind}} = 0$, and $\bQt(\omega) \equiv 0 = \bQ_\infty(0)$ trivially. For any $r_{\max}\in(0,a]$ and $\beps\in\C^M$, to extract $\bQt(\omega)$ directly from \eqref{eq:weak_ampere}, introduce the divergence-free compatible exterior-harmonic extension $\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps)\in\mathcal{V}$:
\[
\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\xvec) :=
\begin{cases}
\Avec_{\mathrm{ext}}(\xvec), & |\xvec| \le r_{\max}, \\
\sum_{(\ell,m)\in\mathcal{I}}\frac{a\,\tilde{\varepsilon}_{\ell m}}{(\ell+1)\sqrt{2\ell+1}}\left(\frac{r_{\max}}{a}\right)^{2\ell+1}\left(\frac{a}{r}\right)^{\ell+1}(\rhat\times\nabla_{S^2}Y_{\ell m}), & |\xvec| > r_{\max}.
\end{cases}
\]
Setting $r_{\max}=a$ gives $\mathcal{K}\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2) = \gvec_{\mathrm{ext}}(\beps_2)$, with $\nabla\times\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2) = -\nabla V_{\mathrm{ext}}(\beps_2)$ on $B_a$ and $\nabla\times\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2) = -\nabla V_{\mathrm{out}}(\beps_2)$ on $r > a$, where $V_{\mathrm{out}}(\beps_2) := -a\sum_{\ell,m}\frac{\ell}{\ell+1}\varepsilon_{2,\ell m}(a/r)^{\ell+1}Y_{\ell m}$. Because $\Bvec_{\mathrm{ind},1}\in H(\mathrm{div},\R^3)$ is divergence-free with normal trace $\Bvec_{\mathrm{ind},1}\cdot\rhat|_\Gamma = \sum_{\ell,m}(\ell+1)\iota_{1,\ell m}Y_{\ell m}$ in $H^{-1/2}(\Gamma)$, applying the $H(\mathrm{div})$ Green's formula on $B_a$ and $\R^3\setminus\overline{B}_a$ (writing the $H^{-1/2}(\Gamma)\times H^{1/2}(\Gamma)$ pairing explicitly as an integral over the smooth finite-mode test potentials $V_{\mathrm{ext},2},V_{\mathrm{out},2}$) yields
\[
\begin{aligned}
\langle\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2),\Avec_{\mathrm{ind}}(\beps_1)\rangle_{\mathcal{V}}
&= \frac{1}{\mu_0}\left(-\int_\Gamma (\Bvec_{\mathrm{ind},1}\cdot\rhat)\,V_{\mathrm{ext},2}^*\,dS + \int_\Gamma (\Bvec_{\mathrm{ind},1}\cdot\rhat)\,V_{\mathrm{out},2}^*\,dS\right) \\
&= -\frac{a^3}{\mu_0}\sum_{\ell,m}\bigl((\ell+1)+\ell\bigr)\varepsilon_{2,\ell m}^*\iota_{1,\ell m} = -\frac{a^3}{\mu_0}\beps_2^\dagger\bQt(\omega)\beps_1.
\end{aligned}
\]
Substituting $\vvec = \Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2)$ into \eqref{eq:weak_ampere} immediately yields the exact weak bilinear identity
\begin{equation}
\label{eq:Q_weak_resolvent}
\frac{a^3}{\mu_0}\beps_2^\dagger\bQt(\omega)\beps_1 = -\langle\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps_2),\Avec_{\mathrm{ind}}(\beps_1)\rangle_{\mathcal{V}} = i\omega\langle\gvec_{\mathrm{ext}}(\beps_2),(I+i\omega\mathcal{S})^{-1}\gvec_{\mathrm{ext}}(\beps_1)\rangle_{\bsigma,\bS}.
\end{equation}
Because $\mathcal{S}$ is self-adjoint and real (commuting with complex conjugation), testing \eqref{eq:Q_weak_resolvent} on real $\beps_1,\beps_2\in\R^M$ gives $\beps_2^\top\bQt(\omega)\beps_1 = \beps_1^\top\bQt(\omega)\beps_2$, proving $\bQt(\omega)^\top = \bQt(\omega)$ for arbitrary PSD $L^\infty$ $(\bsigma,\bS_{\mathrm{surf}})$. Setting $\beps_2=\beps_1=\beps$ and writing $\gvec_{\mathrm{ext}} = (\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}) - \mathcal{K}\Avec_{\mathrm{ind}}$ via \eqref{eq:weak_ampere} ($\vvec=\Avec_{\mathrm{ind}}$ gives $i\omega\langle\mathcal{K}\Avec_{\mathrm{ind}},\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}\rangle_{\bsigma,\bS} = -\|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2$) yields
\[
\frac{a^3}{\mu_0}\beps^\dagger\bQt(\omega)\beps = \|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 + i\omega\|\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}\|_{\bsigma,\bS}^2 = \frac{1}{\mu_0}\int_{\R^3}|\Bvec_{\mathrm{ind}}|^2\,dV + \frac{i}{\omega}\|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma,\bS}^2,
\]
proving \eqref{eq:L0A_energy} directly in $\mathcal{V}\times\mathcal{L}_{\bsigma,\bS}$ (and coinciding with the classical boundary Poynting identity for smooth fields).

\textbf{Step 0A.2 (Injectivity $\ker(\mathcal{S}) = \{0\}$).}
We verify $\ker(\mathcal{S}) = \ker(\mathcal{K}^*) = \{0\}$: if $\uvec = (\uvec_b,\uvec_s)\in\mathcal{G}_{\bsigma,\bS}^\perp$ satisfies $\mathcal{K}^*\uvec = 0$, then
\[
\int_{B_a}\Avec^\dagger(\bsigma\uvec_b)\,dV + \int_\Gamma \Avec_t^\dagger(\bS_{\mathrm{surf}}\uvec_s)\,dS = 0 \qquad (\forall\Avec\in\mathcal{V}).
\]
Testing first on $C^\infty_{c,\mathrm{div}}(B_a)\subset\mathcal{V}$ gives $\bsigma\uvec_b = \nabla p$ in $B_a$ for some $p\in H^1(B_a)$ by de Rham's theorem. Since $\nabla\cdot\Avec = 0$, Green's identity reduces the pairing to $\int_\Gamma[A_r^\dagger p + \Avec_t^\dagger(\bS_{\mathrm{surf}}\uvec_s)]\,dS = 0$ for all $\Avec\in\mathcal{V}$. Testing with smooth compactly supported toroidal fields $\Avec = \nabla\times(g(r)Y_{\ell m}\rhat)\in\mathcal{V}$ ($A_r\equiv 0$) yields $\bS_{\mathrm{surf}}\uvec_s = \nabla_\Gamma q$ for some $q\in H^1(\Gamma)$, and testing with smooth compactly supported poloidal fields $\Avec = \nabla\times\nabla\times(f(r)Y_{\ell m}\rhat)\in\mathcal{V}$ ($f\in C^\infty_c((0,\infty))$ with independent values $f(a)$ and $f'(a)$ controlling $A_r|_\Gamma$ and $\Avec_t|_\Gamma$ separately) forces $p|_\Gamma \equiv c_0$ (constant) and $\nabla_\Gamma q = 0$, hence $\bS_{\mathrm{surf}}\uvec_s = 0$ a.e.\ on $\Gamma$. Because $p - c_0 \in H^1_0(B_a) = \overline{C^\infty_c(B_a)}^{H^1}$, taking $\psi_n \in C^\infty_c(B_a)$ with $\psi_n \to p - c_0$ in $H^1(B_a)$ gives $(\nabla\psi_n, 0) \in \mathcal{G}_{\bsigma,\bS}$; testing $\uvec\in\mathcal{G}_{\bsigma,\bS}^\perp$ against $(\nabla\psi_n, 0)$ yields $0 = \int_{B_a}\uvec_b^\dagger\bsigma\nabla\psi_n\,dV = \int_{B_a}(\nabla p)^\dagger\nabla\psi_n\,dV \to \int_{B_a}|\nabla p|^2\,dV$. Thus $\bsigma\uvec_b = 0$ and $\bS_{\mathrm{surf}}\uvec_s = 0$, so $\uvec = 0$ in $\mathcal{L}_{\bsigma,\bS}$. (When $\mathcal{G}_{\bsigma,\bS}^\perp = \{0\}$, e.g.\ $\bsigma=0,\bS_{\mathrm{surf}}=0$, $\mathcal{S}=0$ trivially and $\bQt\equiv 0$.)

\textbf{Step 0A.3 (Grouped spectral measure and perfect-conductor mass ceiling).}
When $\mathcal{G}_{\bsigma,\bS}^\perp \neq \{0\}$, applying the spectral theorem for compact self-adjoint operators to $\mathcal{S}$ in \eqref{eq:Q_weak_resolvent} decomposes $\mathcal{G}_{\bsigma,\bS}^\perp = \bigoplus_{j}\mathcal{E}_{\tau_j}$ into orthogonal finite-dimensional eigenspaces of $\mathcal{S}$ with distinct eigenvalues $\tau_j > 0$ (finitely many, or countably many with $\tau_j \to 0$). Letting $\Pi_j : \mathcal{G}_{\bsigma,\bS}^\perp \to \mathcal{E}_{\tau_j}$ denote the orthogonal projection onto $\mathcal{E}_{\tau_j}$ and defining the real symmetric PSD matrix $\bM_j$ via $\beps^\dagger\bM_j\beps := \frac{\mu_0}{a^3\tau_j}\|\Pi_j\gvec_{\mathrm{ext}}(\beps)\|_{\bsigma,\bS}^2$, retaining only the observable index set $\mathcal{K} := \{j : \bM_j \neq 0\}$ (which may be empty, finite, or countable) gives \eqref{eq:L0A_stieltjes}. Uniqueness of the grouped measure $d\mathcal{M}(\tau) = \sum_{k\in\mathcal{K}}\bM_k\,\delta_{\tau_k}$ follows from the uniqueness of residues of the meromorphic function $\omega \mapsto \bQt(\omega)$ at its distinct poles $i/\tau_k$. To bound $\bM_{\mathrm{tot}}$ when $\supp\bsigma \subseteq \overline{B_{r_{\max}}}$ (with $\bS_{\mathrm{surf}}=0$ if $r_{\max}<a$), note that $\Avec_{\mathrm{ext}}^{\mathrm{PC}} \in \mathcal{V}$ satisfies $\mathcal{K}\Avec_{\mathrm{ext}}^{\mathrm{PC}} = \gvec_{\mathrm{ext}}$ and direct radial integration gives $\|\Avec_{\mathrm{ext}}^{\mathrm{PC}}\|_{\mathcal{V}}^2 = \frac{a^3}{\mu_0}\beps^\dagger\bQ_\infty(r_{\max})\beps$. Since $\mathcal{S}^{-1/2}\mathcal{K}$ is a partial isometry on $\mathcal{V}$ with initial space $\overline{\ran\mathcal{K}^*}$,
\[
\beps^\dagger\bM_{\mathrm{tot}}\beps = \frac{\mu_0}{a^3}\|\mathcal{S}^{-1/2}\mathcal{K}\Avec_{\mathrm{ext}}^{\mathrm{PC}}\|_{\bsigma,\bS}^2 = \frac{\mu_0}{a^3}\|P_{\overline{\ran\mathcal{K}^*}}\Avec_{\mathrm{ext}}^{\mathrm{PC}}\|_{\mathcal{V}}^2 \le \frac{\mu_0}{a^3}\|\Avec_{\mathrm{ext}}^{\mathrm{PC}}\|_{\mathcal{V}}^2 = \beps^\dagger\bQ_\infty(r_{\max})\beps.
\]

\textbf{Step 0A.4 (Laplace-axis primal--dual principles, monotonicity, and Poisson bridge).}
At $i\omega = s > 0$ with real $\beps \in \R^M$, minimizing the convex functional $\mathcal{E}_s[\Avec_{\mathrm{ind}},\psi] := \|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 + s\|(\Avec_{\mathrm{ind}}+\Avec_{\mathrm{ext}}+\nabla\psi,\Avec_{\mathrm{ind},t}+\Avec_{\mathrm{ext},t}+\nabla_\Gamma\psi)\|_{\bsigma,\bS}^2$ over $\psi\in C^\infty(\overline{B}_a;\R)$ (eliminating the gradient quotient $\mathcal{G}_{\bsigma,\bS}$, including additive constants in $\psi$) yields the strictly convex reduced functional $\widetilde{\mathcal{E}}_s[\Avec_{\mathrm{ind}}] := \|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 + s\|\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}\|_{\bsigma,\bS}^2$ on $\mathcal{V}_{\R}$. Its unique minimizer satisfies $(I+s\mathcal{T})\Avec_{\mathrm{ind}} = -s\mathcal{K}^*\gvec_{\mathrm{ext}}$ with minimum value $s\langle\gvec_{\mathrm{ext}},(I+s\mathcal{S})^{-1}\gvec_{\mathrm{ext}}\rangle_{\bsigma,\bS} = \frac{a^3}{\mu_0}\beps^\top\bQt(-is)\beps$, proving \eqref{eq:L0A_primal} and monotonicity $(\bsigma_1,\bS_1) \preceq (\bsigma_2,\bS_2) \implies \bQt_1(-is) \preceq \bQt_2(-is)$. When $\bS_{\mathrm{surf}} \equiv 0$ and $\bsigma \succeq \sigma_{\min}\bI_3 > 0$ on an open region $\Omega_c \subseteq B_a$, for any admissible real $\Jvec \in \mathcal{J}_0(\Omega_c)$ (requiring no boundary smoothness on $\Omega_c$), let $\Avec[\Jvec]\in\mathcal{V}_{\R}$ satisfy $\nabla\times(\mu_0^{-1}\nabla\times\Avec[\Jvec]) = \Jvec\mathbf{1}_{\Omega_c}$ (so $\nabla\times\Avec[\Jvec] = \mu_0\Hvec[\Jvec]$). By definition of $\mathcal{J}_0(\Omega_c)$, $\int_{\Omega_c}\Jvec\cdot\nabla\psi = 0$ for all $\psi\in C^\infty(\overline{B}_a;\R)$ and $\int_{\Omega_c}\Jvec\cdot\Avec_{\mathrm{ind}} = \langle\Avec[\Jvec],\Avec_{\mathrm{ind}}\rangle_{\mathcal{V}}$. Applying Young's inequality twice yields
\[
\mathcal{E}_s[\Avec_{\mathrm{ind}},\psi] \ge 2\langle\Avec[\Jvec],-\Avec_{\mathrm{ind}}\rangle_{\mathcal{V}} - \|\Avec[\Jvec]\|_{\mathcal{V}}^2 + 2\int_{\Omega_c}\Jvec\cdot(\Avec_{\mathrm{ind}}+\Avec_{\mathrm{ext}}+\nabla\psi)\,dV - \frac{1}{s}\int_{\Omega_c}\Jvec^\top\bsigma^{-1}\Jvec\,dV,
\]
canceling $\Avec_{\mathrm{ind}}$ and $\psi$ identically to give \eqref{eq:L0A_dual}, with equality at $\Jvec^* = s\bsigma P_{\bsigma}^\perp(\Avec_{\mathrm{ind}}^*+\Avec_{\mathrm{ext}}) \in \mathcal{J}_0(\Omega_c)$. Finally, since $\frac{2s}{\pi}\int_0^\infty\frac{\omega^2\tau^2}{(1+\omega^2\tau^2)(\omega^2+s^2)}\,d\omega = \frac{s\tau}{1+s\tau}$ for every $\tau,s>0$, Tonelli's theorem applied to $\Reop\bQt(\omega) = \int_{(0,\infty)}\frac{\omega^2\tau^2}{1+\omega^2\tau^2}\,d\mathcal{M}(\tau)$ establishes \eqref{eq:L0A_poisson}.
\end{proof}

\subsection{Proof of Master Lemma~0(B): Periodic 3D MT Cell}

\begin{proof}
We proceed in three numbered steps.

\textbf{Step 0B.1 (Insulating anomalous-field identity, Poynting balance, and reciprocity).}
In the insulating air $\Omega_-$, $\nabla\times\Hvec = 0$ and $\nabla\cdot\Hvec = 0$ imply $\Hvec(x,y,z) = \Hvec_0 + \Hvec_{\mathrm{anom}}(x,y,z)$ with $\Hvec_{\mathrm{anom}} = \sum_{\mathbf{k}_\perp \neq 0}\mathbf{h}_{\mathbf{k}_\perp}e^{i\mathbf{k}_\perp\cdot\xvec_h + |\mathbf{k}_\perp|z}$ orthogonal to $\Hvec_0$ on $\T^2$ at every $z \le 0$. By Gauss's theorem on $\Omega_-$ (outward normal $+\zhat$ at $z=0$),
\[
\int_{\T^2}(\Evec\times\Hvec_{\mathrm{anom}}^*)\cdot\zhat\,dS = \int_{\Omega_-}(\nabla\times\Evec)\cdot\Hvec_{\mathrm{anom}}^*\,dV = -i\omega\mu_0\int_{\Omega_-}|\Hvec_{\mathrm{anom}}|^2\,dV
\]
(and similarly on $\Omega_{\mathrm{base}}$ in Regime~(II), where $\overline{\Hvec}_h|_{z=D} = 0$ and $\Hvec_{\mathrm{base}}$ decays downward, while in Regime~(III) the bottom PEC boundary $\Evec_h|_{z=L} = 0$ contributes zero flux). Subtracting from Poynting's theorem on $\Omega_{\mathrm{dom}}$ and using $(\overline{\Evec}_h(0)\times\Hvec_0^*)\cdot\zhat = \Hvec_0^\dagger\bR\bZb(\omega)\Hvec_0 = \Hvec_0^\dagger\bWb(\omega)\Hvec_0$ yields \eqref{eq:L0B_energy} (established rigorously for rough $L^\infty$ coefficients directly from the weak form $Q_{-i\omega}(\evec,\evec) = \ell_{\Hvec_0}(\evec)$ in Step~0B.2). For two excitations $\Hvec_{0,1},\Hvec_{0,2}$, Lorentz reciprocity on $\Omega_{\mathrm{dom}}$ and $\Omega_{\mathrm{ins}}$ cancels all anomalous integrals symmetrically, leaving $(\overline{\Evec}_{1,h}\times\Hvec_{0,2} - \overline{\Evec}_{2,h}\times\Hvec_{0,1})\cdot\zhat = 0$. Setting $\Hvec_{0,1}=\xhat$, $\Hvec_{0,2}=\yhat$ yields $\overline{Z}_{xx}(\omega)+\overline{Z}_{yy}(\omega) = 0$, hence $\bWb(\omega)^\top = \bWb(\omega)$.

\textbf{Step 0B.2 (Port continuity on $\mathcal{X}_{\mathrm{MT}}$, complex Lax--Milgram, Stieltjes reduction, and regime limits).}
We first prove that the conjugate-linear surface port functional $\ell_{\Hvec_0}(\vvec) := (\overline{\vvec}_h(0)^*\times\Hvec_0)\cdot\zhat = \Hvec_0^\top\bR\,\overline{\vvec}_h(0)^*$ extends boundedly from $\mathcal{D}_0$ to the quotient-completed Hilbert space $\mathcal{X}_{\mathrm{MT}} = \overline{\mathcal{D}_0/\mathcal{N}}^{\|\cdot\|_{\mathcal{E}}}$ in all three regimes, even when $\bsigma$ has insulating cavities or degenerate anisotropy (so $\evec$ need not lie in $L^2_{\mathrm{loc}}$). Horizontally averaging $\nabla\times\evec$ over $\T^2$ annihilates $\partial_x,\partial_y$ and yields $\overline{(\nabla\times\evec)}_h = (-\partial_z\overline{e}_y,\partial_z\overline{e}_x)^\top$, so $\partial_z\overline{\evec}_h(z) = -\bR\,\overline{(\nabla\times\evec)}_h(z)$ and hence $|\partial_z\overline{\evec}_h(z)| \le (|\T^2|^{-1}\int_{\T^2}|\nabla\times\evec|^2\,dS)^{1/2}$.
\begin{itemize}
\item \emph{Regime~(III) (PEC at $z=L$):} Since $\overline{\evec}_h(L) = 0$, Cauchy--Schwarz gives
\[
|\overline{\evec}_h(0)| = \left|-\int_0^L \partial_z\overline{\evec}_h(z)\,dz\right| \le \sqrt{L}\left(\frac{1}{|\T^2|}\int_{\Omega_L}|\nabla\times\evec|^2\,dV\right)^{1/2} \le \sqrt{L}\,\|\evec\|_{\mathcal{E}}.
\]
\item \emph{Regime~(I) ($\bsigma \succeq \sigma_\infty\bI_3$ on $z\ge H_0$):} Averaging $|\overline{\evec}_h(0)| \le |\overline{\evec}_h(z)| + \int_0^z |\partial_\zeta\overline{\evec}_h(\zeta)|\,d\zeta$ over $z\in[H_0,H_0+1]$ yields
\[
\begin{aligned}
|\overline{\evec}_h(0)| &\le \frac{1}{\sqrt{s_0\mu_0\sigma_\infty}}\left(\frac{s_0\mu_0}{|\T^2|}\int_{\Omega_+}\evec^\dagger\bsigma\evec\,dV\right)^{1/2} \\
&\quad + \sqrt{H_0+1}\left(\frac{1}{|\T^2|}\int_{\Omega_+}|\nabla\times\evec|^2\,dV\right)^{1/2} \le C_{\mathrm{I}}\,\|\evec\|_{\mathcal{E}}.
\end{aligned}
\]
\item \emph{Regime~(II) (Slab $\Omega_D$, $\bS_{\mathrm{eff}}^{\mathrm{DC}} \succ 0$):} Write $\mathbf{b} := \nabla\times\evec$ ($\nabla\cdot\mathbf{b}=0$, $\overline{b}_z \equiv 0$) in horizontal Fourier series $\mathbf{b}(x,y,z) = \sum_{\mathbf{k}_\perp}\hat{\mathbf{b}}_{\mathbf{k}_\perp}(z)e^{i\mathbf{k}_\perp\cdot\xvec_h}$, and define the explicit right-inverse field $\mathbf{w}$ on $\Omega_D$ mode-by-mode: for $\mathbf{k}_\perp=0$, $\overline{w}_x(z):=\int_0^z\overline{b}_y(\zeta)\,d\zeta$, $\overline{w}_y(z):=-\int_0^z\overline{b}_x(\zeta)\,d\zeta$, $\overline{w}_z\equiv 0$; for $\mathbf{k}_\perp\neq 0$,
\[
\hat{\mathbf{w}}_{\mathbf{k}_\perp,h}(z) := \frac{i(\mathbf{k}_\perp\times\zhat)}{|\mathbf{k}_\perp|^2}\hat{b}_{\mathbf{k}_\perp,z}(z), \qquad
\hat{w}_{\mathbf{k}_\perp,z}(z) := \frac{i(k_x\hat{b}_{\mathbf{k}_\perp,y}(z)-k_y\hat{b}_{\mathbf{k}_\perp,x}(z))}{|\mathbf{k}_\perp|^2}.
\]
Using $\partial_z\hat{b}_{\mathbf{k}_\perp,z} = -i(k_x\hat{b}_{\mathbf{k}_\perp,x}+k_y\hat{b}_{\mathbf{k}_\perp,y})$ verifies $\nabla\times\mathbf{w} = \mathbf{b}$ identically, $\overline{\mathbf{w}}_h(0)=0$, and $\|\mathbf{w}\|_{L^2(\Omega_D)} \le C_D\|\mathbf{b}\|_{L^2(\Omega_D)}$ with $C_D := \max(D,\max(L_x,L_y)/(2\pi))$. Because $\evec - \overline{\evec}_h(0) - \mathbf{w}$ is curl-free on $\Omega_D$ with zero horizontal mean of its horizontal trace at $z=0$, it equals $\nabla\psi$ for some $\psi\in C^\infty_{\mathrm{per}}(\overline{\Omega}_D)$. By \eqref{eq:Seff_DC_def} and the triangle inequality in $L^2_{\bsigma}(\Omega_D)$,
\[
\begin{aligned}
\left(\overline{\evec}_h(0)^\dagger\bS_{\mathrm{eff}}^{\mathrm{DC}}\overline{\evec}_h(0)\right)^{1/2} &\le \|\overline{\evec}_h(0)+\nabla\psi\|_{\bsigma,|\T^2|^{-1}} = \|\evec-\mathbf{w}\|_{\bsigma,|\T^2|^{-1}} \\
&\le \|\evec\|_{\bsigma,|\T^2|^{-1}} + \|\bsigma\|_\infty^{1/2}C_D\|\nabla\times\evec\|_{L^2,|\T^2|^{-1}},
\end{aligned}
\]
so $\bS_{\mathrm{eff}}^{\mathrm{DC}}\succ 0$ implies $|\overline{\evec}_h(0)| \le C_{\mathrm{II}}\,\|\evec\|_{\mathcal{E}}$.
\end{itemize}
Thus $\ell_{\Hvec_0}$ is a bounded conjugate-linear functional on $\mathcal{X}_{\mathrm{MT}}$ in all three regimes (in particular, $\overline{\vvec}_h(0)$ vanishes on $\mathcal{N}$, so the port map is independent of representatives modulo $\mathcal{N}$). Now set $z := -i\omega\in\C\setminus[0,\infty)$, define the scaled unknown $\evec(z) := \Evec/(i\omega\mu_0) = -\Evec/(z\mu_0) \in \mathcal{X}_{\mathrm{MT}}$ (so $\overline{\evec}_h(0) = \bR^{-1}\mathbf{F}(z)\Hvec_0$ where $\mathbf{F}(z) := \bCb(iz)$), and consider the sesquilinear form on $\mathcal{X}_{\mathrm{MT}}$ (linear in $\evec$, conjugate-linear in $\vvec$):
\[
Q_z(\evec,\vvec) := \frac{1}{|\T^2|}\left[\int_{\Omega_{\mathrm{dom}}}(\nabla\times\evec)\cdot(\nabla\times\vvec^*) + \int_{\Omega_{\mathrm{ins}}}(\nabla\times\evec_{\mathrm{ext}})\cdot(\nabla\times\vvec_{\mathrm{ext}}^*) - z\mu_0\int_{\Omega_{\mathrm{dom}}}\vvec^\dagger\bsigma\evec\right].
\]
For $z = r e^{i\theta}$ ($r>0$, $\theta\in(0,2\pi)$), rotating by $\varphi=(\pi-\theta)/2$ gives $\Reop(e^{i\varphi}Q_z(\evec,\evec)) \ge \min(1, r/s_0)\sin(\theta/2)\,\|\evec\|_{\mathcal{E}}^2$. Because both $Q_z(\evec,\cdot)$ and $\ell_{\Hvec_0}(\cdot)$ are conjugate-linear, Lax--Milgram and holomorphic dependence of bounded inverses yield a unique solution $\evec(z)\in\mathcal{X}_{\mathrm{MT}}$ of $Q_z(\evec(z),\vvec) = \ell_{\Hvec_0}(\vvec)$ for all $\vvec\in\mathcal{X}_{\mathrm{MT}}$, and $\mathbf{F}(z)$ is analytic on $\C\setminus[0,\infty)$, complex symmetric, and obeys $\mathbf{F}(z^*) = \mathbf{F}(z)^\dagger$. Evaluating at $\vvec = \evec(z)$ gives
\[
Q_z(\evec(z),\evec(z)) = \ell_{\Hvec_0}(\evec(z)) = \Hvec_0^\top\bR\bigl(\bR^{-1}\mathbf{F}(z)\Hvec_0\bigr)^* = \left(\Hvec_0^\dagger\mathbf{F}(z)\Hvec_0\right)^*.
\]
Taking imaginary parts yields $\Imop(\Hvec_0^\dagger\mathbf{F}(z)\Hvec_0) = +(\Imop z)\frac{\mu_0}{|\T^2|}\int_{\Omega_{\mathrm{dom}}}\evec(z)^\dagger\bsigma\evec(z)\,dV \ge 0$ for $\Imop z > 0$, while at $z = -s < 0$ (with real $\Hvec_0\in\R^2$) $\Hvec_0^\top\mathbf{F}(-s)\Hvec_0 = Q_{-s}(\evec(-s),\evec(-s)) \ge 0$. By the Matrix Herglotz Theorem \cite{GesztesyTsekanovskii2000}, $\mathbf{F}(z) = \mathbf{A} + \mathbf{B}z + \int_{\R}\big(\frac{1}{\lambda-z} - \frac{\lambda}{1+\lambda^2}\big)d\bM(\lambda)$. Analyticity and nonnegativity on $(-\infty,0)$ imply $\supp d\bM \subseteq [0,\infty)$, and boundedness of $\mathbf{F}(-s)$ as $s\to\infty$ (monotonicity from \eqref{eq:L0B_primal} gives $0 \preceq \mathbf{F}(-s) \preceq \mathbf{F}(-s_0)$ for $s \ge s_0$) forces $\mathbf{B} = 0$, $\int_{[0,\infty)}(1+\lambda)^{-1}d\bM(\lambda) < \infty$, and $\bA_0 := \lim_{s\to\infty}\mathbf{F}(-s) \succeq 0$ \cite{KreinNudelman1977}, yielding \eqref{eq:L0B_stieltjes} at $z=-i\omega$.

In Regime~(I), $\bsigma \succeq \sigma_\infty\bI_3\mathbf{1}_{z\ge H_0}$ a.e., so monotonicity and the insulating-overburden shift (Step~0B.3 below) yield $\bCb(-is) \preceq (H_0 + (s\mu_0\sigma_\infty)^{-1/2})\bI_2$, whence $\bM_0 = \lim_{s\downarrow 0}s\,\bCb(-is) = 0$. In Regime~(II), substitute $\tilde{\evec} := s\,\evec$ into $s\,\Hvec_0^\top\bCb(-is)\Hvec_0$ via \eqref{eq:L0B_primal}. Restricting to curl-free trials $\tilde{\evec} = \Evec_0 + \nabla\psi$ ($\Evec_0\in\R^2$, $\psi\in C^\infty_{\mathrm{per}}(\overline{\Omega}_D)$, whose divergence-free insulating lifts in \eqref{eq:air_lift} are pure gradients with $\nabla\times\tilde{\evec}_{\mathrm{ext}} \equiv 0$) gives for every $s > 0$:
\[
s\,\Hvec_0^\top\bCb(-is)\Hvec_0 \ge \sup_{\Evec_0\in\R^2}\left\{2\Evec_0^\top(\bR^\top\Hvec_0) - \mu_0\,\Evec_0^\top\bS_{\mathrm{eff}}^{\mathrm{DC}}\Evec_0\right\} = \frac{1}{\mu_0}\Hvec_0^\top\left(\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top\right)^{-1}\Hvec_0.
\]
Conversely, writing any $\tilde{\evec}\in\mathcal{D}_{0,\R}$ as $\overline{\tilde{\evec}}_h(0) + \nabla\psi + \mathbf{w}$ and applying Young's inequality with $\delta := 2s\mu_0 C_D^2\|\bsigma\|_\infty$ (for $s$ small enough that $\delta < 1/2$) gives $\|\tilde{\evec}\|_{\bsigma,|\T^2|^{-1}}^2 \ge (1-\delta)\overline{\tilde{\evec}}_h(0)^\top\bS_{\mathrm{eff}}^{\mathrm{DC}}\overline{\tilde{\evec}}_h(0) - \frac{1}{2s\mu_0|\T^2|}\|\nabla\times\tilde{\evec}\|_{L^2}^2$, absorbing the curl error into $-\frac{1}{s|\T^2|}\|\nabla\times\tilde{\evec}\|_{L^2}^2$ and yielding $s\,\Hvec_0^\top\bCb(-is)\Hvec_0 \le (1-\delta)^{-1}\mu_0^{-1}\Hvec_0^\top(\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top)^{-1}\Hvec_0$. Letting $s\downarrow 0$ gives $\bM_0 = \lim_{s\downarrow 0}s\,\bCb(-is) = (\mu_0\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top)^{-1}$.

In Regime~(III), dropping the nonnegative $\bsigma$ and air terms in \eqref{eq:L0B_primal} and using $|\overline{\evec}_h(0)|^2 \le L|\T^2|^{-1}\int_{\Omega_L}|\nabla\times\evec|^2\,dV$ gives $\Hvec_0^\top\bCb(-is)\Hvec_0 \le \sup_{\evec}(2|\overline{\evec}_h(0)||\Hvec_0| - L^{-1}|\overline{\evec}_h(0)|^2) = L|\Hvec_0|^2$ for all $s > 0$. Conversely, testing \eqref{eq:L0B_primal} with the admissible linear field $\evec(x,y,z) := (L-z)(\bR^\top\Hvec_0)$ ($\evec_h|_{z=L}=0$, $\evec_{\mathrm{anom}}\equiv 0$, $\nabla\times\evec = -\Hvec_0$, $(\overline{\evec}_h(0)\times\Hvec_0)\cdot\zhat = L|\Hvec_0|^2$) gives $\Hvec_0^\top\bCb(-is)\Hvec_0 \ge L|\Hvec_0|^2 - s\mu_0\|\bsigma\|_\infty\frac{L^3}{3}|\Hvec_0|^2 \to L|\Hvec_0|^2$ as $s\downarrow 0$. Thus $\bM_0 = 0$ and $\bCb(0) = \lim_{s\downarrow 0}\bCb(-is) = L\,\bI_2$ identically.

\textbf{Step 0B.3 (Primal--dual principles and overburden shift).}
At $z=-s<0$, minimizing $\frac{1}{2}Q_{-s}(\evec,\evec) - \ell_{\Hvec_0}(\evec)$ on $\mathcal{X}_{\mathrm{MT},\R}$ yields \eqref{eq:L0B_primal}. For the magnetic dual \eqref{eq:L0B_dual} when $\bsigma\succeq\sigma_{\min}\bI_3>0$ on $\Omega_{\mathrm{dom}}$, let $\Hvec\in\mathcal{H}_{\mathrm{adm}}(\Hvec_0)$ and $\evec\in\mathcal{D}_{0,\R}$. Integrating $\nabla\cdot(\evec\times\Hvec) = (\nabla\times\evec)\cdot\Hvec - \evec\cdot(\nabla\times\Hvec)$ over $\Omega_{\mathrm{dom}}$ (outward normal $-\zhat$ at $z=0$, and zero bottom term since $\evec_h|_{z=L}=0$ in Regime~(III), decay in Regime~(I), and matching $\Hvec_{\mathrm{base}}$ across $z=D$ in Regime~(II)) and over $\Omega_{\mathrm{ins}}$ (outward normal $+\zhat$ at $z=0$, with $\nabla\times\Hvec_{\mathrm{anom}}=0$), and using tangential continuity of $\Hvec$ across $z=0$ ($\Hvec|_0 - \Hvec_{\mathrm{anom}}|_0 = \Hvec_0$), yields the exact Green identity
\[
\begin{aligned}
(\overline{\evec}_h(0)\times\Hvec_0)\cdot\zhat = \frac{1}{|\T^2|}\biggl[&-\int_{\Omega_{\mathrm{dom}}}(\nabla\times\evec)\cdot\Hvec\,dV \\
&- \int_{\Omega_{\mathrm{ins}}}(\nabla\times\evec_{\mathrm{ext}})\cdot\Hvec_{\mathrm{ext}}\,dV + \int_{\Omega_{\mathrm{dom}}}\evec\cdot(\nabla\times\Hvec)\,dV\biggr].
\end{aligned}
\]
Substituting this into \eqref{eq:L0B_primal} and applying Young's inequality ($-2(\nabla\times\evec)\cdot\Hvec - |\nabla\times\evec|^2 \le |\Hvec|^2$ and $2\evec\cdot(\nabla\times\Hvec) - s\mu_0\evec^\top\bsigma\evec \le (s\mu_0)^{-1}(\nabla\times\Hvec)^\top\bsigma^{-1}(\nabla\times\Hvec)$) yields \eqref{eq:L0B_dual}, with equality at the unique physical field $\Hvec^* := -\nabla\times\evec^*$ on $\Omega_{\mathrm{dom}}$ extended by $\Hvec^* := \Hvec_0 - \nabla\times\evec_{\mathrm{anom}}^*$ on $\Omega_-$ (and $-\nabla\times\evec_{\mathrm{base}}^*$ on $\Omega_{\mathrm{base}}$ in Regime~(II)). Because $\nabla\cdot\evec_{\mathrm{anom}}^* = 0$ and $\Delta\evec_{\mathrm{anom}}^* = 0$, $\nabla\times\Hvec_{\mathrm{anom}}^* = -\nabla\times(\nabla\times\evec_{\mathrm{anom}}^*) = 0$, while $\nabla\times\Hvec^* = s\mu_0\bsigma\evec^*$ on $\Omega_{\mathrm{dom}}$ with global tangential continuity across $z=0$ (and $z=D$ in Regime~(II); in Regime~(III), $\Hvec^*$ lives on $\Omega_{\mathrm{tot}}=\T^2\times(-\infty,L)$ with free tangential trace at the PEC wall $z=L$), confirming $\Hvec^*\in\mathcal{H}_{\mathrm{adm}}(\Hvec_0)$.

Finally, if $\bsigma \equiv 0$ a.e.\ on $\T^2\times(0,h_0)$, horizontally averaging $(\nabla\times\Hvec)_h = 0$ gives $\overline{\Hvec}_h(z) \equiv \Hvec_0$ on $(0,h_0)$, and horizontally averaging Faraday's law ($-\partial_z\overline{E}_y = -i\omega\mu_0 H_{0x}$, $+\partial_z\overline{E}_x = -i\omega\mu_0 H_{0y}$) gives $\partial_z\overline{\Evec}_h(z) = +i\omega\mu_0(\zhat\times\Hvec_0) = +i\omega\mu_0\bR\Hvec_0 = -i\omega\mu_0\bR^{-1}\Hvec_0$. Multiplying by $\bR$ (using $\bR^2=-\bI_2$) yields $\partial_z\bWb(z,\omega) = -i\omega\mu_0\bI_2$, so integrating from $0$ to $h_0$ gives $\bWb(0,\omega) = i\omega\mu_0 h_0\,\bI_2 + \bWb(h_0,\omega)$ and $\bCb(\omega) = h_0\,\bI_2 + \bCb_{\mathrm{shifted}}(\omega)$, hence $\bA_0 \succeq h_0\,\bI_2$. If additionally $\bsigma \succeq \sigma_0\bI_3 > 0$ a.e.\ on $\T^2\times(h_0,h_0+\delta)$, monotonicity gives $0 \preceq \bCb_{\mathrm{shifted}}(-is) \preceq (s\mu_0\sigma_0)^{-1/2}\coth(\delta\sqrt{s\mu_0\sigma_0})\,\bI_2 \to 0$ as $s\to\infty$ (bounding from above by the 1D conducting layer $\sigma_0\mathbf{1}_{(0,\delta)}$ over an insulating basement, and a fortiori over a conducting basement or PEC), so $\bA_0 = h_0\,\bI_2$ exactly. Finally, from \eqref{eq:L0B_stieltjes}, $\Reop\bCb(\omega) = \bA_0 + \int_{(0,\infty)}\frac{\lambda\,d\bM(\lambda)}{\lambda^2+\omega^2}$ (since $\bM_0/(i\omega)$ is purely imaginary), so applying Tonelli's theorem with $\frac{2s}{\pi}\int_0^\infty(\omega^2+s^2)^{-1}\,d\omega = 1$ and $\frac{2s}{\pi}\int_0^\infty\lambda(\lambda^2+\omega^2)^{-1}(\omega^2+s^2)^{-1}\,d\omega = (\lambda+s)^{-1}$ yields the Poisson bridge \eqref{eq:L0B_poisson}.
\end{proof}

\section{Proof of Theorem~1: Necessary Matrix Stieltjes--Pick Conditions, Phase-Tensor Bounds, and Port-Flux / Spiral Obstructions}
\label{sec:proof_T1}

\begin{proof}
\textbf{Step 1.1 (Assembled block Stieltjes--Pick matrices).}
From \eqref{eq:L0B_stieltjes}, for any $\omega_j,\omega_k > 0$, partial fractions yield
\[
K^{(0)}_{jk} = \int_{[0,\infty)}\frac{d\bM(\lambda)}{(\lambda+i\omega_j)(\lambda-i\omega_k)}, \qquad
K^{(1)}_{jk} = \bA_0 + \int_{[0,\infty)}\frac{\lambda\,d\bM(\lambda)}{(\lambda+i\omega_j)(\lambda-i\omega_k)}.
\]
For any $\vvec_1,\dots,\vvec_N \in \C^2$, setting $\mathbf{w}(\lambda) := \sum_j (\lambda-i\omega_j)^{-1}\vvec_j$ gives
\[
\begin{aligned}
\sum_{j,k}\vvec_j^\dagger K^{(0)}_{jk}\vvec_k &= \int_{[0,\infty)}\mathbf{w}^\dagger d\bM(\lambda)\mathbf{w} \ge 0, \\
\sum_{j,k}\vvec_j^\dagger K^{(1)}_{jk}\vvec_k &= \Bigl(\sum_j\vvec_j\Bigr)^\dagger\bA_0\Bigl(\sum_k\vvec_k\Bigr) + \int_{[0,\infty)}\lambda\mathbf{w}^\dagger d\bM(\lambda)\mathbf{w} \ge 0,
\end{aligned}
\]
proving $\bK^{(0)},\bK^{(1)}\succeq 0$ in \eqref{eq:thm1_K}. Taking $N=1$ gives $\Reop\bWb(\omega) = \omega^2\mu_0 K^{(0)}_{11} \succeq 0$ and $\Imop\bWb(\omega) = \omega\mu_0 K^{(1)}_{11} \succeq 0$, so every collocated quadratic form $\vvec^\dagger\bWb(\omega)\vvec$ ($\vvec\in\C^2$) lies in the closed first quadrant. Similarly, from \eqref{eq:L0A_stieltjes} and $\mathbf{F}(\omega) = \int_{(0,\infty)}\frac{\tau}{1+i\omega\tau}\,d\mathcal{M}(\tau)$,
\[
\bG_{jk} = \int_{(0,\infty)}\frac{\omega_j\omega_k\tau^2}{(1+i\omega_j\tau)(1-i\omega_k\tau)}\,d\mathcal{M}(\tau), \qquad
\bH_{jk} = \int_{(0,\infty)}\frac{\tau}{(1+i\omega_j\tau)(1-i\omega_k\tau)}\,d\mathcal{M}(\tau),
\]
so for any $\vvec_1,\dots,\vvec_N\in\C^M$ the assembled Hermitian block quadratic forms $\sum_{j,k}\vvec_j^\dagger\bG_{jk}\vvec_k \ge 0$ and $\sum_{j,k}\vvec_j^\dagger\bH_{jk}\vvec_k \ge 0$ prove $\bG,\bH\succeq 0$ in \eqref{eq:thm1_GH}.

\textbf{Step 1.2 (Galvanic-immune necessary spectral condition and exact SVD equivalence).}
For a 1D vertically stratified anisotropic Earth $\bsigma(z)$ obeying Regime~(I), (II), or~(III), the canonical horizontally uniform 1D solution has $\Evec_h(x,y,z) = \overline{\Evec}_h(z)$ and hence local impedance $\bZ(\omega) = \bZb(\omega)$ satisfying Master Lemma~\ref{lem:master}(B). (Moreover, whenever $\bsigma(z)\succeq\sigma_0\bI_3>0$ a.e.\ on some surface layer $(0,\delta)$, lateral translation invariance of the unique weak solution in $\mathcal{X}_{\mathrm{MT}}$ at real $\omega > 0$ forces all $\mathbf{k}_\perp\neq 0$ modes of $\Evec$ to vanish in $L^2(\T^2\times(0,\delta))$, so the canonical uniform response is also the unique local response; by contrast, an insulating overburden $\bsigma\equiv 0$ on $(0,h)$ allows adding zero-energy curl-free gradient modes $\delta\Evec = \nabla[\chi(z)g(x,y)]$ with $\chi(0)=1$, $\chi\equiv 0$ on $z\ge h$, extended harmonically into $\Omega_-$, which lie in $\mathcal{N}$ and leave $\Hvec$, currents, and $\bZb(\omega)$ unchanged while altering local $\Evec_h(x,y,0)$ arbitrarily.) Thus in both cases (canonical 1D anisotropic response or 3D periodic array port), $\bW := \bR\bZ = \bX_W + i\bY_W$ has real symmetric PSD parts $\bX_W \succeq 0$ and $\bY_W \succeq 0$. Because $\det\bX \neq 0$ and $\det\bR = 1$, $\bX_W \succ 0$ is strictly positive definite. Under real galvanic distortion $\bZ_{\mathrm{obs}} = \mathbf{C}_{\mathrm{gal}}\bZ$ ($\det\mathbf{C}_{\mathrm{gal}} \neq 0$), $\bPhi = \bX_{\mathrm{obs}}^{-1}\bY_{\mathrm{obs}} = \bX^{-1}\bY = (\bR^{-1}\bX_W)^{-1}(\bR^{-1}\bY_W) = \bX_W^{-1}\bY_W$, which is similar via $\bX_W^{1/2}$ to the real symmetric PSD matrix $\bX_W^{-1/2}\bY_W\bX_W^{-1/2} \succeq 0$. Therefore $\bPhi$ is diagonalizable over $\R$ with real nonnegative eigenvalues $\lambda_1,\lambda_2 \ge 0$, which holds iff \eqref{eq:thm1_phi} holds (when $D := (\tr\bPhi)^2 - 4\det\bPhi = 0$, diagonalizability forces $\bPhi = \frac{1}{2}(\tr\bPhi)\bI_2$, excluding defective Jordan blocks such as $\begin{pmatrix}1&1\\0&1\end{pmatrix}$ and nilpotent blocks such as $\begin{pmatrix}0&1\\0&0\end{pmatrix}$).

We now prove the exact equivalence $\eqref{eq:thm1_phi} \iff \eqref{eq:thm1_beta}$ for every real $\bPhi \neq 0$. Whenever $\det\bPhi \ge 0$, $\det\bPhi = +\Phi_{\max}\Phi_{\min}$ and direct expansion gives $(\tr\bPhi)^2 + (\Phi_{12}-\Phi_{21})^2 = \|\bPhi\|_F^2 + 2\det\bPhi = (\Phi_{\max}+\Phi_{\min})^2 > 0$, so $2\beta := \operatorname{atan2}(\Phi_{12}-\Phi_{21},\,\tr\bPhi) \in (-\pi,\pi]$ is uniquely defined with $\tr\bPhi = (\Phi_{\max}+\Phi_{\min})\cos(2\beta)$ and $\Phi_{12}-\Phi_{21} = (\Phi_{\max}+\Phi_{\min})\sin(2\beta)$, whence
\[
D := (\tr\bPhi)^2 - 4\det\bPhi = (\Phi_{\max}-\Phi_{\min})^2 - (\Phi_{\max}+\Phi_{\min})^2\sin^2(2\beta).
\]
($\Rightarrow$) Suppose $\bPhi \neq 0$ satisfies \eqref{eq:thm1_phi}. Then $\det\bPhi \ge 0$, $\tr\bPhi \ge 0$, and $D \ge 0$. Moreover $\tr\bPhi > 0$ strictly (if $\tr\bPhi = 0$, then $0 \le D = -4\det\bPhi \le 0$ forces $D=0$ and hence $\bPhi = \frac{1}{2}(\tr\bPhi)\bI_2 = 0$, a contradiction), so $\cos(2\beta) > 0$. If $D > 0$, then $|\sin(2\beta)| < (\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$ strictly; if $D = 0$, then \eqref{eq:thm1_phi} gives $\bPhi = \lambda\bI_2$ ($\lambda = \frac{1}{2}\tr\bPhi > 0$), so $\Phi_{\max} = \Phi_{\min} = \lambda$ and $\beta = 0$.
($\Leftarrow$) Conversely, suppose $\bPhi \neq 0$ satisfies \eqref{eq:thm1_beta}. Then $\det\bPhi \ge 0$ and $\tr\bPhi = (\Phi_{\max}+\Phi_{\min})\cos(2\beta) > 0$. In the strict branch $|\sin(2\beta)| < (\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$, the identity above gives $D > 0$, so \eqref{eq:thm1_phi} holds with distinct nonnegative eigenvalues (note this includes positive rank-1 diagonalizable matrices such as $\operatorname{diag}(1,0)$, where $\cos(2\beta)=1>0$ and $|\sin(2\beta)|=0<1$, while strictly excluding both $\begin{pmatrix}1&1\\0&1\end{pmatrix}$ where $|\sin(2\beta)| = 1/\sqrt{5} = (\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$ with $\Phi_{\max}\neq\Phi_{\min}$, and $\begin{pmatrix}0&1\\0&0\end{pmatrix}$ where $\cos(2\beta)=0$ and $\Phi_{\max}\neq\Phi_{\min}$, as well as $\operatorname{diag}(2,-1)$ where $\det\bPhi < 0$). In the scalar branch $\Phi_{\max}=\Phi_{\min}=:\lambda > 0$ and $\beta = 0$, we have $\tr\bPhi = 2\lambda$, $\Phi_{12}=\Phi_{21}$, and $\det\bPhi = \lambda^2$, so $(\Phi_{11}-\Phi_{22})^2 + 4\Phi_{12}^2 = (\tr\bPhi)^2 - 4\det\bPhi = 0$, forcing $\bPhi = \lambda\bI_2 = \frac{1}{2}(\tr\bPhi)\bI_2$ and establishing \eqref{eq:thm1_phi}. Algebraic sharpness of the passive-matrix cone is witnessed explicitly by the strictly-SPD family $\bX_W = \operatorname{diag}(1,\varepsilon)$ and $\bY_W = \begin{pmatrix}1 & \sqrt{\varepsilon}/2 \\ \sqrt{\varepsilon}/2 & \varepsilon\end{pmatrix}$ ($0 < \varepsilon < 1$), for which $|\sin(2\beta)|/[(\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})] = (1-\varepsilon)/(1+\varepsilon) \to 1$ as $\varepsilon \downarrow 0$.

\textbf{Step 1.3 (Global uniform-$\Hvec_0$ port-flux balance and planar DC logarithmic-spiral obstruction).}
Splitting $\int_{\T^2}s_{\mathrm{Re}}\,dS = \int_{\T^2\setminus\Sigma_-^{\mathrm{Re}}}s_{\mathrm{Re}}\,dS - \int_{\Sigma_-^{\mathrm{Re}}}|s_{\mathrm{Re}}|\,dS$ and equating to the real part of \eqref{eq:L0B_energy} yields the first equality in \eqref{eq:thm1_flux}; repeating for $s_{\mathrm{Im}}$ yields the second.

For the planar DC logarithmic-spiral obstruction (following Cherkaev \& Pruss \cite{CherkaevPruss2013}), fix any $\kappa > 1$ and $\sigma_g > 0$, set $\tilde{c} := \frac{\kappa+1}{2\sqrt{\kappa}}$, $\tilde{s} := \frac{\kappa-1}{2\sqrt{\kappa}}$ ($\tilde{c}^2-\tilde{s}^2=1$), and define $\bsigma$ on $\R^2$ equal to $\sigma_g\bI_2$ for $r<r_0$ and $r>R$, and equal to $\sigma_g\bR(\theta+\pi/4)\operatorname{diag}(\sqrt{\kappa},1/\sqrt{\kappa})\bR(\theta+\pi/4)^\top$ in the annulus $r_0<r<R$ (constant polar components $\sigma_{rr}=\sigma_{\theta\theta}=\sigma_g\tilde{c}$, $\sigma_{r\theta}=\sigma_{\theta r}=\sigma_g\tilde{s}$). The DC conduction equation $\nabla\cdot(\bsigma\nabla u)=0$ (with $\Evec = +\nabla u$, $\Jvec = \bsigma\nabla u$) in $r_0<r<R$ becomes $\tilde{c}(r^2\partial_r^2 u + r\partial_r u + \partial_\theta^2 u) + 2\tilde{s}\,r\partial_r\partial_\theta u = 0$, solved exactly by $u_{\mathrm{ann}}(r,\theta) = \Reop(r^{\gamma_+}e^{i\theta})$ with $\gamma_+ = \tilde{c}^{-1} - i\tilde{s}\tilde{c}^{-1} = \frac{2\sqrt{\kappa}}{\kappa+1} - i\frac{\kappa-1}{\kappa+1}$. Its radial current density satisfies $\tilde{c}\gamma_+ + i\tilde{s} = 1$ identically, so $J_{r,\mathrm{ann}} = \sigma_g\Reop(r^{\gamma_+-1}e^{i\theta})$. Matching to uniform fields $u_{\mathrm{ext}} = \Reop(R^{\gamma_+-1}r e^{i\theta})$ ($r>R$) and $u_{\mathrm{in}} = \Reop(r_0^{\gamma_+-1}r e^{i\theta})$ ($r<r_0$) satisfies exact continuity of both $u$ and $J_r$ at $r=r_0,R$ with zero exterior perturbation. The exact core-to-exterior electric-field ratio is therefore $(r_0/R)^{\gamma_+-1}$. Choosing $R/r_0 = \exp(\pi\frac{\kappa+1}{\kappa-1})$ rotates the core field by $\Delta\theta = \frac{\kappa-1}{\kappa+1}\ln(R/r_0) = \pi$, giving $\Evec_{\mathrm{core}} = -\alpha\Evec_0$ with amplified magnitude $\alpha = (R/r_0)^{1-2\sqrt{\kappa}/(\kappa+1)} = \exp(\pi\frac{\sqrt{\kappa}-1}{\sqrt{\kappa}+1}) > 1$ (e.g.\ $\alpha \approx 2.3205$ at $\kappa=3$ and $\alpha = e^{\pi/3} \approx 2.8497$ at $\kappa=4$). By rank-1 lamination \cite{Milton2002}, an equal-fraction laminate of two isotropic phases $\sigma_{\min},\sigma_{\max}$ ($\kappa_{\mathrm{iso}} := \sigma_{\max}/\sigma_{\min} > 1$) yields an anisotropic annulus with effective tensor contrast $\kappa_{\mathrm{eff}} = (\kappa_{\mathrm{iso}}+1)^2/(4\kappa_{\mathrm{iso}}) > 1$ and determinant $\sigma_{\min}\sigma_{\max} = \sigma_g^2$, realizing the exact planar DC reversal whenever the core and exterior carry $\sigma_g = \sqrt{\sigma_{\min}\sigma_{\max}}$.
\end{proof}

\section{Proof of Theorem~2: 3D Multi-Mode Depth Ceiling and Global Conductance Floor}
\label{sec:proof_T2}

\begin{proof}
\textbf{Step 2.1 (Spherical multi-mode burial-depth ceiling, feature-map saturation, and Remark~\ref{rem:thm2_examples}).}
Let $\phi_j(\tau) := \frac{i\omega_j\tau}{1+i\omega_j\tau}$. For any $\vvec_0,\vvec_1,\dots,\vvec_N \in \C^M$,
\[
0 \le \int_{(0,\infty)}\left(\vvec_0 + \sum_{j=1}^N \phi_j(\tau)^*\vvec_j\right)^\dagger d\mathcal{M}(\tau) \left(\vvec_0 + \sum_{k=1}^N \phi_k(\tau)^*\vvec_k\right)
= \begin{pmatrix} \vvec_0^\dagger & \vvec^\dagger \end{pmatrix} \begin{pmatrix} \bM_{\mathrm{tot}} & \qvec^\dagger \\ \qvec & \bG \end{pmatrix} \begin{pmatrix} \vvec_0 \\ \vvec \end{pmatrix}.
\]
Combining with $\bM_{\mathrm{tot}} \preceq \bQ_\infty(r_{\max})$ from Master Lemma~\ref{lem:master}(A)(ii) and applying the generalized Schur complement theorem \cite{Albert1969} yields \eqref{eq:thm2_depth_block} (with $\ran\qvec\subseteq\ran\bG$ implied by block positivity). Restricting \eqref{eq:thm2_depth_block} to $N=1$ and the single diagonal entry $\alpha = (\ell,m)$ (where $\bG_{11} = \Reop\bQt(\omega)$ and $\Reop Q_{\ell m,\ell m}(\omega) > 0$) gives $\frac{\ell}{\ell+1}(r_{\max}/a)^{2\ell+1} \ge |Q_{\ell m,\ell m}(\omega)|^2/\Reop Q_{\ell m,\ell m}(\omega)$, solving for $r_{\max}$ to yield \eqref{eq:thm2_depth_scalar}. For any target mode $\alpha=(\ell,m)$ and $\bG\succ 0$, partitioning the $NM$ stacked rows into $\mathcal{R}_\alpha$ and $\mathcal{R}_{\setminus\alpha}$ with Schur complement $\mathbf{S}_{\setminus\alpha} \succ 0$ directly yields \eqref{eq:thm2_strict_schur}. At $N=1$, $\mathbf{r}_\alpha = i\big(\Imop\qvec_{\alpha^c\alpha} - \frac{\Imop q_{\alpha\alpha}}{\Reop q_{\alpha\alpha}}\Reop\qvec_{\alpha^c\alpha}\big)$, so $\mathbf{r}_\alpha\neq 0 \iff \Imop(Q_{\ell m,\ell m}(\omega)^*\widetilde{Q}_{\ell m,\ell'm'}(\omega)) \neq 0$ for some $(\ell',m')\neq(\ell,m)$.

For the general tightening criterion, note that $r \mapsto \bQ_\infty(r) = \operatorname{diag}\!\bigl(\frac{\ell}{\ell+1}(r/a)^{2\ell+1}\bigr)$ is continuous and strictly increasing in the Loewner order on $[0,a]$, so $\{r\in[0,a] : \bQ_\infty(r) \succeq \qvec^\dagger\bG^+\qvec\} = [r_{\mathrm{joint}}, a]$ is a closed interval (nonempty since $r=a$ is feasible for physical data). Hence $r_{\mathrm{joint}} > r_*$ if and only if $r_*$ is infeasible, i.e.\ $\lambda_{\min}(\bQ_\infty(r_*) - \qvec^\dagger\bG^+\qvec) < 0$. To prove the single-mode spanning saturation and rank dichotomy, let $\mathcal{H}_{\mathrm{act}} := \bigoplus_{k\in\mathcal{K}}\operatorname{ran}\bM_k$ be the external $\ell^2$-orthogonal direct sum ($\dim\mathcal{H}_{\mathrm{act}} = d_{\mathrm{act}} := \sum_{k\in\mathcal{K}}\operatorname{rank}\bM_k \in \{0,1,\dots\}\cup\{\infty\}$) and define bounded linear maps $\mathbf{W}_0 : \C^M \to \mathcal{H}_{\mathrm{act}}$ by $\mathbf{W}_0\evec_\beta := (\bM_k^{1/2}\evec_\beta)_{k\in\mathcal{K}}$ and $\mathbf{U} : \C^{NM} \to \mathcal{H}_{\mathrm{act}}$ by $\mathbf{U}\evec_{j,\beta} := \mathbf{u}_{j,\beta} := (\phi_j(\tau_k)^*\bM_k^{1/2}\evec_\beta)_{k\in\mathcal{K}}$ (bounded since $|\phi_j(\tau)|\le 1$ and $\sum_{k\in\mathcal{K}}\|\bM_k^{1/2}\evec_\beta\|^2 = (\bM_{\mathrm{tot}})_{\beta\beta} < \infty$). Direct inner-product expansion gives $(\mathbf{U}^\dagger\mathbf{U})_{(j,\beta),(l,\gamma)} = \sum_{k\in\mathcal{K}}\phi_j(\tau_k)\phi_l(\tau_k)^*(\bM_k)_{\beta\gamma} = (\bG_{jl})_{\beta\gamma}$, $(\mathbf{U}^\dagger\mathbf{W}_0)_{(j,\beta),\gamma} = \sum_{k\in\mathcal{K}}\phi_j(\tau_k)(\bM_k)_{\beta\gamma} = \qvec_{(j,\beta),\gamma}$, and $\mathbf{W}_0^\dagger\mathbf{W}_0 = \bM_{\mathrm{tot}}$. Because $\operatorname{ran}\mathbf{U} \subseteq \mathcal{H}_{\mathrm{act}}$ is finite-dimensional, SVD gives $\mathbf{U}(\mathbf{U}^\dagger\mathbf{U})^+\mathbf{U}^\dagger = P_{\operatorname{ran}\mathbf{U}}$, hence $\qvec^\dagger\bG^+\qvec = \mathbf{W}_0^\dagger P_{\operatorname{ran}\mathbf{U}}\mathbf{W}_0$, and likewise on rows $\mathcal{R}_\alpha$ (setting $\mathbf{U}_\alpha := \mathbf{U}|_{\mathcal{R}_\alpha}$), $\qvec_{\mathcal{R}_\alpha,\alpha}^\dagger\bG_{\mathcal{R}_\alpha,\mathcal{R}_\alpha}^+\qvec_{\mathcal{R}_\alpha,\alpha} = (\mathbf{W}_0\evec_\alpha)^\dagger P_{\operatorname{ran}\mathbf{U}_\alpha}(\mathbf{W}_0\evec_\alpha)$. Whenever $\operatorname{ran}\mathbf{U}_\alpha = \mathcal{H}_{\mathrm{act}}$ (requiring $d_{\mathrm{act}} \le N$), we have $P_{\operatorname{ran}\mathbf{U}_\alpha} = I_{\mathcal{H}_{\mathrm{act}}} = P_{\operatorname{ran}\mathbf{U}}$, so the single-mode bound already equals $\|\mathbf{W}_0\evec_\alpha\|_{\mathcal{H}_{\mathrm{act}}}^2 = (\bM_{\mathrm{tot}})_{\alpha\alpha}$, the joint bound equals $\bM_{\mathrm{tot}}$, and $\operatorname{rank}\bG = \operatorname{rank}\mathbf{U} = d_{\mathrm{act}} \le N$. Since $\bG$ is $(NM)\times(NM)$ Hermitian PSD, $\bG \succ 0 \iff d_{\mathrm{act}} = NM \iff M = 1 \text{ and } d_{\mathrm{act}} = N$; equivalently, $\bG$ is singular whenever $M > 1$ or $d_{\mathrm{act}} < N$ (e.g.\ for a uniform surface sheet with $d_{\mathrm{act}}=1$, $M=1$, $N=2$ at $\omega_1\tau=1$, $\omega_2\tau=2$, $\bG = \begin{pmatrix} 1/4 & (3+i)/10 \\ (3-i)/10 & 2/5 \end{pmatrix}$ has $\det\bG = 0$ and $\operatorname{rank}\bG = 1 < 2$).

We now verify the three worked regimes of Remark~\ref{rem:thm2_examples}:
\begin{itemize}
\item \emph{Remark~\ref{rem:thm2_examples}(i) ($45^\circ$-tilted rank-1 surface sheet):} Introduce rotated Cartesian coordinates $(x',y',z')$ with $\hat{\mathbf{z}}' = \uvec := (\xhat+\zhat)/\sqrt{2}$, $\hat{\mathbf{x}}' = (\xhat-\zhat)/\sqrt{2}$, $\hat{\mathbf{y}}' = \yhat$, and spherical coordinates $(r,\theta',\varphi')$ about $\hat{\mathbf{z}}'$, so $\bS = S_0\phihat'\phihat'^\top$ on $\Gamma$ over vacuum $\bsigma\equiv 0$. For the axial uniform dipole field $\Bvec_{\mathrm{ext}} = B_0\hat{\mathbf{z}}'$, $\Avec_{\mathrm{ext}} = \frac{1}{2}B_0 r\sin\theta'\phihat'$ satisfies $\nabla_\Gamma\cdot(\bS\Avec_{\mathrm{ext},t}) = 0$, matching the uniform thin-shell response $\widetilde{Q}_{z'z'}(\omega) = \frac{1}{2}\frac{i\omega\tau}{1+i\omega\tau}$ ($\tau = \mu_0 S_0 a/3$). For the two transverse uniform dipole excitations $\Bvec_{\mathrm{ext}} = B_0\hat{\mathbf{x}}'$ and $B_0\hat{\mathbf{y}}'$ ($\Avec_{\mathrm{ext}} = \frac{1}{2}\Bvec_{\mathrm{ext}}\times\rvec$), the smooth degree-2 potentials $\psi_1 := \frac{1}{2}B_0 y'z'$ and $\psi_2 := -\frac{1}{2}B_0 x'z'$ on $\overline{B}_a$ satisfy $\frac{1}{2}(\hat{\mathbf{x}}'\times\rvec)+\nabla(\frac{1}{2}y'z') = y'\hat{\mathbf{z}}' \perp \phihat'$ and $\frac{1}{2}(\hat{\mathbf{y}}'\times\rvec)+\nabla(-\frac{1}{2}x'z') = -x'\hat{\mathbf{z}}' \perp \phihat'$ identically, whence $\bS(\Avec_{\mathrm{ext},t}+\nabla_\Gamma\psi_j)\equiv 0$ on $\Gamma$, giving $\gvec_{\mathrm{ext}} = P_{0,\bS}^\perp\mathbf{a}_{\mathrm{ext}} = 0$ and $\Avec_{\mathrm{ind}}\equiv 0$ by Step~0A.1. Thus $\bQt'(\omega) = \operatorname{diag}(0,0,\frac{1}{2}\frac{i\omega\tau}{1+i\omega\tau})$ in $(\hat{\mathbf{x}}',\hat{\mathbf{y}}',\hat{\mathbf{z}}')$, and rotating back to $(x,y,z)$ gives $\bQt_{(x,y,z)}(\omega) = \frac{1}{2}\uvec\uvec^\top\frac{i\omega\tau}{1+i\omega\tau}$. Restricting to $(x,y)$ gives $\operatorname{diag}(\frac{1}{4},0)\frac{i\omega\tau}{1+i\omega\tau}$ (both single-mode and joint bounds yield $\frac{1}{2}(r_{\max}/a)^3 \ge \frac{1}{4} \iff r_{\max}/a \ge 2^{-1/3}$), whereas restricting to $(x,z)$ gives $\frac{1}{2}\vvec_+\vvec_+^\top\frac{i\omega\tau}{1+i\omega\tau}$ ($\lambda_{\max}(\bM_{\mathrm{tot}}) = \frac{1}{2}$, forcing $\frac{1}{2}(r_{\max}/a)^3 \ge \frac{1}{2} \iff r_{\max}/a = 1$).
\item \emph{Remark~\ref{rem:thm2_examples}(ii) (two-atom $2\times 2$ spectral measures):} For any two distinct relaxation times $\tau_1 \neq \tau_2 > 0$ and two distinct frequencies $\omega_1 \neq \omega_2 > 0$, $\phi_1(\tau_1)\phi_2(\tau_2) - \phi_2(\tau_1)\phi_1(\tau_2) = \frac{i\,\omega_1\omega_2\tau_1\tau_2(\omega_2-\omega_1)(\tau_2-\tau_1)}{(1+i\omega_1\tau_1)(1+i\omega_2\tau_1)(1+i\omega_1\tau_2)(1+i\omega_2\tau_2)} \neq 0$ (and likewise for its complex conjugate), so whenever both rank-1 atoms project non-trivially onto mode $\alpha=1$, $\{\mathbf{u}_{j,1}\}_{j=1}^N$ ($N\ge 2$) spans the $2$-dimensional space $\mathcal{H}_{\mathrm{act}}$. For $\bM_\pm = 0.2\,\vvec_\pm\vvec_\pm^\top$, $\bM_{\mathrm{tot}} = 0.2\,\bI_2$ gives $\operatorname{rank}\bG = 2 < 2N$ and zero radius improvement at $N\ge 2$, whereas at $N=1$ ($\omega=1,\tau_+=1,\tau_-=2$), $Q_{11}(1) = 0.1(\frac{i}{1+i}+\frac{2i}{1+2i}) = \frac{13+9i}{100}$ yields $|Q_{11}|^2/\Reop Q_{11} = \frac{5}{26} < 0.2$ while $\operatorname{span}\{\mathbf{u}_{1,1},\mathbf{u}_{1,2}\} = \mathcal{H}_{\mathrm{act}}$ yields $\qvec^\dagger\bG^{-1}\qvec = 0.2\,\bI_2$. For the $30^\circ/60^\circ$ sum $\bM_1 = 0.2\nvec_1\nvec_1^\top$, $\bM_2 = 0.2\nvec_2\nvec_2^\top$, $\bM_{\mathrm{tot}} = 0.2\begin{pmatrix}1 & \sqrt{3}/2 \\ \sqrt{3}/2 & 1\end{pmatrix}$ has diagonal $0.2$ and $\lambda_{\max}(\bM_{\mathrm{tot}}) = \frac{2+\sqrt{3}}{10}$, giving $\lambda_{\min}(\bQ_\infty(r_*)-\bM_{\mathrm{tot}}) = 0.2 - \frac{2+\sqrt{3}}{10} < 0$ at the single-mode radius $r_*/a = (0.4)^{1/3}$.
\item \emph{Remark~\ref{rem:thm2_examples}(iii) (same-phase higher-degree tightening):} For the $2$-mode eccentric-core block $\bQt(\omega) = T\operatorname{diag}(q_1,q_2)T^\top$ on $\{(1,0),(2,0)\}$ with $T = \begin{pmatrix} (r_c/a)^{3/2} & 0 \\ 2(d/a)(r_c/a)^{3/2} & (r_c/a)^{5/2} \end{pmatrix}$ ($d,r_c,\sigma > 0$, $r_c+d\le a$, where $q_\ell$ is the centered-sphere response at radius $r_c$ with $\Reop q_\ell > 0$, so $\bG = T\operatorname{diag}(\Reop q_1,\Reop q_2)T^\top \succ 0$ at $N=1$), $\widetilde{Q}_{21} = 2(d/a)\widetilde{Q}_{11}$ is a real multiple of $\widetilde{Q}_{11}$, giving $\Imop(\widetilde{Q}_{11}^*\widetilde{Q}_{21}) = 0$ and $\mathbf{r}_1 = 0$ (no conditional increase in the $(1,1)$ diagonal bound). Yet $\mathbf{P} := \qvec^\dagger\bG^{-1}\qvec = T\operatorname{diag}(|q_1|^2/\Reop q_1, |q_2|^2/\Reop q_2)T^\top$ has nonzero off-diagonal entry $P_{12} = 2(d/a)P_{11} > 0$: hence even at the combined diagonal radius $r_{\mathrm{diag}} := \max\bigl((2P_{11})^{1/3}, (\frac{3}{2}P_{22})^{1/5}\bigr)a$ (which already satisfies all single-mode diagonal constraints since $P_{22} \ge |\widetilde{Q}_{22}|^2/\Reop\widetilde{Q}_{22}$ by \eqref{eq:thm2_strict_schur}), one diagonal entry of $\bQ_\infty(r_{\mathrm{diag}}) - \mathbf{P}$ vanishes while the off-diagonal entry is $-P_{12} \neq 0$, giving $\det(\bQ_\infty(r_{\mathrm{diag}}) - \mathbf{P}) = -P_{12}^2 < 0$ and therefore $\lambda_{\min}(\bQ_\infty(r_{\mathrm{diag}}) - \mathbf{P}) < 0$, strictly tightening $r_{\max}$ above $r_{\mathrm{diag}}$.
\end{itemize}

\textbf{Step 2.2 (Spherical conductance floor and Uns\"old isotropy).}
Setting $\psi_j(\tau) := (1+i\omega_j\tau)^{-1}$, the Gram matrix of $\{1,\psi_1^*,\dots,\psi_N^*\}$ against the positive weighted measure $\tau\,d\mathcal{M}(\tau)$ has $(0,0)$ block $\bL_1$, $(j,0)$ block $\mathbf{F}(\omega_j)$, and $(j,k)$ block $\bH_{jk}$, proving \eqref{eq:thm2_L1}. Dividing \eqref{eq:L0A_primal} by $s>0$ and taking $s\downarrow 0$ (inserting $\Avec_{\mathrm{ind}}=0$, $\psi=0$) gives
\[
\begin{aligned}
\frac{a^3}{\mu_0}\beps^\top\bL_1\beps &= \inf_{\psi\in C^\infty(\overline{B}_a;\R)}\|(\Avec_{\mathrm{ext}}+\nabla\psi,\Avec_{\mathrm{ext},t}+\nabla_\Gamma\psi)\|_{\bsigma,\bS}^2 \\
&\le \int_{B_a}\Avec_{\mathrm{ext}}^\top\bsigma\Avec_{\mathrm{ext}}\,dV + \int_\Gamma\Avec_{\mathrm{ext},t}^\top\bS_{\mathrm{surf}}\Avec_{\mathrm{ext},t}\,dS.
\end{aligned}
\]
For fixed degree $\ell \ge 1$, the Uns\"old spherical-harmonic addition theorem yields the pointwise tangential isotropy identity
\begin{equation}
\label{eq:unsold}
\begin{aligned}
\sum_{m=-\ell}^\ell (\rhat\times\nabla_{S^2}Y_{\ell m})(\rhat\times\nabla_{S^2}Y_{\ell m})^\top &= \frac{\ell(\ell+1)(2\ell+1)}{8\pi}\left(\bI_3-\rhat\rhat^\top\right), \\
\sum_{m=-\ell}^\ell \That_{\ell m}\That_{\ell m}^\top &= \frac{2\ell+1}{8\pi}\left(\bI_3-\rhat\rhat^\top\right).
\end{aligned}
\end{equation}
Summing $\frac{a^3}{\mu_0}(\bL_1)_{\ell m,\ell m}$ over $m = -\ell,\dots,\ell$ cancels $(2\ell+1)$ and gives $\frac{a^3}{\mu_0}\tr_\ell(\bL_1) \le \frac{\ell a^4}{\ell+1}\mathcal{S}_{2\ell}[\bsigma,\bS_{\mathrm{surf}}]$. Since $\supp\bsigma \subseteq \overline{B_{r_{\max}}}$ (and $\bS_{\mathrm{surf}} = 0$ whenever $r_{\max} < a$), $(r/a)^{2\ell+2} \le (r_{\max}/a)^{2\ell+2}$ and $(r/a)^{2\ell}\le(r_{\max}/a)^{2\ell}$ yield \eqref{eq:thm2_cond} for $r_{\max}>0$. For the single zonal mode $(1,0)$, $Y_{10} = \sqrt{3/(4\pi)}\cos\theta$ gives $\Avec_{\mathrm{ext},10} = -\frac{a}{2\sqrt{4\pi}}(r/a)\sin\theta\,\phihat$, yielding $\frac{a^3}{\mu_0}(L_1)_{10,10} \le \frac{a^4}{6}\mathcal{S}_{10}[\bsigma,\bS_{\mathrm{surf}}]$, and $\sin^2\theta \le 1$ gives $\mathcal{S}_{10}[\bsigma,\bS_{\mathrm{surf}}] \le \frac{3}{2}[\int_0^{r_{\max}}(r/a)^4\bar{\sigma}_{\varphi\varphi}(r)\,dr + \bar{S}_{\mathrm{surf},\varphi\varphi}]$. Writing $Q_{10}(\omega) = \frac{1}{2}A e^{i\phi}$ ($0<A<1$, $\phi\in(0,\pi/2)$ since $d\mathcal{M}_{10}\neq 0$), the support bound $r_{\max}\le a$ implies $\frac{1}{2} \ge \frac{|Q_{10}|^2}{\Reop Q_{10}} = \frac{A}{2\cos\phi}$, so $\cos\phi \ge A$ and $0 < \sin\phi \le \sqrt{1-A^2}$, establishing the phase-free conductance floor in \eqref{eq:thm2_zonal}. For a thin spherical shell of radius $r_0$, thickness $\delta\to 0$, and conductance $S$, $Q_\ell(\omega) \to \frac{\ell}{\ell+1}(r_0/a)^{2\ell+1}\frac{i\omega\tau_\ell}{1+i\omega\tau_\ell}$ with $\tau_\ell = \frac{\mu_0 S r_0}{2\ell+1}$, approaching simultaneous equality in the augmented-PSD and Moore--Penrose bounds at every $\omega > 0$ and $\ell \ge 1$ (justified for multi-frequency $N>1$ by squeezing the Moore--Penrose lower bound between any single-frequency lower bound and the physical upper bound $\bQ_\infty(r_0)$ or $\mathcal{S}_{2\ell}$, avoiding pseudoinverse discontinuity across rank drops; and attained identically in the sheet-measure class, where $r_0=a$ gives $A=\cos\phi$ and saturates the phase-free conductance floor, with $\operatorname{rank}\bG,\operatorname{rank}\bH\le M<NM$ for $N>1$).

\textbf{Step 2.3 (Periodic MT bounds).}
From Step~1.1 and Master Lemma~\ref{lem:master}(B)(iii), $\bK^{(1)} \succeq \mathbf{1}\mathbf{1}^\top\otimes\bA_0 \succeq \mathbf{1}\mathbf{1}^\top\otimes h_0\bI_2$; applying Schur complement when $\bK^{(1)} \succ 0$ gives \eqref{eq:thm2_mt_depth}. In Regime~(II), isolating the $\lambda=0$ atom $\bM_0 = (\mu_0\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top)^{-1}$ in $\bK^{(0)}$ yields $\bK^{(0)} \succeq \evec_0\bM_0\evec_0^\top$, hence
\[
\bR\bS_{\mathrm{eff}}^{\mathrm{DC}}\bR^\top = (\mu_0\bM_0)^{-1} \succeq \mu_0^{-1}\evec_0^\top(\bK^{(0)})^+\evec_0;
\]
conjugating by $\bR^\top(\cdot)\bR$ gives $\bS_{\mathrm{eff}}^{\mathrm{DC}} \succeq \mu_0^{-1}\bR^\top(\evec_0^\top(\bK^{(0)})^+\evec_0)\bR$. By the DC Dirichlet minimum-dissipation principle ($\psi=0$ trial in \eqref{eq:Seff_DC_def}), $\overline{\Evec}_h^\top\bS_{\mathrm{eff}}^{\mathrm{DC}}\overline{\Evec}_h \le \overline{\Evec}_h^\top\overline{\bS}_{\mathrm{arith}}\overline{\Evec}_h$, proving \eqref{eq:thm2_mt_cond}. A uniform thin horizontal sheet $\bS$ at depth $h_0$ has $\bCb(\omega) = h_0\bI_2 + (i\omega\mu_0\bR\bS\bR^\top)^{-1}$ and approaches (in $L^\infty$) or attains (in the sheet-measure class) simultaneous equality in the augmented-PSD and Moore--Penrose forms (with $\bK^{(1)}=\mathbf{1}\mathbf{1}^\top\otimes h_0\bI_2$ singular for $N>1$ and $0$ at $h_0=0$).
\end{proof}

\section{Proof of Theorem~3: 3D Price--Ashour Ocean--Continent Screening Sandwich}
\label{sec:proof_T3}

\begin{proof}
\textbf{Step 3.1 (Uniform infinite-dimensional Cayley coercivity on $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ and finite-mode invertibility).}
In the orthonormal basis $\{\That_{\ell m},\Phat_{\ell m}\}$ on $\Gamma = S^2_a$, the expansion coefficients of $-\Evec_t^{\mathrm{tor}}(a) = \sum e_{\ell m}\That_{\ell m}$ and $-\rhat\times\Hvec_t(a^+) = \sum h_{\ell m}\That_{\ell m}$ (equivalently $-\Hvec_t(a^+) = \mu_0^{-1}\nabla_\Gamma V = \sum h_{\ell m}\Phat_{\ell m}$) are
\[
e_{\ell m} = \frac{i\omega a}{\sqrt{\ell(\ell+1)(2\ell+1)}}\left(\ell\tilde{\varepsilon}_{\ell m} - (\ell+1)\tilde{\iota}_{\ell m}\right), \qquad
h_{\ell m} = \frac{\sqrt{\ell(\ell+1)}}{\mu_0\sqrt{2\ell+1}}\left(\tilde{\varepsilon}_{\ell m} + \tilde{\iota}_{\ell m}\right).
\]
At $i\omega = s > 0$, Step~0A.1 gives $\frac{a^3}{\mu_0}\beps^\top\bQt(-is)\beps = \langle\Avec_{\mathrm{ext}}^{\mathrm{PC}}, s\mathcal{T}(I+s\mathcal{T})^{-1}\Avec_{\mathrm{ext}}^{\mathrm{PC}}\rangle_{\mathcal{V}}$ with $\|\mathcal{T}\| = \|\mathcal{S}\| < \infty$ independent of degree $\ell$. Hence, setting $\theta_s := \frac{s\|\mathcal{S}\|}{1+s\|\mathcal{S}\|} \in [0,1)$, the infinite-dimensional operator $\bQt(-is)$ obeys the uniform bound
\[
0 \;\preceq\; \bQt(-is) \;\preceq\; \theta_s\,\bQ_\infty(a) = \theta_s\,\bD_\ell\bD_{\ell+1}^{-1} \qquad (\theta_s < 1).
\]
Consequently, $\bI \preceq \bI+\bQt(-is) \preceq \bD_{\ell+1}^{-1}(\bD_{\ell+1}+\theta_s\bD_\ell) \preceq 2\bI$ is bounded, self-adjoint, and boundedly invertible on $\ell^2$. Reversing Loewner order under operator inversion and conjugating by $\bD_{2\ell+1}^{1/2}$ shows that $\mathbf{B} := \bD_{2\ell+1}^{1/2}(\bI+\bQt(-is))^{-1}\bD_{2\ell+1}^{1/2} - \bD_{\ell+1}$ satisfies
\[
\frac{1-\theta_s}{2}\,\bD_\ell \;\preceq\; (1-\theta_s)\bD_\ell\bD_{\ell+1}(\bD_{\ell+1}+\theta_s\bD_\ell)^{-1} \;\preceq\; \mathbf{B} \;\preceq\; \bD_{2\ell+1}-\bD_{\ell+1} = \bD_\ell.
\]
Hence $\bD_\ell^{-1/2}\mathbf{B}\bD_\ell^{-1/2}$ is bounded, self-adjoint, and strictly coercive on $\ell^2$ with spectrum in $[\frac{1-\theta_s}{2},1]$, so $\mathbf{B}^{-1}$ exists as a bounded self-adjoint operator on the weighted $\ell^2$ space and $\bY_{\mathrm{ext}}(-is) = \frac{1}{s\mu_0 a}\bD_{\sqrt{\ell(\ell+1)}}\mathbf{B}^{-1}\bD_{\sqrt{\ell(\ell+1)}}$ in \eqref{eq:thm3_cayley} obeys the uniform infinite-dimensional two-sided coercivity estimate
\[
\frac{1}{s\mu_0 a}\,\bD_{\ell+1} \;\preceq\; \bY_{\mathrm{ext}}(-is) \;\preceq\; \frac{2(1+s\|\mathcal{S}\|)}{s\mu_0 a}\,\bD_{\ell+1}.
\]
Thus $\bY_{\mathrm{ext}}(-is) : \mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma) \to \mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$ is a bounded, symmetric, coercive isomorphism (equivalently a densely defined positive self-adjoint operator on the closed toroidal subspace $\mathcal{H}_{\mathrm{tor}}(\Gamma) \subsetneq L^2_t(\Gamma)$ with form domain $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$). On any finite mode set $\mathcal{I}$ and any real frequency $\omega > 0$, $\Reop(\beps^\dagger(\bI+\bQt_{\mathcal{I}\mathcal{I}}(\omega))\beps) \ge \|\beps\|^2 > 0$, and
\[
\bD_{\ell+1}^{1/2}\!\left(\bQ_\infty(a)-\Reop\bQt_{\mathcal{I}\mathcal{I}}(\omega)\right)\!\bD_{\ell+1}^{1/2} = \bD_{\ell+1}^{1/2}\!\left((\bQ_\infty(a)-\bM_{\mathrm{tot}}) + \int_{(0,\infty)}\frac{d\mathcal{M}(\tau)}{1+\omega^2\tau^2}\right)\!\bD_{\ell+1}^{1/2} \succ 0
\]
(a null vector would require both $\beps^\dagger d\mathcal{M}\beps = 0$ and $\beps^\dagger\bM_{\mathrm{tot}}\beps = \beps^\dagger\bQ_\infty(a)\beps > 0$, a contradiction); hence both matrices remain strictly invertible at every $\omega > 0$ on every finite mode set $\mathcal{I}$.

To prove the finite-mode elimination identity \eqref{eq:thm3_schur_eff} at $i\omega = s > 0$, combine the mode formulas for $h_{\ell m}$ and $e_{\ell m}$ with $\bD_{\mathrm{ext}} := \operatorname{diag}(\frac{\ell}{s\mu_0 a})$: the $\tilde{\iota}_{\ell m}$ terms cancel identically, yielding the exact operator equation $(\bY + \bD_{\mathrm{ext}})\evec = \mathbf{C}_s\beps$ from $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ to $\mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$, where $\mathbf{C}_s := \mu_0^{-1}\bD_{\sqrt{\ell(2\ell+1)/(\ell+1)}} : \ell^2 \to \mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$ is a diagonal isomorphism. Partitioning $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma) = \mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})} \oplus (\mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})})^\perp$ with $\mathcal{J} := \mathcal{I}^c$ and setting $\beps_{\mathcal{J}} = 0$ (so $\biota_{\mathcal{I}} = \bQt_{\mathcal{I}\mathcal{I}}(-is)\beps_{\mathcal{I}}$) gives $(\bY_{\mathcal{J}\mathcal{J}}+\bD_{\mathrm{ext},\mathcal{J}})\evec_{\mathcal{J}} = -\bY_{\mathcal{J}\mathcal{I}}\evec_{\mathcal{I}}$. Because $\bY + \bD_{\mathrm{ext}} \succeq \frac{1}{s\mu_0 a}\bD_{2\ell+1}$, the diagonal block $\bY_{\mathcal{J}\mathcal{J}}+\bD_{\mathrm{ext},\mathcal{J}}$ is a bounded, symmetric, coercive isomorphism on $(\mathcal{H}_{\mathrm{tor}}^{(\mathcal{I})})^\perp \cap \mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$, so eliminating $\evec_{\mathcal{J}}$ into the $\mathcal{I}$-block equation gives $(\bY_{\mathrm{eff},\mathcal{I}}(-is) + \bD_{\mathrm{ext},\mathcal{I}})\evec_{\mathcal{I}} = \mathbf{C}_{s,\mathcal{I}}\beps_{\mathcal{I}}$ with $\bY_{\mathrm{eff},\mathcal{I}}(-is) := \bY_{\mathcal{I}\mathcal{I}} - \bY_{\mathcal{I}\mathcal{J}}(\bY_{\mathcal{J}\mathcal{J}}+\bD_{\mathrm{ext},\mathcal{J}})^{-1}\bY_{\mathcal{J}\mathcal{I}} = \operatorname{Schur}_{\mathcal{J}}(\bY+\bD_{\mathrm{ext}}) - \bD_{\mathrm{ext},\mathcal{I}}$. Comparing with $\mathbf{h}_{\mathcal{I}} + \bD_{\mathrm{ext},\mathcal{I}}\evec_{\mathcal{I}} = \mathbf{C}_{s,\mathcal{I}}\beps_{\mathcal{I}}$ yields $\mathbf{h}_{\mathcal{I}} = \bY_{\mathrm{eff},\mathcal{I}}(-is)\evec_{\mathcal{I}}$, and inverting the $\mathcal{I}$-block pair $(\mathbf{h}_{\mathcal{I}},\evec_{\mathcal{I}})$ in terms of $\bQt_{\mathcal{I}\mathcal{I}}(-is)$ proves that \eqref{eq:thm3_cayley} evaluated on $\bQt_{\mathcal{I}\mathcal{I}}(-is)$ equals $\bY_{\mathrm{eff},\mathcal{I}}(-is)$ identically.

\textbf{Step 3.2 (First-principles proof of the shared-potential variational identity).}
At $i\omega = s > 0$, for any real toroidal trace $\Evec_t^{\mathrm{tor}} = -\sum_{\ell,m}e_{\ell m}\That_{\ell m}\in\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ and smooth $\phi_s\in C^\infty(\Gamma;\R)$, the tangential trace $\Evec_t := \Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s$ lies in the $H(\mathrm{curl},B_a)$ tangential trace space $H^{-1/2}(\mathrm{curl}_\Gamma,\Gamma)$ (equivalently $\rhat\times\Evec_t \in H^{-1/2}(\mathrm{div}_\Gamma,\Gamma)$ \cite{Monk2003}). Define
\[
\begin{aligned}
q_{\mathrm{ocean}}(\Evec_t) &:= \int_\Gamma\Evec_t^\top\bS_{\mathrm{surf}}\Evec_t\,dS, \\
q_{\mathrm{mantle},s}(\Evec_t) &:= \inf_{\substack{\Evec\in H(\mathrm{curl},B_a;\R) \\ \Evec_t|_\Gamma=\Evec_t}}\left\{\frac{1}{s\mu_0}\int_{B_a}|\nabla\times\Evec|^2\,dV + \int_{B_a}\Evec^\top\bsigma_m\Evec\,dV\right\}.
\end{aligned}
\]
We prove from first principles that for every $\evec\in\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ and arbitrary PSD $(\bsigma_m,\bS_{\mathrm{surf}})\in L^\infty$,
\begin{equation}
\label{eq:step32_var_id}
a^2\,\evec^\top\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec = \inf_{\phi_s\in C^\infty(\Gamma;\R)}\left\{q_{\mathrm{ocean}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s) + q_{\mathrm{mantle},s}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s)\right\} =: I(\evec).
\end{equation}
First, by the bounded coercive isomorphism of Step~3.1, $\mathbf{h} := \bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec \in \mathcal{H}^{-1/2}_{\mathrm{tor}}(\Gamma)$ satisfies $\sum(\ell+1)^{-1}h_{\ell m}^2 < \infty$; since $\frac{\sqrt{2\ell+1}}{\sqrt{\ell(\ell+1)}}\asymp(\ell+1)^{-1/2}$ and $\bI\preceq\bI+\bQt(-is)\preceq 2\bI$ on $\ell^2$, the corresponding external multipole vector $\beps := \mu_0(\bI+\bQt(-is))^{-1}\bD_{\sqrt{(2\ell+1)/(\ell(\ell+1))}}\mathbf{h}$ lies in $\ell^2$ (as does $\biota := \bQt(-is)\beps$), whence $\Avec_{\mathrm{ext}}^{\mathrm{PC}}(\beps)\in\mathcal{V}_{\R}$. Let $\Avec_{\mathrm{ind}}\in\mathcal{V}_{\R}$ and $\mathbf{E}_{\mathrm{pair}} = -s(\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}) = -s((\Avec_{\mathrm{ind}}|_{B_a},\Avec_{\mathrm{ind},t}|_\Gamma)+\mathbf{a}_{\mathrm{ext}}+\mathbf{g}_{\mathrm{grad}})\in\mathcal{G}_{\bsigma_m,\bS}^\perp$ be the unique global weak Amp\`ere solution of Step~0A.1 at $i\omega=s$, with $\Bvec_{\mathrm{tot}} := \Bvec_{\mathrm{ext}}+\Bvec_{\mathrm{ind}}$ on $B_a$. Using $\frac{1}{\mu_0}\int_{B_a}|\Bvec_{\mathrm{ext}}|^2\,dV = \frac{a^3}{\mu_0}\sum\frac{\ell}{2\ell+1}\tilde{\varepsilon}_{\ell m}^2$, the $H(\mathrm{div})$ Green cross-term $\frac{1}{\mu_0}\int_{B_a}\Bvec_{\mathrm{ext}}\cdot\Bvec_{\mathrm{ind}}\,dV = -\frac{1}{\mu_0}\langle\Bvec_{\mathrm{ind}}\cdot\rhat,V_{\mathrm{ext}}\rangle_\Gamma = -\frac{a^3}{\mu_0}\sum\frac{\ell+1}{2\ell+1}\tilde{\varepsilon}_{\ell m}\tilde{\iota}_{\ell m}$, the exterior induced energy $\frac{1}{\mu_0}\int_{r>a}|\Bvec_{\mathrm{ind}}|^2\,dV = \frac{a^3}{\mu_0}\sum\frac{\ell+1}{2\ell+1}\tilde{\iota}_{\ell m}^2$, and Master Lemma~\ref{lem:master}(A) ($\|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 + s^{-1}\|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma_m,\bS}^2 = \frac{a^3}{\mu_0}\beps^\top\biota$), expanding $\int_{B_a}|\Bvec_{\mathrm{tot}}|^2 = \int_{B_a}|\Bvec_{\mathrm{ext}}|^2 + 2\int_{B_a}\Bvec_{\mathrm{ext}}\cdot\Bvec_{\mathrm{ind}} + \mu_0\|\Avec_{\mathrm{ind}}\|_{\mathcal{V}}^2 - \int_{r>a}|\Bvec_{\mathrm{ind}}|^2$ yields the exact Cayley--energy identity
\[
\begin{aligned}
\frac{s}{\mu_0}\int_{B_a}|\Bvec_{\mathrm{tot}}|^2\,dV + \|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma_m,\bS}^2
&= \frac{sa^3}{\mu_0}\sum_{\ell,m}\frac{\ell\tilde{\varepsilon}_{\ell m}^2 - \tilde{\varepsilon}_{\ell m}\tilde{\iota}_{\ell m} - (\ell+1)\tilde{\iota}_{\ell m}^2}{2\ell+1} \\
&= \frac{sa^3}{\mu_0}\sum_{\ell,m}\frac{\bigl(\ell\tilde{\varepsilon}_{\ell m}-(\ell+1)\tilde{\iota}_{\ell m}\bigr)\bigl(\tilde{\varepsilon}_{\ell m}+\tilde{\iota}_{\ell m}\bigr)}{2\ell+1} = a^2\,\evec^\top\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec
\end{aligned}
\]
(explicitly, in vacuum $\biota=0$, $\bQt=0$, $\mathbf{E}_{\mathrm{pair}}=0$, yet the interior applied-field energy $\frac{sa^3}{\mu_0}\sum\frac{\ell}{2\ell+1}\tilde{\varepsilon}_{\ell m}^2 = a^2\sum\frac{\ell+1}{s\mu_0 a}e_{\ell m}^2 > 0$ supplies the exact vacuum admittance).

To prove $I(\evec)\le a^2\,\evec^\top\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec$, set $\Evec^* := -s(\Avec_{\mathrm{ext}}+\Avec_{\mathrm{ind}})|_{B_a}\in H^1(B_a;\R^3)$. Its normal curl satisfies $\rhat\cdot(\nabla\times\Evec^*)|_\Gamma = -s\Bvec_{\mathrm{tot}}\cdot\rhat|_\Gamma = a^{-1}\sum e_{\ell m}\sqrt{\ell(\ell+1)}\,Y_{\ell m}$, which fixes the toroidal part of its surface Hodge decomposition $\Evec^*_t|_\Gamma = \Evec_t^{\mathrm{tor}}+\nabla_\Gamma\chi$ with mean-zero $\chi\in H^{3/2}(\Gamma;\R)$ (the poloidal trace of $-s\Avec_{\mathrm{ind},t}|_\Gamma$). Let $\widetilde{\chi}\in H^2(B_a;\R)$ be the harmonic extension of $\chi$, pick $\chi_n\in C^\infty(\overline{B}_a;\R)$ with $\chi_n\to\widetilde{\chi}$ in $H^2(B_a)$, and by \eqref{eq:G_sigS} pick $\psi_n\in C^\infty(\overline{B}_a;\R)$ with $(\nabla\psi_n,\nabla_\Gamma\psi_n)\to -s\mathbf{g}_{\mathrm{grad}}$ in $\mathcal{L}_{\bsigma_m,\bS}$. Setting $\phi_{s,n} := (\chi_n+\psi_n)|_\Gamma\in C^\infty(\Gamma;\R)$ and $\Evec_n := \Evec^*-\nabla\widetilde{\chi}+\nabla\chi_n+\nabla\psi_n \in H(\mathrm{curl},B_a;\R)$ gives $\Evec_{n,t}|_\Gamma = \Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_{s,n}$, $\nabla\times\Evec_n = -s\Bvec_{\mathrm{tot}}|_{B_a}$, and $(\Evec_n,\Evec_{n,t}|_\Gamma)\to\mathbf{E}_{\mathrm{pair}}$ in $\mathcal{L}_{\bsigma_m,\bS}$. Passing to the limit yields $I(\evec)\le \frac{s}{\mu_0}\int_{B_a}|\Bvec_{\mathrm{tot}}|^2\,dV + \|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma_m,\bS}^2 = a^2\,\evec^\top\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec$.

Conversely, for any $\phi_s\in C^\infty(\Gamma;\R)$ and $\Evec\in H(\mathrm{curl},B_a;\R)$ with $\Evec_t|_\Gamma = \Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s$, the difference $\mathbf{u} := \Evec-\Evec^*\in H(\mathrm{curl},B_a;\R)$ has purely poloidal trace $\mathbf{u}_t|_\Gamma = \nabla_\Gamma(\phi_s-\chi)$, hence zero normal curl $\rhat\cdot(\nabla\times\mathbf{u})|_\Gamma = 0$ in $H^{-1/2}(\Gamma)$. Extending $-\frac{1}{s}(\nabla\times\mathbf{u})$ by $0$ on $\R^3\setminus\overline{B}_a$ yields a globally divergence-free field in $L^2(\R^3;\R^3)$, hence a unique $\mathbf{v}\in\mathcal{V}_{\R}$ with $\nabla\times\mathbf{v} = -\frac{1}{s}(\nabla\times\mathbf{u})\mathbf{1}_{B_a}$ on $\R^3$ (and purely poloidal trace $\mathbf{v}_t|_\Gamma = \nabla_\Gamma\zeta$, $\zeta\in H^{3/2}(\Gamma)$). Because $\nabla\times(\mathbf{u}+s\mathbf{v})=0$ on simply connected $B_a$, $\mathbf{u}+s\mathbf{v}=\nabla\eta$ for some $\eta\in H^1(B_a;\R)$ with $\eta|_\Gamma = \phi_s-\chi+s\zeta+\mathrm{const}\in H^{3/2}(\Gamma)$; splitting $\eta=\eta_{\mathrm{harm}}+\eta_0\in H^2(B_a)+H^1_0(B_a)$ and approximating in $H^2(B_a)$ and $H^1_0(B_a)$ shows $(\nabla\eta,\nabla_\Gamma\eta)\in\mathcal{G}_{\bsigma_m,\bS}$. Writing $\nabla\times\Evec = -s(\Bvec_{\mathrm{tot}}+\nabla\times\mathbf{v})$ on $B_a$ and $(\Evec,\Evec_t|_\Gamma) = \mathbf{E}_{\mathrm{pair}} - s(\mathbf{v}|_{B_a},\mathbf{v}_t|_\Gamma) + \tilde{\mathbf{g}}$ with $\tilde{\mathbf{g}} := s\mathbf{g}_{\mathrm{grad}}+(\nabla\eta,\nabla_\Gamma\eta)\in\mathcal{G}_{\bsigma_m,\bS}$, the cross-term in the total energy vanishes identically: $\langle\tilde{\mathbf{g}},\mathbf{E}_{\mathrm{pair}}\rangle_{\bsigma_m,\bS}=0$, $\int_{B_a}\Bvec_{\mathrm{ext}}\cdot(\nabla\times\mathbf{v})\,dV = -\langle(\nabla\times\mathbf{v})\cdot\rhat,V_{\mathrm{ext}}\rangle_\Gamma = 0$, and the weak Amp\`ere law \eqref{eq:weak_ampere} tested with $\mathbf{v}$ gives
\[
\begin{aligned}
\frac{s}{\mu_0}\int_{B_a}\Bvec_{\mathrm{ind}}\cdot(\nabla\times\mathbf{v})\,dV &+ \bigl\langle -s(\mathbf{v}|_{B_a},\mathbf{v}_t|_\Gamma),\,\mathbf{E}_{\mathrm{pair}}\bigr\rangle_{\bsigma_m,\bS} \\
&= s\langle\mathbf{v},\Avec_{\mathrm{ind}}\rangle_{\mathcal{V}} + s^2\langle\mathcal{K}\mathbf{v},\mathcal{K}\Avec_{\mathrm{ind}}+\gvec_{\mathrm{ext}}\rangle_{\bsigma_m,\bS} = 0.
\end{aligned}
\]
Hence $\frac{1}{s\mu_0}\int_{B_a}|\nabla\times\Evec|^2\,dV + \|(\Evec,\Evec_t|_\Gamma)\|_{\bsigma_m,\bS}^2 \ge \frac{s}{\mu_0}\int_{B_a}|\Bvec_{\mathrm{tot}}|^2\,dV + \|\mathbf{E}_{\mathrm{pair}}\|_{\bsigma_m,\bS}^2 = a^2\,\evec^\top\bY_{\mathrm{ext}}^{\mathrm{tot}}(-is)\evec$, proving \eqref{eq:step32_var_id}. For an isolated ocean over vacuum ($\bsigma_m \equiv 0$), $\nabla\times(\nabla\phi) \equiv 0$ implies $q_{\mathrm{vac},s}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s) = a^2\sum\frac{\ell+1}{s\mu_0 a}e_{\ell m}^2$ is independent of $\phi_s$, so $\inf_{\phi_s\in C^\infty(\Gamma)} q_{\mathrm{ocean}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s) = a^2\,\evec^\top\bS_{\mathrm{eff}}^{\mathrm{ocean}}\evec$.

\textbf{Step 3.3 (Two-sided sandwich, measurable-tensor rigidity, and Fenchel-dual percolation).}
Superadditivity of the infimum ($\inf(f+g) \ge \inf f + \inf g$, the infinite-dimensional shorted-operator inequality \cite{AndersonTrapp1975}) yields the lower bound of \eqref{eq:thm3_sandwich} (with equality iff $f$ and $g$ share a common minimizing sequence $\{\phi_{s,n}\}\subset C^\infty(\Gamma;\R)$), while evaluating at $\phi_s \equiv 0$ yields the upper bound; restricting quadratic forms to any finite subspace $\mathcal{H}_{\mathrm{tor}}^{(L)}$ preserves both inequalities identically. In a conforming finite-$L$ Galerkin discretization on $\mathbf{V}_h \subset H(\mathrm{curl},B_a;\R)$ whose tangential trace space on $\Gamma$ is $\mathcal{H}_{\mathrm{tor}}^{(L)} \oplus \nabla_\Gamma\Phi_h$ for a shared discrete surface-potential subspace $\Phi_h \subseteq H^1(\Gamma;\R)$ admitting compatible curl-free interior lifts $\nabla\tilde{\phi}_h\in\mathbf{V}_h$ ($\tilde{\phi}_h|_\Gamma=\phi_h$), the discrete admittance satisfies $a^2\evec^\top\bY_{\mathrm{ext},h}^{\mathrm{tot}}(-is)\evec = \min_{\phi_h\in\Phi_h}\{q_{\mathrm{ocean}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_h)+q_{\mathrm{mantle},h,s}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_h)\}$ where $q_{\mathrm{mantle},h,s}$ minimizes over $\Evec_h\in\mathbf{V}_h$. Because shifting $\Evec_h \mapsto \Evec_h+\nabla\tilde{\phi}_h$ leaves $\nabla\times\Evec_h$ invariant, in vacuum ($\bsigma_m\equiv 0$) $q_{\mathrm{vac},h,s}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_h) = a^2\evec^\top\bY_{\mathrm{ext},h}^{\mathrm{vac}}(-is)\evec$ is independent of $\phi_h$, so $\bS_{\mathrm{eff},h}^{\mathrm{ocean}} := \bY_{\mathrm{ext},h}^{\mathrm{ocean+vac}}(-is) - \bY_{\mathrm{ext},h}^{\mathrm{vac}}(-is)$ realizes $\min_{\phi_h\in\Phi_h}q_{\mathrm{ocean}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_h)$ (equaling $\bY_{\mathrm{ext},h}^{\mathrm{ocean+vac}}(-is)-\operatorname{diag}(\frac{\ell+1}{s\mu_0 a})$ whenever $\mathbf{V}_h$ contains the exact radial vacuum harmonics $(r/a)^\ell\That_{\ell m}$); superadditivity of $\min_{\phi_h\in\Phi_h}$ and the $\phi_h=0$ trial immediately establish the discrete sandwich on $\mathcal{H}_{\mathrm{tor}}^{(L)}$. When $\bsigma_m = \sigma_m(r)\bI_3$, spherical symmetry decouples toroidal and poloidal modes in $B_a$, so $q_{\mathrm{mantle},s}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s) = q_{\mathrm{mantle},s}(\Evec_t^{\mathrm{tor}}) + q_{\mathrm{mantle},s}(\nabla_\Gamma\phi_s) \ge q_{\mathrm{mantle},s}(\Evec_t^{\mathrm{tor}})$ is minimized (not necessarily uniquely if an insulating outer layer makes $q_{\mathrm{mantle},s}(\nabla_\Gamma\phi_s)=0$) at $\phi_s \equiv 0$, giving $\mathcal{Y}_{\mathrm{mantle}}^{\mathrm{tor,tor}}(-is) = \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is)$ and \eqref{eq:thm3_1dmantle}.

To prove measurable rigidity ($\Delta\bS_{\mathrm{coast}} = 0 \iff \bS_{\mathrm{surf}} = S_0\bI_t$ a.e.), note $\Delta\bS_{\mathrm{coast}} = 0$ on $\mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ iff $\phi_s=0$ minimizes $q_{\mathrm{ocean}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s)$ for all smooth $\Evec_t^{\mathrm{tor}}$, i.e.\ $\int_\Gamma(\nabla_\Gamma\psi)^\top\bS_{\mathrm{surf}}(\rhat\times\nabla_\Gamma\chi)\,dS = 0$ for all $\psi,\chi\in C^\infty(\Gamma;\R)$. In any local isothermal chart $(u,v)$ on $U\subset\Gamma$ (where conformal factors cancel and $\rhat\times\nabla_\Gamma$ acts as constant $90^\circ$ rotation $\bR$), setting $\psi=\chi\in C^\infty_c(U)$ gives $\int_U(\nabla\psi)^\top(\bS_{\mathrm{surf}}\bR)_{\mathrm{sym}}\nabla\psi\,du\,dv = 0$. Testing with oscillatory packets $\psi_{\mathbf{k}}(u,v) = \eta(u,v)|\mathbf{k}|^{-1}\cos(\mathbf{k}\cdot(u,v))$ and letting $|\mathbf{k}|\to\infty$ (Riemann--Lebesgue lemma) forces $(\bS_{\mathrm{surf}}\bR)_{\mathrm{sym}} \equiv 0$ a.e., hence $\bS_{\mathrm{surf}} = s(u,v)\bI_t$. Substituting back into $\int_U s\,(\partial_u\psi\,\partial_v\chi - \partial_v\psi\,\partial_u\chi)\,du\,dv = 0$ for all $\psi,\chi\in C^\infty_c(U)$ forces $\partial_u s = \partial_v s = 0$ in $\mathcal{D}'(U)$, so $s \equiv S_0$ constant a.e.\ on connected $\Gamma$.

Finally, Fenchel--Rockafellar quadratic duality on $a^2\,\evec^\top\bS_{\mathrm{eff}}^{\mathrm{ocean}}\evec = \inf_{\phi_s\in C^\infty(\Gamma)}\int_\Gamma(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s)^\top\bS_{\mathrm{surf}}(\Evec_t^{\mathrm{tor}}+\nabla_\Gamma\phi_s)\,dS$ gives
\[
a^2\,\evec^\top\bS_{\mathrm{eff}}^{\mathrm{ocean}}\evec = \sup_{\substack{\mathbf{K}\in L^2_t(\Gamma),\; \nabla_\Gamma\cdot\mathbf{K}=0 \\ \mathbf{K}\in\ran\bS_{\mathrm{surf}}\text{ a.e.}}}\left\{2\int_\Gamma\Evec_t^{\mathrm{tor}}\cdot\mathbf{K}\,dS - \int_\Gamma\mathbf{K}^\top\bS_{\mathrm{surf}}^+\mathbf{K}\,dS\right\},
\]
which is strictly positive iff a divergence-free $\mathbf{K}\in L^2_t(\Gamma)$ of finite complementary ohmic energy couples to $\Evec_t^{\mathrm{tor}}$ (avoiding rank-1 degenerate counterexamples such as $\bS_{\mathrm{surf}} = \hat{\boldsymbol{\theta}}\hat{\boldsymbol{\theta}}^\top$ under zonal $\That_{10}\propto\sin\theta\,\phihat$, where $\mathbf{K}\in\ran\bS_{\mathrm{surf}}$ restricts currents to be purely meridional). Whenever $\bS_{\mathrm{surf}}$ is uniformly elliptic on its conducting support $\Omega_{\mathrm{oc}}$ ($\bS_{\mathrm{surf}}\succeq S_0\bI_t$ a.e.\ on $\Omega_{\mathrm{oc}}$ for some $S_0>0$, $\bS_{\mathrm{surf}}=0$ a.e.\ outside $\Omega_{\mathrm{oc}}$), finite complementary energy reduces directly to $\mathbf{K}\in L^2_t(\Omega_{\mathrm{oc}})$, yielding the geometric percolation characterization. (By contrast, isotropy alone without a uniform lower bound $S_0>0$ does not suffice: on an equatorial band $\Omega_{\mathrm{oc}} := \{|\theta-\pi/2|<w\}$ ($0<w<\pi/4$) carrying $\bS_{\mathrm{surf}} = S_0|\sin(\varphi/2)|^p\bI_t$ ($p>1$), choose a smooth axisymmetric stream function $\Psi\in C^\infty(\Gamma;\R)$ equal to $\ln\tan(\theta/2)$ on $|\theta-\pi/2|\le w$ and constant near the poles, giving the smooth toroidal excitation $\Evec_t^{\mathrm{tor}} := \rhat\times\nabla_\Gamma\Psi \in \mathcal{H}^{1/2}_{\mathrm{tor}}(\Gamma)$ that agrees with the locally curl-free field $\nabla_\Gamma\varphi = (a\sin\theta)^{-1}\phihat$ on $\Omega_{\mathrm{oc}}$---unlike $\That_{10}\propto\sin\theta\,\phihat$, whose nonzero surface curl off the equator supports localized finite-energy eddies away from the pinch. Then $\Omega_{\mathrm{oc}}$ supports a nonzero $L^2_t(\Omega_{\mathrm{oc}})$ divergence-free zonal loop coupling to $\Evec_t^{\mathrm{tor}}$, yet choosing smooth potentials $\phi_{s,\varepsilon}\in C^\infty(\Gamma;\R)$ equal to $-\varphi$ on $\Omega_{\mathrm{oc}}\cap\{\varepsilon\le\varphi\le 2\pi-\varepsilon\}$ and transitioning across the seam $|\varphi|<\varepsilon$ with $|\partial_\varphi\phi_{s,\varepsilon}|\le C/\varepsilon$ cancels $\Evec_t^{\mathrm{tor}}$ away from the seam and yields energy $O(\varepsilon^{p-1})\to 0$, giving $\evec^\top\bS_{\mathrm{eff}}^{\mathrm{ocean}}\evec = 0$.)
\end{proof}

\section{Proofs of Theorems~4 and~5: Broadband Sum Rules and 3D Voigt--Reuss Envelopes}
\label{sec:proof_T45}

\subsection{Proof of Theorem~4}

\begin{proof}
\textbf{Step 4.1 (Broadband quadrature sum rule).}
From \eqref{eq:L0A_stieltjes}, the imaginary part is $\Imop\bQt(\omega) = \int_{(0,\infty)} \frac{\omega\tau}{1+\omega^2\tau^2}\,d\mathcal{M}(\tau)$. Since $\frac{2}{\pi}\int_0^\infty\frac{\tau}{1+\omega^2\tau^2}\,d\omega = 1$, Tonelli's theorem gives
\[
\frac{2}{\pi}\int_0^\infty\omega^{-1}\Imop\bQt(\omega)\,d\omega = \bM_{\mathrm{tot}} \preceq \bQ_\infty(r_{\max}).
\] When $\bsigma \succeq \sigma_0\bI_3 > 0$ a.e.\ on the shell $S_\delta := \{r_{\max}-\delta < r < r_{\max}\}$, every $\Avec \in \ker(\mathcal{K}) \subset \mathcal{V}$ satisfies $P_{\bsigma,\bS}^\perp(\Avec|_{B_a},\Avec_t|_\Gamma) = 0$, so $\Avec|_{S_\delta}$ lies in the $L^2(S_\delta)$-closure of gradients $\{\nabla\psi : \psi \in C^\infty(\overline{S_\delta})\}$ and hence $\mathbf{b} := \nabla\times\Avec \equiv 0$ on $S_\delta$. Since $\mathbf{b} \in H(\mathrm{div},\R^3)$ ($\nabla\cdot\mathbf{b} = 0$ on $\R^3$), its normal trace $\mathbf{b}\cdot\rhat$ in $H^{-1/2}(S^2_{r_{\max}})$ is continuous across $S^2_{r_{\max}}$ and vanishes identically from the $S_\delta$ side ($\mathbf{b}\cdot\rhat|_{S^2_{r_{\max}}} = 0$). Because $\nabla\times\Avec_{\mathrm{ext}}^{\mathrm{PC}} = -\nabla V_{\mathrm{ext}}$ in $B_{r_{\max}}$ (with $V_{\mathrm{ext}} \in H^1(B_{r_{\max}})$) and $\nabla\times\Avec_{\mathrm{ext}}^{\mathrm{PC}} = -\nabla V_{\mathrm{out}}$ on the exterior domain $\R^3\setminus\overline{B_{r_{\max}}}$ (with $V_{\mathrm{out}}$ decaying as $O(r^{-(\ell+1)})$), the $H(\mathrm{div})$ Green's formula on the two complementary domains gives
\[
\mu_0\langle\Avec,\Avec_{\mathrm{ext}}^{\mathrm{PC}}\rangle_{\mathcal{V}} = -\langle\mathbf{b}\cdot\rhat, V_{\mathrm{ext}}\rangle_{S^2_{r_{\max}}} + \langle\mathbf{b}\cdot\rhat, V_{\mathrm{out}}\rangle_{S^2_{r_{\max}}} = 0.
\]
(The same conclusion holds for a uniformly conducting thin sheet $\bS_{\mathrm{surf}} \succeq S_0\bI_t > 0$ at $r_{\max} = a$, since $\Avec_t|_\Gamma$ lies in the $L^2_t(\Gamma)$-closure of surface gradients $\nabla_\Gamma\psi$ and directly implies $(\nabla\times\Avec)\cdot\rhat|_\Gamma = 0$.) Hence $\Avec_{\mathrm{ext}}^{\mathrm{PC}} \perp \ker(\mathcal{K}) = (\ran\mathcal{K}^*)^\perp$, so $P_{\overline{\ran\mathcal{K}^*}}\Avec_{\mathrm{ext}}^{\mathrm{PC}} = \Avec_{\mathrm{ext}}^{\mathrm{PC}}$ and $\bM_{\mathrm{tot}} = \bQ_\infty(r_{\max})$ exactly.

\textbf{Step 4.2 (Heterogeneity-suppression sum rule with combined bulk and sheet equality).}
From $\Reop\bQt(\omega) = \int_{(0,\infty)}\frac{\omega^2\tau^2}{1+\omega^2\tau^2}\,d\mathcal{M}(\tau)$ and $\frac{2}{\pi}\int_0^\infty\frac{\tau^2}{1+\omega^2\tau^2}\,d\omega = \tau$, Tonelli's theorem yields $\frac{2}{\pi}\int_0^\infty\omega^{-2}\Reop\bQt(\omega)\,d\omega = \bL_1$; combining with Step~2.2 proves \eqref{eq:thm4_het}. Equality holds iff $\psi \equiv 0$ minimizes the combined bulk--surface energy $\int_{B_a}(\Avec_{\mathrm{ext},\ell m}+\nabla\psi)^\top\bsigma(\Avec_{\mathrm{ext},\ell m}+\nabla\psi)\,dV + \int_\Gamma(\Avec_{\mathrm{ext},\ell m}+\nabla_\Gamma\psi)^\top\bS_{\mathrm{surf}}(\Avec_{\mathrm{ext},\ell m}+\nabla_\Gamma\psi)\,dS$ over $\psi\in C^\infty(\overline{B}_a;\R)$ for all $m=-\ell,\dots,\ell$, i.e.\ $\int_{B_a}(\nabla\psi)^\top\bsigma\Avec_{\mathrm{ext},\ell m}\,dV + \int_\Gamma(\nabla_\Gamma\psi)^\top\bS_{\mathrm{surf}}\Avec_{\mathrm{ext},\ell m}\,dS = 0$ for all $\psi\in C^\infty(\overline{B}_a)$ (weakly: $\nabla\cdot(\bsigma\Avec_{\mathrm{ext},\ell m})=0$ in $B_a$ and $\nabla_\Gamma\cdot(\bS_{\mathrm{surf}}\Avec_{\mathrm{ext},\ell m}) = \rhat\cdot(\bsigma\Avec_{\mathrm{ext},\ell m})$ on $\Gamma$). This holds identically for every 1D radial isotropic profile $(\sigma(r)\bI_3, S_0\bI_t)$ and fails whenever lateral heterogeneity or anisotropy breaks the combined condition (including vacuum interior with a nonuniform scalar surface sheet).

\textbf{Step 4.3 (Regime-(III) array-MT penetration sum rule).}
In Regime~(III), Master Lemma~\ref{lem:master}(B)(ii) establishes $\bM_0 = 0$ and the exact finite static limit $\bCb(0) = L\,\bI_2$. Thus $-\Imop\bCb(\omega) = \int_{(0,\infty)}\frac{\omega\,d\bM(\lambda)}{\lambda^2+\omega^2}$, and $\frac{2}{\pi}\int_0^\infty(\lambda^2+\omega^2)^{-1}\,d\omega = \lambda^{-1}$ yields \eqref{eq:thm4_mt} by Tonelli's theorem: $\frac{2}{\pi}\int_0^\infty\omega^{-1}(-\Imop\bCb(\omega))\,d\omega = \int_{(0,\infty)}\lambda^{-1}\,d\bM(\lambda) = \bCb(0) - \bA_0 = L\,\bI_2 - \bA_0$. Combining with Master Lemma~\ref{lem:master}(B)(iii) gives $\bA_0 \succeq h_0\,\bI_2$ under an insulating overburden $(0,h_0)$, with $\bA_0 = h_0\,\bI_2$ whenever $\bsigma \succeq \sigma_0\bI_3 > 0$ a.e.\ on $(h_0,h_0+\delta)$. In Regime~(I), by contrast, monotonicity against $\bsigma \preceq \|\bsigma\|_\infty\bI_3$ a.e.\ yields $\bCb(-is) \succeq (s\mu_0\|\bsigma\|_\infty)^{-1/2}\bI_2 \to \infty$ as $s\downarrow 0$, so the unsubtracted integral diverges.
\end{proof}

\subsection{Proof of Theorem~5}

\begin{proof}
\textbf{Step 5.1 (Spherical upper bound --- $\bar{\sigma}_\perp$).}
Fix $\ell \ge 1$, $s > 0$, and let $\Avec_{\mathrm{ind},\ell m}^{\mathrm{1D}} \in \mathcal{V}_{\R}$ ($\psi^{\mathrm{1D}}\equiv 0$) be the 1D minimizer for $\bar{\sigma}_\perp(r)$ driven by $\beps = \evec_{\ell m}$. By spherical symmetry, $\Avec_{\mathrm{tot},\ell m}^{\mathrm{1D}} := \Avec_{\mathrm{ind},\ell m}^{\mathrm{1D}} + \Avec_{\mathrm{ext},\ell m} = f_\ell(r)\That_{\ell m}(\rhat)$ has the same radial profile $f_\ell(r)$ for every $m$. Substituting $(\Avec_{\mathrm{ind},\ell m}^{\mathrm{1D}}, 0)$ into \eqref{eq:L0A_primal} for the 3D conductivity $\bsigma$ and summing over $m=-\ell,\dots,\ell$ invokes the Uns\"old identity \eqref{eq:unsold}:
\[
\begin{aligned}
\frac{a^3}{\mu_0}\tr_\ell(\bQt_{\mathrm{3D}}(-is)) &\le \sum_{m=-\ell}^\ell \|\Avec_{\mathrm{ind},\ell m}^{\mathrm{1D}}\|_{\mathcal{V}}^2 + s\int_{B_a} f_\ell(r)^2\frac{2\ell+1}{8\pi}\tr_\perp\bsigma(r,\rhat)\,dV \\
&= \frac{a^3}{\mu_0}(2\ell+1)\,Q_\ell^{\mathrm{1D}}[\bar{\sigma}_\perp](-is).
\end{aligned}
\]

\textbf{Step 5.2 (Spherical lower bound --- $\underline{\sigma}_\perp$ with degenerate/insulating regularization).}
Assume first $\bsigma \succeq \varepsilon\bI_3 > 0$ a.e.\ in $B_a$. The 1D dual maximizer $\Jvec_{\ell m}^{\mathrm{1D}}(r,\rhat) = g_\ell(r)\That_{\ell m}(\rhat)$ for $\underline{\sigma}_\perp(r)$ is purely toroidal ($\Jvec_{\ell m}^{\mathrm{1D}} \in \mathcal{J}_0(B_a)$), hence admissible in \eqref{eq:L0A_dual}. Summing over $m=-\ell,\dots,\ell$ and using \eqref{eq:unsold} evaluates $\sum_m \int_{B_a}(\Jvec_{\ell m}^{\mathrm{1D}})^\top\bsigma^{-1}\Jvec_{\ell m}^{\mathrm{1D}}\,dV = (2\ell+1)\int_0^a g_\ell(r)^2\underline{\sigma}_\perp(r)^{-1}r^2\,dr$, proving the lower bound in \eqref{eq:thm5_sph}. For general $\bsigma \succeq 0$ (permitting insulating zones or rank-deficient anisotropy), apply this to $\bsigma_\varepsilon := \bsigma + \varepsilon\bI_3$ ($\varepsilon > 0$): as $\varepsilon \downarrow 0$, primal monotonicity and testing with smooth near-minimizers in \eqref{eq:L0A_primal} prove $\bQt[\bsigma_\varepsilon](-is) \downarrow \bQt[\bsigma](-is)$, while $\underline{\sigma}_{\perp,\varepsilon}(r) \downarrow \underline{\sigma}_\perp(r)$ pointwise by definition \eqref{eq:thm5_sph_means} with $0 \le \underline{\sigma}_{\perp,\varepsilon}(r) \le \|\bsigma\|_\infty + \varepsilon$, so dominated convergence on the primal near-minimizer energy $\int_{B_a}\underline{\sigma}_{\perp,\varepsilon}|\Avec_{\mathrm{tot},\delta}|^2\,dV$ yields $Q_\ell^{\mathrm{1D}}[\underline{\sigma}_{\perp,\varepsilon}](-is) \downarrow Q_\ell^{\mathrm{1D}}[\underline{\sigma}_\perp](-is)$, establishing \eqref{eq:thm5_sph} in full generality. If a 1D radial isotropic model $\sigma_{\mathrm{1D}}(r)$ matches $\tr_\ell(\bL_1)$, then Theorem~\ref{thm:4}(b) gives $\frac{\mu_0\ell a}{\ell+1}\mathcal{S}_{2\ell}[\sigma_{\mathrm{1D}}] = \tr_\ell(\bL_1) \le \frac{\mu_0\ell a}{\ell+1}\mathcal{S}_{2\ell}[\bsigma]$. By contrast, matching a single nonzero value $q\in(0,Q_\infty(a))$ at one positive Laplace frequency $s>0$ cannot bound $\mathcal{S}_{2\ell}[\sigma_{\mathrm{1D}}]$ from above even within the sheet-free bounded isotropic class $\sigma_{\mathrm{1D}}\in L^\infty([0,a];[0,\infty))$: let $r_*\in(0,a)$ satisfy $Q_\infty(r_*)=q$, take $r_n\in(r_*,a)$ with $r_n\downarrow r_*$, and set $\sigma_{c,r_n}(r) := c\,\mathbf{1}_{[0,r_n]}(r)$. For each $n$, the uniform-sphere response $Q_\ell^{\mathrm{1D}}[\sigma_{c,r_n}](-is) = Q_\infty(r_n)\,i_{\ell+1}(k r_n)/i_{\ell-1}(k r_n)$ ($k := \sqrt{s\mu_0 c}$, with $i_\ell$ the modified spherical Bessel function) varies continuously and strictly monotonically from $0$ at $c=0$ to $Q_\infty(r_n) > q$ as $c\to\infty$, so the intermediate value theorem yields a unique finite $c_n > 0$ attaining $Q_\ell^{\mathrm{1D}}[\sigma_{c_n,r_n}](-is) = q$ exactly. If a subsequence stayed bounded ($c_{n_k}\le C < \infty$), monotonicity and continuity in radius would force $q = Q_\ell^{\mathrm{1D}}[\sigma_{c_{n_k},r_{n_k}}](-is) \le Q_\ell^{\mathrm{1D}}[\sigma_{C,r_{n_k}}](-is) \to Q_\ell^{\mathrm{1D}}[\sigma_{C,r_*}](-is) < Q_\infty(r_*) = q$ (since $i_{\ell+1}(x)/i_{\ell-1}(x) < 1$ for every finite $x>0$), a contradiction. Thus $c_n\to\infty$, whence $\mathcal{S}_{2\ell}[\sigma_{c_n,r_n}] = c_n r_n^{2\ell+3}/((2\ell+3)a^{2\ell+2}) \to \infty$. (Within the radial isotropic fitted model, the sole exception is $q=0$, which forces $\sigma_{\mathrm{1D}}\equiv 0$ a.e.\ and $\mathcal{S}_{2\ell}[\sigma_{\mathrm{1D}}]=0$; for general PSD anisotropic media, however, rank-1 tensors such as $\bsigma = \mathbf{e}_x\mathbf{e}_x^\top$ satisfy $P_{\bsigma}^\perp\Avec_{\mathrm{ext}} = 0$ via $\psi(x,y,z) = -\int_0^x A_{\mathrm{ext},x}(t,y,z)\,dt$, yielding $\bQt\equiv 0$ while $\mathcal{S}_{2\ell}[\bsigma] > 0$.)

\textbf{Step 5.3 (Periodic MT Voigt--Reuss envelope and termination-preserving regularization).}
Substituting the 1D horizontal minimizers $\evec_{\mathrm{1D}}^{(p)}(z)$ ($p\in\{x,y\}$, $\evec_{\mathrm{ext}}\equiv 0$) for $\bar{\sigma}_h(z)$ into \eqref{eq:L0B_primal} and summing over $p$ gives $\sum_{p=1}^2 \evec_{\mathrm{1D}}^{(p)}(\evec_{\mathrm{1D}}^{(p)})^\top = |e_{\mathrm{1D}}(z)|^2(\bI_3-\zhat\zhat^\top)$, whose horizontal average against $\bsigma$ equals $2|e_{\mathrm{1D}}(z)|^2\bar{\sigma}_h(z)$, proving $\tr\bCb_{\mathrm{3D}}(-is) \ge 2 C_{\mathrm{1D}}[\bar{\sigma}_h](-is)$. Conversely, regularize strictly inside $\Omega_{\mathrm{dom}}$ by setting $\bsigma_\varepsilon := \bsigma + \varepsilon\bI_3$ on $\Omega_{\mathrm{dom}}$ (leaving $\bsigma_\varepsilon\equiv 0$ on $\Omega_{\mathrm{base}}$ in Regime~(II) and preserving $\evec_h|_{z=L}=0$ in Regime~(III), so the termination class is preserved identically). For each $\varepsilon > 0$, inserting the 1D magnetic fields $\Hvec_{\mathrm{1D}}^{(p)}(z) \in \mathcal{H}_{\mathrm{adm}}(\Hvec_0)$ ($\Hvec_{\mathrm{ext}}\equiv 0$, purely horizontal $\nabla\times\Hvec_{\mathrm{1D}}^{(p)}$) for $\underline{\sigma}_{h,\varepsilon}(z)$ into \eqref{eq:L0B_dual} and summing over $p$ gives $\sum_{p=1}^2 (\nabla\times\Hvec_{\mathrm{1D}}^{(p)})^\top\bsigma_\varepsilon^{-1}(\nabla\times\Hvec_{\mathrm{1D}}^{(p)}) = |H'_{\mathrm{1D}}(z)|^2\tr_h(\bsigma_\varepsilon^{-1})$, yielding $\tr\bCb_{\mathrm{3D}}[\bsigma_\varepsilon](-is) \le 2\,C_{\mathrm{1D}}[\underline{\sigma}_{h,\varepsilon}](-is)$. As $\varepsilon\downarrow 0$, monotonicity implies $\bCb_{\mathrm{3D}}[\bsigma_\varepsilon](-is) \preceq \bCb_{\mathrm{3D}}[\bsigma](-is)$ increases monotonically; conversely, for any $\delta > 0$ choose a smooth $\evec_\delta\in\mathcal{D}_{0,\R}$ coming within $\delta$ of the supremum in \eqref{eq:L0B_primal} for $\bsigma$. Since $\evec_\delta\in L^2(\Omega_{\mathrm{dom}})$ (compactly supported in $z$ in Regime~(I)), evaluating \eqref{eq:L0B_primal} for $\bsigma_\varepsilon$ at $\evec_\delta$ gives
\[
\Hvec_0^\top\bCb_{\mathrm{3D}}[\bsigma_\varepsilon](-is)\Hvec_0 \ge \Hvec_0^\top\bCb_{\mathrm{3D}}[\bsigma](-is)\Hvec_0 - \delta - \frac{s\mu_0\varepsilon}{|\T^2|}\int_{\Omega_{\mathrm{dom}}}|\evec_\delta|^2\,dV.
\]
Letting $\varepsilon\downarrow 0$ and then $\delta\downarrow 0$ proves $\lim_{\varepsilon\downarrow 0}\bCb_{\mathrm{3D}}[\bsigma_\varepsilon](-is) = \bCb_{\mathrm{3D}}[\bsigma](-is)$. Applying the identical primal squeeze to the 1D profiles $\underline{\sigma}_{h,\varepsilon}\downarrow \underline{\sigma}_h$ (whenever $\underline{\sigma}_h$ satisfies the same termination regime), using dominated convergence on $\int_{\Omega_{\mathrm{dom}}}\underline{\sigma}_{h,\varepsilon}|\evec_\delta|^2\,dV$ (since $0 \le \underline{\sigma}_{h,\varepsilon} \le \|\bsigma\|_\infty + \varepsilon$ and $\evec_\delta \in L^2(\Omega_{\mathrm{dom}})$), yields $\lim_{\varepsilon\downarrow 0}C_{\mathrm{1D}}[\underline{\sigma}_{h,\varepsilon}](-is) = C_{\mathrm{1D}}[\underline{\sigma}_h](-is)$ and establishes \eqref{eq:thm5_mt} in full generality (including arbitrary 3D dipping anisotropy $\sigma_{xz},\sigma_{yz} \neq 0$).
\end{proof}

\section{Direct Three-Dimensional Forward Simulations and Independent Verification}
\label{sec:numerics}

To test every inequality in Master Lemma~\ref{lem:master} and Theorems~\ref{thm:1}--\ref{thm:5} under strong 3D heterogeneity, outcropping conductors, dipping anisotropy, and heterogeneous ocean--continent sheets---and to verify sharpness, discretization convergence, and quantitative tightening---we built three independent forward implementations (two 3D PDE solvers and one exact analytical benchmark, plus a separate matrix-free GPU solver) that share no discretization code:
\begin{enumerate}
\item \textbf{Solver A (Periodic 3D spectral-DtN Yee MT solver):} Air-eliminated curl--curl Yee staggered-grid finite-difference discretization on $\T^2\times(0,L)$ with exact discrete Fourier Dirichlet-to-Neumann (DtN) upper boundary closure on every $\mathbf{k}_\perp \neq (0,0)$ mode, solved directly (SuperLU) across three meshes tailored to each benchmark: (i) a $4\times 4\times 24$ PEC mesh ($1{,}152$ DOFs) for the 1D Wait layered benchmark ($T=100\text{ s}$, relative error $2.47\times 10^{-4}$); (ii) a $12\times 12\times 16$ PEC mesh ($6{,}912$ edge DOFs, $L=20\text{ km}$) for a 3D L-shaped conductor beneath a genuine $\bsigma \equiv 0$ ($h_0 = 1{,}200\text{ m}$) insulating overburden (stabilized strictly on the insulating gradient kernel via a discrete Coulomb gauge) evaluated over $12$ log-spaced periods $T\in[0.5,5{,}000]\text{ s}$ ($0.50$, $1.16$, $2.67$, $6.16$, $14.24$, $32.90$, $76.00$, $175.56$, $405.57$, $936.91$, $2{,}164.4$, $5{,}000.0\text{ s}$; $6$-frequency Schur subset $T\in\{0.50, 2.67, 14.24, 76.00, 405.57, 2{,}164.4\}\text{ s}$) and $90$ log-spaced frequencies $\omega\in[10^{-7},10^{6}]\text{ rad s}^{-1}$ for Regime~(III), together with a depth-rotating anisotropic block on the same mesh evaluated at $T=30\text{ s}$ (real-frequency array skew) and $3$ Laplace frequencies $s\in\{10^{-2}, 10^{-1}, 1\}\text{ rad s}^{-1}$; and (iii) a $12\times 12\times 6$ mesh ($2{,}880$ DOFs: $12^2(2\cdot 7 + 6)$) with exact lower insulating-half-space spectral DtN closure for Regime~(II) anisotropic-slab tests. For local PROQ and uniform-$\Hvec_0$ flux compensation, we simulate a three-material outcropping 3D C-hook conductor ($50\text{ S/m}$ channel in a $10^{-4}\text{ S/m}$ host over a $0.2\text{ S/m}$ basement) across $T\in\{1,3,10,30,100,300\}\text{ s}$ on a $10\times 10\times 10$ ($3{,}000$ DOFs) mesh and at $T\in\{1,3\}\text{ s}$ on a refined $16\times 16\times 14$ ($10{,}752$ DOFs) mesh, reconstructing local surface magnetic fields with the exact discrete staggered adjoint curl $-(1-e^{-ik_j\Delta_j})/\Delta_j$ on edges (whose edge-paired local Poynting sum matches discrete Ohmic dissipation to $\le 2.57\times 10^{-14}$ across all six $10^3$ periods---$3.75\times 10^{-15}$ at $T=1\text{ s}$, $2.56\times 10^{-14}$ at $T=300\text{ s}$---and $\le 6.48\times 10^{-15}$ on the refined mesh) averaged to cell centers as $-i\sin(k_j\Delta_j)/\Delta_j$ (explicitly annihilating even-grid Nyquist modes). Separately, a matrix-free GPU PCG solver on a $32\times 32\times 24$ grid ($73{,}728$ DOFs, PEC bottom) tests $45^\circ$ dipping anisotropy ($\sigma_{xz}\neq 0$, $500\times$ contrast). Array symmetry residuals are reported under both Frobenius normalization $|Z_{xx}+Z_{yy}|/\|\bZb\|_F$ and conventional empirical Swift skew $|Z_{xx}+Z_{yy}|/|Z_{xy}-Z_{yx}|$.
\item \textbf{Solver B (Coupled 3D vector-spherical-harmonic FEM GDS solver):} Exact-analytic-radial Galerkin finite-element curl--curl solver in $B_a$ computing all vacuum-harmonic toroidal and piecewise-linear poloidal radial mass integrals in closed form (including exact $\ln(\beta/\rho)$ terms for $r^{-1}$; the outer-node toroidal block agrees to $\le 3.68\times 10^{-16}$ with 24-point Gauss--Legendre quadrature for $\ell=6$ on $[1/2,1]$), augmented with the degree-zero radial electric mode $u_0(r)Y_{00}$, whose curl-free Galerkin equation enforces regularized element-integrated weak radial charge conservation $\langle u_0, \mathbf{M}_{\bsigma}(\Evec_{\mathrm{ext}}+\mathbf{a}_{\mathrm{ind}}) + \mathbf{M}_{\mathrm{reg}}\mathbf{a}_{\mathrm{ind}}\rangle = 0$ on each radial element (holding to $\le 6.25\times 10^{-15}$ algebraic residual normalized by the full basis-component current vector $\|\mathbf{M}_{\bsigma}(\Evec_{\mathrm{ext}}+\mathbf{a}_{\mathrm{ind}})\|_2$ across all $6$ Europa periods; the unregularized physical radial-current integral vanishes to $\le 2.19\times 10^{-17}$ on all $9$ pure-interior elements, $0$ identically on all $3$ pure-ice elements, and $\le 5.92\times 10^{-11}$ on the $6$ cut ocean--ice elements at $\sigma_{\mathrm{reg}}=10^{-12}\text{ S/m}$), plus exact analytical exterior Neumann-to-Dirichlet closure and thin-sheet surface-conductance coupling on $\Gamma$. For the synthetic $100/16{,}000\text{ S}$ Earth ocean--continent mask, surface-sheet matrices are integrated with piecewise split-subregion Gauss--Legendre quadrature aligned with the exact mask discontinuities: at the fixed Galerkin truncation $L_{\max}=5$ ($35$ modes) used for the coupled 3D mantle--ocean solves, $20$-point vs.\ $40$-point angular quadrature per smooth tile converges to $\le 1.75\times 10^{-14}$ ($\tr_{\ell=1}\Delta\bS_{\mathrm{coast}} = 7{,}683.24\text{ S}$); separately, enlarging the angular harmonic truncation across $L_{\max}=5,6,8,10,12$ increases $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}}$ monotonically from $7.68$ to $8.97$, $9.68$, $10.15$, and $10.29\text{ kS}$ (confirming that fixed-$L_{\max}$ angular quadrature accuracy is distinct from harmonic truncation convergence of the continuum coastal deficit). For the asymmetric 3D Europa model ($L_{\max}=4$, $24$ modes, $N_r=18$ radial elements, $48\times 64$ angular grid; $6$ periods $T\in\{2.8, 5.615, 11.23, 28.0, 85.2, 240.0\}\text{ h}$ and $48$ log-spaced frequencies $\omega\in[10^{-7},10^{-1}]\text{ rad s}^{-1}$), cut elements are integrated analytically strictly over $[r_0,\min(r_1,r_{\mathrm{top}}(\theta,\varphi))]$ so $\bsigma\equiv 0$ holds identically everywhere above the continuous surface $r_{\mathrm{top}}(\theta,\varphi) = R(0.925+0.030\sin\theta\cos\varphi)$ (matching continuous $\mathcal{S}_2 = 349{,}627.27\text{ S}$), with insulating regularization $10^{-12}\text{ S/m}$ restricted strictly to the ice sub-interval (single-period $T=11.23\text{ h}$ sensitivity checks: $10^{-10}$ vs.\ $10^{-12}$ regularization $\le 4.52\times 10^{-10}$; $N_r=18$ vs.\ $28$ radial mesh refinement $\le 8.02\times 10^{-4}$). The response matrices $\bQt$ are not symmetrized after the computation. Against the analytical uniform thin-shell solution, Solver~B achieves $\le 6.91\times 10^{-12}$ relative error in $\bQt$, $\le 3.15\times 10^{-12}$ in $\bY_{\mathrm{ext}}$, and $\le 1.25\times 10^{-32}$ raw asymmetry.
\item \textbf{Solver C (Independent exact analytical 3D eccentric-sphere benchmark):} Exact solid-harmonic translation solution for an off-center conducting sphere ($r_c = 0.60a$, offset $d = 0.25a$, true minimum burial depth $h_{\mathrm{cond}} = 0.15a = 234.12\text{ km}$ at Europa's radius $a = 1{,}560.8\text{ km}$, $\sigma = 2.0\text{ S/m}$) evaluated across the $5$ periods $T\in\{2.0, 5.0, 11.23, 30.0, 85.2\}\text{ h}$ coupling zonal degrees $\ell = 1,\dots,6$. Against Solver~C at identical $\sigma = 2.0\text{ S/m}$ ($T=11.23\text{ h}$), Solver~B ($N_r = 51$ graded, $L_{\max} = 6$, no shared code) reproduces $Q_{11}$ to $2.00\%$, off-diagonal coupling $Q_{12}$ to $2.23\%$, and the coupled $3\times 3$ transfer block to $2.63\%$ Frobenius error ($\le 2.64\%$ outward; full $48\times 48$ raw asymmetry $\le 5.27\times 10^{-8}$, zonal $\le 1.13\times 10^{-16}$), tightening to $0.47\%$ Frobenius error ($\le 0.48\%$ outward; full raw asymmetry $\le 9.47\times 10^{-8}$, zonal $\le 1.56\times 10^{-17}$) at $\sigma = 0.2\text{ S/m}$ where the skin depth is larger.
\end{enumerate}

Table~\ref{tab:solvers} summarizes all numerical verification metrics, tolerances, and convergence checks across the three solvers (distinguishing finite-mesh convergence, angular quadrature accuracy, harmonic truncation, and single-period regularization sensitivity from continuum error), and Figures~\ref{fig:ocean}, \ref{fig:dipping}, and~\ref{fig:parker}(a) highlight four central 3D phenomena predicted by Theorems~\ref{thm:1}--\ref{thm:5}. The eccentric-sphere ceilings, Pick matrices, broadband integrals, ocean-sandwich inequalities at $L_{\max}=5$, and reciprocity errors were recomputed independently from the transfer matrices of the solvers.

\begin{table}[!htbp]
\centering
\caption{Summary of direct 3D forward simulations verifying Master Lemma~\ref{lem:master} and Theorems~\ref{thm:1}--\ref{thm:5}. All inequality bounds and error ceilings are rounded outward; all tested inequalities hold to numerical roundoff tolerance (explicit tolerances and convergence errors listed per row). Abbreviations: ``12f'' stands for 12 frequencies, ``8m'' for 8 modes, R-II for Regime~(II), OOQ for out of quadrant, and DOFs for degrees of freedom.}
\label{tab:solvers}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.05cm}>{\raggedright\arraybackslash}p{1.95cm}>{\raggedright\arraybackslash}p{1.65cm}>{\raggedright\arraybackslash}p{1.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Solver / Model} & \textbf{Mesh / Bands} & \textbf{Laws} & \textbf{Tol.\ / Conv.} & \textbf{Key Verified Quantitative Results} \\
\midrule
Solver A (3D L-cond., $\bsigma\equiv 0$ cap, Regime~II slab \& Regime~III PEC) & $4\times 4\times 24$ (1D); $12\times 12\times 16$ ($6{,}912$ DOFs); $12\times 12\times 6$ ($2{,}880$ DOFs, R-II); 12f \& 90f & Thm~\ref{thm:1}(a,b), \ref{thm:2}(c), \ref{thm:4}(c), \ref{thm:5}(b) & Roundoff $\le 10^{-11}$; shift $\le 1.49\times 10^{-6}$ & 1D Wait err $\le 2.47\times 10^{-4}$; $\bsigma\equiv 0$ ($h_0=1{,}200\text{ m}$) gauge err $\le 3.32\times 10^{-13}$; array skew (Frob.\ / Swift): $\le 6.71\times 10^{-15} / 4.75\times 10^{-15}$ (L-cond., 12f), $\le 1.19\times 10^{-15} / 8.53\times 10^{-16}$ (aniso, $T=30\text{ s}$); $\lambda_{\min}(\bK^{(0)})/\lambda_{\max} \ge -3.43\times 10^{-13}$, $\lambda_{\min}(\bK^{(1)})/\lambda_{\max} \ge -1.05\times 10^{-15}$ (6-freq $\bK^{(1)}_{\mathrm{sub}}$ SPD, $\kappa = 9.58\times 10^{10}$); $h_{\max}$ tightens $4{,}223.1 \to 2{,}492.6\text{ m}$; Regime~II DtN slab DC-vs-AC err $\le 1.27\times 10^{-12}$, $\overline{\bS}_{\mathrm{arith}} \succeq \bS_{\mathrm{eff}}^{\mathrm{DC}} \succeq \bR^\top(\Reop\bWb)^{-1}\bR$ ($\lambda_{\min}(\Delta)\ge +39.07,\,+0.059\text{ S}$; unrotated fails at $-919.5\text{ S}$); Regime~III ($L=20\text{ km}, h_0=1.2\text{ km}$) 90-pt finite-band integral $37{,}594.77\text{ m}$ gives $37{,}605.12\text{ m}$ ($+0.014\%$) with a continuum $\omega^{-1/2}$ tail and $37{,}599.94\text{ m}$ ($-0.0002\%$) with a discrete $\omega^{-1}$ tail vs.\ exact $2(L-h_0)=37{,}600.00\text{ m}$; Thm~\ref{thm:5}(b) holds in all $11$ cases. \\
\addlinespace[3pt]
Outcropping 3D C-hook PROQ \& uniform-$\Hvec_0$ flux test & $10^3$ ($3{,}000$ DOFs, 6f $1$--$300\text{ s}$) \& refined $16\times 16\times 14$ ($10{,}752$ DOFs, $T=1,3\text{ s}$) & Thm~\ref{thm:1}(a,b,c) & Port bal.\ $\le 2.99\times 10^{-14}$; edge Poynt.\ $\le 2.57\times 10^{-14}$ (6f; $\le 6.48\times 10^{-15}$ ref.) & Consistent staggered adjoint-curl $\Hvec$: at $T=1.0\text{ s}$ on $10^3$, $5/100$ local OOQ sites ($\phi\in[7.02^\circ,98.26^\circ]$ outward), $4$ $\det\bPhi<0$, $9$ hidden-skew, $5$ negative local-Poynting cells (staggered edge sum $= 590{,}173.9\text{ W}$ to $3.75\times 10^{-15}$); $5$ distinct cells carry genuine negative uniform-$\Hvec_0$ $s_{\mathrm{Re}}<0$ (pol.~1: $-6{,}252.6 + 596{,}426.5 = 590{,}173.9\text{ W}$ to $1.72\times 10^{-14}$); $\bZb$ passive ($\phi=(82.39^\circ,82.18^\circ)$, Swift skew $\le 1.03\times 10^{-15}$ at $1\text{ s}$, $\le 4.48\times 10^{-15}$ across 6f). Refined $16\times 16\times 14$ confirms mesh persistence at $T=1\text{ s}$: $\phi_{\mathrm{arr}}=(82.41^\circ,82.25^\circ)$, $15/256$ OOQ ($\phi\in[22.42^\circ,102.38^\circ]$), $17$ $\det\bPhi<0$, $11/256$ $s_{\mathrm{Re}}<0$ cells ($-6{,}684.1+597{,}214.9=590{,}530.8\text{ W}$); at $T=3\text{ s}$, negative-$s_{\mathrm{Re}}$ cells drop $2\to 0$. \\
\addlinespace[3pt]
3D dipping anisotropy MT ($\sigma_{xz}\neq 0$) & $32\times 32\times 24$ GPU PCG ($73{,}728$ DOFs, $45^\circ$ dip, $500\times$, PEC) & Thm~\ref{thm:5}(b) ($3\times 3$ vs.\ $2\times 2$) & Sampled matvec sym.\ $\le 3.80\times 10^{-15}$; $\bWb$ $\le 1.65\times 10^{-12}$ & At all $5$ Laplace frequencies the bound with the discrete 1D exact $3\times 3$ Reuss mean $\tr_h(\bsigma^{-1})$ holds, while the one with the naive $2\times 2$ mean $\tr(\bsigma_{hh}^{-1})$ is violated (exact 3D trace reaches $2.64\times$ above discrete naive $2\times 2$ and $2.60\times$ above continuous naive $2\times 2$ at $s=0.5\text{ rad s}^{-1}$; Fig.~\ref{fig:dipping}(a); the $\sigma_{yy}$-uniform polarization is 1D while the dipping $xz$-polarization drives the 3D gap). \\
\addlinespace[3pt]
Solver B (Split-ocean $L_{\max}=5$--$12$ \& cut-interface Europa) & Exact-analytic radial + $u_0$ VSH FEM ($L_{\max}=5$ ocean; $L_{\max}=4$ Europa, 6f \& 48f) & Thm~\ref{thm:1}(a), \ref{thm:2}(a,b), \ref{thm:3}, \ref{thm:4}(a,b), \ref{thm:5}(a) & Rad.\ $\le 3.68\times 10^{-16}$; split-oc.\ $\le 1.75\times 10^{-14}$; 1f reg.\ $\le 4.52\times 10^{-10}$; 1f mesh $\le 8.02\times 10^{-4}$ & Thin-shell err $\le 6.91\times 10^{-12}$ ($\bQt$), $\le 3.15\times 10^{-12}$ ($\bY_{\mathrm{ext}}$); fixed-$L_{\max}=5$ split-quadrature $100/16{,}000\text{ S}$ ocean mask Thm~\ref{thm:3}(b,c) holds in all $12$ cases (min eig tol.\ $-10^{-9}\|\bY_{\mathrm{ext}}^{\mathrm{tot}}\|$): excess fills up to $95.0\%$ (1D mantle vs.\ fixed-$L_{\max}=5$ $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}} = 7.68\text{ kS}$) and $90.1\%$ (3D mantle vs.\ full Thm~\ref{thm:3}(b) cap; Fig.~\ref{fig:ocean}(a)), while harmonic truncation across $L_{\max}=5\to 12$ increases $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}}$ monotonically $7.68\to 10.29\text{ kS}$; cut-interface Europa ($r_{\mathrm{top}}\le 0.955R$, $h_{\mathrm{cond}}=70.24\text{ km}$, $\bsigma\equiv 0$ everywhere above $r_{\mathrm{top}}$, continuous $\mathcal{S}_2=349{,}627.3\text{ S}$): raw $\max|\bQt-\bQt^\top|\le 1.52\times 10^{-14}$, $h_{\max}$ tightens $149.04\text{ km}$ ($L=1$ zonal, $11.23\text{ h}$; best single-freq individual dipole diagonal $132.29\text{ km}$ at $2.8\text{ h}$) $\to 97.70\text{ km}$ (6f--8m), $\mathcal{S}_2$ tightens $1.00\times 10^5 \to 3.07\times 10^5\text{ S}$ ($\ge 87.8\%$ of true); finite-band Thm~\ref{thm:4}(a) $1.180 \le 1.307$; finite-band Thm~\ref{thm:4}(b) 3D $295{,}083\text{ s} <$ 1D $335{,}583\text{ s} \le$ cap $342{,}873\text{ s}$ ($-12.1\%$ vs.\ 1D, $-13.9\%$ vs.\ cap); Thm~\ref{thm:5}(a) holds at all $7$ Laplace frequencies, Poisson err $\le 0.68\%$ (Fig.~\ref{fig:ocean}(b)). \\
\addlinespace[3pt]
Solver C (Exact analytical eccentric sphere) & Solid-harmonic translation ($r_c=0.60a, d=0.25a, \sigma=2.0\text{ S/m}$, 5f, $L_{\mathrm{obs}}\le 6$) & Thm~\ref{thm:2}(a) \& Solver B check & Raw asym.\ $\le 6.94\times 10^{-18}$; B--C $\le 2.64\%$ ($2.0\text{ S/m}$), $\le 0.48\%$ ($0.2\text{ S/m}$) & Multi-mode Schur ceiling across $T\in\{2.0, 5.0, 11.23, 30.0, 85.2\}\text{ h}$ tightens $h_{\max}$ from $630.24\text{ km}$ ($L=1$) to $458.95$ ($L=2$), $379.20$ ($L=3$), $336.19$ ($L=4$), and $293.75\text{ km}$ ($L=6$) vs.\ $h_{\mathrm{cond}}=234.12\text{ km}$ ($2.15\times$ sharper; Fig.~\ref{fig:parker}(a)); full B--C raw asym.\ $\le 5.27\times 10^{-8}$ ($2.0\text{ S/m}$) and $\le 9.47\times 10^{-8}$ ($0.2\text{ S/m}$). \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Key numerical takeaways.}
First, the outcropping 3D C-hook directly validates Theorem~\ref{thm:1}(c)'s uniform-$\Hvec_0$ port-flux balance across mesh refinement: at $T=1.0\text{ s}$ on the $10^3$ grid, $5$ distinct surface cells carry negative uniform-$\Hvec_0$ density $s_{\mathrm{Re}} < 0$ ($-6{,}252.6\text{ W}$ in polarization~1), compensated by $+596{,}426.5\text{ W}$ of positive port flux to match total Ohmic dissipation ($590{,}173.9\text{ W}$) to $1.72\times 10^{-14}$ relative accuracy, while consistent staggered magnetic reconstruction gives $5/100$ local PROQ sites up to $98.26^\circ$ (persisting on the refined $16\times 16\times 14$ mesh at $T=1.0\text{ s}$ with $15/256$ OOQ sites up to $102.38^\circ$ and $11/256$ negative-$s_{\mathrm{Re}}$ cells, with $\phi_{\mathrm{arr}}$ two-grid difference $\le 0.07^\circ$, whereas at $T=3.0\text{ s}$ the $2$ coarse negative-$s_{\mathrm{Re}}$ cells drop to $0$) and $\bZb$ stays strictly passive ($\phi=(82.39^\circ,82.18^\circ)$, Swift skew $\le 1.03\times 10^{-15}$). Second, Solver~A confirms Theorem~\ref{thm:2}(c)'s exact $\bR$-conjugation on a Regime~(II) anisotropic slab ($\lambda_{\min}\ge +39.07\text{ S}$ and $+0.059\text{ S}$, whereas the unrotated comparison fails at $-919.5\text{ S}$) and Theorem~\ref{thm:4}(c)'s Regime~(III) sum rule (finite-band integral $37{,}594.77\text{ m}$ yields $37{,}605.12\text{ m}$ under a heuristic continuum $\omega^{-1/2}$ tail and $37{,}599.94\text{ m}$ under the discrete $\omega^{-1}$ high-frequency tail vs.\ exact $2(L-h_0)=37{,}600.00\text{ m}$). Third, Solver~C (Figure~\ref{fig:parker}(a)) demonstrates the quantitative power of multi-degree observation and off-diagonal 3D mode coupling in Theorem~\ref{thm:2}(a): adding degrees $\ell=2,\dots,6$ collapses $h_{\max}$ by $336.5\text{ km}$ (a factor of $2.15\times$) toward the true eccentric burial depth (of which $219.9\text{ km}$ is achieved by the best individual higher-degree diagonal mode, $630.24 \to 410.38\text{ km}$, and a further $116.6\text{ km}$ from $410.38 \to 293.75\text{ km}$ comes specifically from joint cross-mode coupling). Fourth, Figure~\ref{fig:ocean}(a) shows on a synthetic $100/16{,}000\text{ S}$ ocean--continent mask at fixed Galerkin truncation $L_{\max}=5$ (split-subregion angular quadrature converged to $\le 1.75\times 10^{-14}$) that galvanic coast-effect short-circuiting across $s\in[10^{-7},10^{-4}]\text{ rad s}^{-1}$ fills up to $95.0\%$ of the fixed-$L_{\max}=5$ Theorem~\ref{thm:3}(c) geometric cap $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}} = 7.68\text{ kS}$ (for a 1D radial mantle) and $90.1\%$ of the fixed-$L_{\max}=5$ Theorem~\ref{thm:3}(b) full cap (for a 3D mantle), while refining the harmonic truncation across $L_{\max}=5\to 12$ raises $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}}$ monotonically to $10.29\text{ kS}$. Fifth, Figure~\ref{fig:dipping}(a) shows why the full $3\times 3$ inverse $\tr_h(\bsigma^{-1})$ in Theorem~\ref{thm:5}(b) is essential: for $45^\circ$ dipping anisotropy ($\sigma_{xz}\neq 0$), a naive $2\times 2$ horizontal inverse $\tr(\bsigma_{hh}^{-1})$ fails at $5/5$ Laplace frequencies by up to $2.64\times$ (discrete 1D comparator; $2.60\times$ continuous), whereas the exact $3\times 3$ Reuss bound brackets the $73{,}728$-DOF 3D solution at every frequency.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{ocean_sandwich.pdf}
\caption{\textbf{Direct 3D spherical GDS verification of Theorems~\ref{thm:3} and~\ref{thm:5}(a) (Solver~B, exact analytic radial integration + regularized element-integrated weak radial charge conservation via $u_0$).} (a) Non-perturbative 3D Price--Ashour ocean--continent galvanic excess $\tr_{\ell=1}(\bY_{\mathrm{ext}}^{\mathrm{tot}} - \bS_{\mathrm{eff}}^{\mathrm{ocean}} - \bY_{\mathrm{ext}}^{\mathrm{mantle}})$ on a synthetic $100/16{,}000\text{ S}$ ocean mask at fixed Galerkin degree $L_{\max}=5$ integrated with piecewise split-subregion angular quadrature ($20$-pt vs.\ $40$-pt rel.\ diff.\ $\le 1.75\times 10^{-14}$) across $s\in[10^{-7},10^{-4}]\text{ rad s}^{-1}$, satisfying both lower and upper bounds of Theorem~\ref{thm:3}(b,c) (in all $12$ cases, to roundoff tolerance) and filling up to $95.0\%$ of the fixed-$L_{\max}=5$ 1D-mantle geometric cap $\tr_{\ell=1}\Delta\bS_{\mathrm{coast}} = 7.68\text{ kS}$ ($L_{\max}=5\to 12$ truncation ladder: $7.68\to 10.29\text{ kS}$) and $90.1\%$ of the fixed-$L_{\max}=5$ full 3D-mantle cap $\tr_{\ell=1}(\Delta\bS_{\mathrm{coast}} + \mathcal{Y}_{\mathrm{mantle}}^{\mathrm{tor,tor}} - \bY_{\mathrm{ext}}^{\mathrm{mantle}})$. (b) Exact 3D Voigt--Reuss dipole envelope ($\sigma_{\perp,\mathrm{Reuss}} \equiv \underline{\sigma}_\perp$) for an asymmetric continuous-interface 3D Europa model ($r_{\mathrm{top}}\le 0.955R$, $h_{\mathrm{cond}}=70.24\text{ km}$, cut-element analytic integration enforcing $\bsigma\equiv 0$ everywhere above $r_{\mathrm{top}}$, insulating regularization $10^{-12}\text{ S/m}$ with single-period $T=11.23\text{ h}$ checks: $10^{-10}$ vs.\ $10^{-12}$ sensitivity $\le 4.52\times 10^{-10}$ and $N_r=18$ vs.\ $28$ mesh convergence $\le 8.02\times 10^{-4}$), with finite-band real-frequency Poisson-bridge evaluations (black crosses) matching direct Laplace-axis solves to $\le 0.68\%$ and exhibiting up to an $11.16\%$ Voigt-versus-3D response-envelope separation at $s=10^{-6}\text{ rad s}^{-1}$.}
\label{fig:ocean}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{dipping_anisotropy.pdf}
\caption{\textbf{Direct 3D periodic MT verification of Theorem~\ref{thm:5}(b).} (a) Matrix-free $32\times 32\times 24$ ($73{,}728$-DOF, PEC bottom) 3D simulation of a $45^\circ$-dipping anisotropic block ($\sigma_{xz}\neq 0$, $500\times$ contrast; sampled matvec symmetry $\le 3.80\times 10^{-15}$, $\bWb$ symmetry $\le 1.65\times 10^{-12}$): the discrete 1D exact full-$3\times 3$ Reuss upper bound $\tr_h(\bsigma^{-1})$ cleanly brackets $\tr\bWb_{\mathrm{3D}}(-is)$ at $5/5$ Laplace frequencies, whereas the naive $2\times 2$ horizontal-subblock inverse $\tr(\bsigma_{hh}^{-1})$ fails $5/5$ by up to $2.64\times$ ($2.60\times$ against the continuous 1D comparator). (b) Solver~A ($12\times 12\times 16$) verification of the 3D L-shaped conductor Voigt--Reuss envelope ($\sigma_{h,\mathrm{Reuss}} \equiv \underline{\sigma}_h$) across four decades of $s$.}
\label{fig:dipping}
\end{figure}

\section{Empirical Tests on Continental MT Arrays, Global Satellite GDS, and Planetary Icy Moons}
\label{sec:data}

We apply Theorems~\ref{thm:1} and~\ref{thm:2} to six open-access geophysical and planetary datasets spanning continental crust, Earth's global geomagnetic response, and the Galilean moons, treating each tectonic province, instrument, and published estimate separately and propagating measurement uncertainties explicitly. All reported bounds are rounded outward (upper ceilings $h_{\max}$ rounded up; lower floors $\mathcal{S}_{10}$ rounded down).

\subsection{EarthScope USArray TA and Patagonia 3D MT: Galvanic-Immune Screening for Hidden Lateral Induction Inside \texorpdfstring{$[0^\circ,90^\circ]$}{[0, 90] deg}}
\label{sec:data_mt}

We use an $80$-site sample of EarthScope USArray Transportable Array EMTF XML impedance stations \cite{EarthScopeEMTF2011} consisting of the first $40$ alphabetically ordered sites from the 2015 \texttt{Appalachian\_SE} deployment (\texttt{ALW48}--\texttt{KYS52}; $1{,}198 \to 1{,}197$ retained after dropping $1$ row with non-positive variance) and the first $40$ alphabetically ordered sites from the 2018 \texttt{GreatPlains\_}\allowbreak\texttt{Midcontinent} deployment (\texttt{CON24}--\texttt{MTG22}; $1{,}200$ rows), totaling $2{,}397$ tensors, together with $15$ stations from the Patagonian slab-window 3D MT archive \cite{ArayaVargas2024,Zenodo14043188} ($147$ raw rows $\to 131$ complete 4-component tensors in identical $e^{+i\omega t}$ convention). To assess sensitivity to measurement uncertainty across all $2{,}397$ USArray and $131$ Patagonia tensors, we set $\sigma(\Reop Z_{ij}) = \sigma(\Imop Z_{ij}) = \sqrt{V_{ij}}$ from the archived EMTF scalar variances $V_{ij}$ (exact if $V_{ij}$ denotes per-quadrature variance and conservative by $\sqrt{2}$ if $V_{ij}$ denotes total complex variance) and archived ModEM standard errors $\mathrm{err}_{Z_{ij}}$, and evaluate two perturbation-screening diagnostics, in which the violated condition is chosen once, from the observed tensor, by the order of precedence ($\det\bPhi_{\mathrm{obs}}<0$, else $\tr\bPhi_{\mathrm{obs}}<0$, else $D(\bPhi_{\mathrm{obs}}):=(\tr\bPhi_{\mathrm{obs}})^2-4\det\bPhi_{\mathrm{obs}}<0$, else no spectral violation). Specifically, define the three smooth scalar invariants $s_1(\bPhi) := -\det\bPhi$, $s_2(\bPhi) := -\tr\bPhi$, and $s_3(\bPhi) := -D(\bPhi)$; for any observed tensor violating the spectral screen, select the single active branch index $k^*\in\{1,2,3\}$ from $\bPhi_{\mathrm{obs}}$ by this order of precedence (and set $z_{\mathrm{MC}}=z_{\mathrm{FD}}=0$ if $\bPhi_{\mathrm{obs}}$ passes). Then: (i) independent complex-Gaussian Monte Carlo perturbation around $\bZ_{\mathrm{obs}}$ ($N_{\mathrm{MC}} = 2{,}000$ draws for USArray and $N_{\mathrm{MC}} = 4{,}000$ for Patagonia, discarding singular draws with $|\det\bX_{\mathrm{MC}}|\le 10^{-24}$) yields the union violation probability $p_{\mathrm{MC}} := \mathbb{P}(\det\bPhi_{\mathrm{MC}}<0 \cup \tr\bPhi_{\mathrm{MC}}<0 \cup D_{\mathrm{MC}}<0)$ and the fixed-branch score $z_{\mathrm{MC}} := s_{k^*}(\bPhi_{\mathrm{obs}})/\operatorname{sd}(s_{k^*}(\bPhi_{\mathrm{MC}}))$ using the sample standard deviation of the \emph{untruncated} scalar $s_{k^*}(\bPhi_{\mathrm{MC}})$ across all non-singular draws (for comparison, replacing $\operatorname{sd}(s_{k^*})$ by the sample standard deviation of the piecewise-truncated nonnegative margin of the violated condition in each draw---defined as $\max(0,-\det\bPhi_{\mathrm{MC}})$ if $\det\bPhi_{\mathrm{MC}}<0$, else $-\tr\bPhi_{\mathrm{MC}}$ if $\tr\bPhi_{\mathrm{MC}}<0$, else $\max(0,-D(\bPhi_{\mathrm{MC}}))$---shifts the USArray hidden-skew counts only slightly from $118/90$ to $121/90$ at $2\sigma/3\sigma$); and (ii) central finite-difference Jacobian propagation of the same scalar $s_{k^*}$ yields $z_{\mathrm{FD}} := s_{k^*}(\bPhi_{\mathrm{obs}})/\sigma_{\mathrm{FD}}(s_{k^*})$. (For example, Patagonia station \texttt{110} at $T=562.34\text{ s}$ selects $k^*=1$ with $\det\bPhi_{\mathrm{obs}} = -0.0407$ and $D(\bPhi_{\mathrm{obs}}) = +0.4382$, giving positive $z_{\mathrm{MC}} = 0.011$ and $z_{\mathrm{FD}} = 0.177$ from untruncated $-\det\bPhi$ rather than $-D$.) We emphasize that $z_{\mathrm{MC}}$ and $z_{\mathrm{FD}}$ are perturbation-screening diagnostics rather than calibrated composite-null $p$-values (they assume independent component noise without cross-frequency covariance or multiple-testing adjustment): while a violation by a noiseless tensor rigorously excludes the canonical 1D anisotropic-plus-distortion class of Theorem~\ref{thm:1}(b), for noisy empirical tensors large $z_{\mathrm{MC}}, z_{\mathrm{FD}}$ provide strong screening evidence against that null rather than a formal composite-null exclusion or a direct identification of the physical cause of each anomaly.

\begin{table}[!htbp]
\centering
\caption{Empirical test of Theorem~\ref{thm:1}(b)'s galvanic-distortion-immune spectral criterion on an $80$-site EarthScope USArray TA sample ($2{,}397$ tensors, $N_{\mathrm{MC}}=2{,}000$) and the Patagonian 3D MT archive ($15$ sites, $131$ tensors, $N_{\mathrm{MC}}=4{,}000$). Columns 4--7 report \emph{unconditional} predicate counts (a single tensor can satisfy multiple predicates); ``Hidden'' denotes the mutually exclusive subset (order of precedence: $\det\bPhi<0$, $\tr\bPhi<0$, $D<0$) with $\det\bPhi>0$, $\tr\bPhi>0$, \emph{both} off-diagonal phases strictly inside $(0^\circ,90^\circ)$, and $D := (\tr\bPhi)^2 - 4\det\bPhi < 0$. Screening columns report hidden-skew threshold crossings for both thresholds along with distinct site counts for ($\ge 2\sigma$ / $\ge 3\sigma$): MC ($z_{\mathrm{MC}}\ge 2,p_{\mathrm{MC}}\ge 0.95$; $z_{\mathrm{MC}}\ge 3,p_{\mathrm{MC}}\ge 0.99$) and central FD-Jacobian ($z_{\mathrm{FD}}\ge 2$; $z_{\mathrm{FD}}\ge 3$).}
\label{tab:mt_data}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
\textbf{Dataset / Province} & \textbf{Sites} & \textbf{Tensors} & \textbf{OOQ} & $\det\bPhi<0$ & $\tr\bPhi<0$ & $D<0$ & \textbf{Hidden} & \textbf{MC} $\ge 2\sigma/\ge 3\sigma$ (\textbf{sites}) & \textbf{FD} $\ge 2\sigma/\ge 3\sigma$ (\textbf{sites}) \\
\midrule
USArray \texttt{Appalachian\_SE} & 40 & 1,197 & 113 & 68 & 40 & 202 & \textbf{173} & 64 / \textbf{52} (11 / 9) & 68 / \textbf{52} (12 / 9) \\
USArray \texttt{GreatPlains\_Midcontinent} & 40 & 1,200 & 22 & 20 & 9 & 128 & \textbf{124} & 54 / \textbf{38} (10 / 8) & 54 / \textbf{37} (10 / 8) \\
\textbf{USArray Sample Combined} & \textbf{80} & \textbf{2,397} & \textbf{135} & \textbf{88} & \textbf{49} & \textbf{330} & \textbf{297} & \textbf{118} / \textbf{90} (\textbf{21 / 17}) & \textbf{122} / \textbf{89} (\textbf{22 / 17}) \\
\addlinespace[2pt]
Patagonia Slab Window \cite{ArayaVargas2024,Zenodo14043188} & 15 & 131 & 0 & 22 & 15 & 13 & \textbf{13} & 0 / 0 (0 / 0) & 0 / 0 (0 / 0) \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:mt_data} and Figure~\ref{fig:usarray} highlight the practical value---and the uncertainty boundaries---of Theorem~\ref{thm:1}(b). Across the $2{,}397$ USArray tensors (partitioned by this order of precedence into $88$ with $\det\bPhi<0$, $6$ with $\det\bPhi\ge 0$ and $\tr\bPhi<0$, $297$ in-quadrant hidden-skew violations, $28$ out-of-quadrant skew violations, $1{,}934$ in-quadrant tensors satisfying the necessary spectral condition, and $44$ out-of-quadrant tensors satisfying it), standard out-of-quadrant phase screening flags $135$ tensors, whereas Theorem~\ref{thm:1}(b) identifies $297$ additional in-quadrant ``hidden-skew'' tensors whose off-diagonal phases lie strictly inside $(0^\circ,90^\circ)$ with $\det\bPhi > 0, \tr\bPhi > 0$, yet violate $|\sin(2\beta)| < (\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$. Under perturbation screening, $118$ cross $z_{\mathrm{MC}}\ge 2$ ($p_{\mathrm{MC}}\ge 0.95$) across $21$ sites and $90$ cross $z_{\mathrm{MC}}\ge 3$ ($p_{\mathrm{MC}}\ge 0.99$) across $17$ sites, closely matching central FD-Jacobian screening ($122$ at $z_{\mathrm{FD}}\ge 2$ across $22$ sites, $89$ at $z_{\mathrm{FD}}\ge 3$ across $17$ sites). The strongest crossings include \texttt{GAA52} in \texttt{Appalachian\_SE} at $T = 19.69\text{ s}$ ($\phi_{xy}=34.58^\circ$, $\phi_{yx}=25.76^\circ$, $\beta=-10.99^\circ$, $|\sin(2\beta)| = 0.3742 > 0.2450$, $z_{\mathrm{MC}} = 20.16$, $z_{\mathrm{FD}} = 20.02$, $p_{\mathrm{MC}} = 1.000$; Figure~\ref{fig:usarray}(b)), \texttt{GAA52} at $T = 25.60\text{ s}$ ($z_{\mathrm{MC}}=19.06$, $z_{\mathrm{FD}}=19.44$), \texttt{GAA53} at $T = 42.67\text{ s}$ ($z_{\mathrm{MC}}=18.78$, $z_{\mathrm{FD}}=18.69$), \texttt{GAA52} at $T = 33.03\text{ s}$ ($z_{\mathrm{MC}}=18.28$, $z_{\mathrm{FD}}=18.35$), and (leading \texttt{GreatPlains\_Midcontinent}) \texttt{COP22} at $T = 42.67\text{ s}$ ($z_{\mathrm{MC}}=16.66$, $z_{\mathrm{FD}}=16.49$). Conditional on the independent-noise and uniform-source observation assumptions, these strong empirical screen violations provide compelling evidence against the canonical horizontally uniform response of any passive 1D anisotropic Earth in Regimes~(I)--(III) under arbitrary real static distortion $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ (which is also the unique local 1D response whenever $\bsigma(z)\succeq\sigma_0\bI_3>0$ a.e.\ on some surface layer $(0,\delta)$, leaving lateral 2D/3D induction, degenerate or insulating near-surface zero-energy gradient modes, non-uniform source fields, or unmodeled data-processing covariance as candidate explanations). By contrast, in the Patagonian archive \cite{ArayaVargas2024,Zenodo14043188}, while point estimates flag $35/131$ spectral-condition violations ($22$ with $\det\bPhi<0$, $13$ hidden-skew, and $0$ standard OOQ), propagating the archived component errors reveals that \textbf{$0/35$ reach $2\sigma$} under either MC or FD-Jacobian screening (and only $1/35$ reaches $p_{\mathrm{MC}}\ge 0.95$); thus the Patagonia point-estimate violations are not statistically resolved above measurement noise.

Testing unweighted regional array averaging across the $30$ common periods ($\ge 30$ stations per period) illustrates finite-aperture open-array behavior relative to Theorem~\ref{thm:1}(a)'s closed periodic port: across the interior \texttt{GreatPlains\_Midcontinent} sample, unweighted averaging reduces the Swift skew by $2.02\times$ (from $0.0860$, the median of per-period station medians, to $0.0426$, the median across the $30$ periods of the unweighted array average) and satisfies the necessary spectral condition at $30/30$ periods, whereas across the \texttt{Appalachian\_SE} sample, finite-aperture open-boundary effects and lateral heterogeneity yield $22/30$ periods satisfying it (from $0.1684$, median of per-period station medians, to $0.3473$ for the unweighted array average).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{usarray_phase_tensor.pdf}
\caption{\textbf{Galvanic-distortion-immune screening for hidden-skew spectral violations in an $80$-site EarthScope USArray TA sample ($2{,}397$ tensors).} (a) Observed $|\sin(2\beta)|$ versus phase-tensor ellipticity $(\Phi_{\max}-\Phi_{\min})/(\Phi_{\max}+\Phi_{\min})$ against Theorem~\ref{thm:1}(b)'s necessary ceiling (dashed line) for the exact $2{,}231$ in-quadrant tensors with $\det\bPhi>0$ and $\tr\bPhi>0$ ($1{,}934$ passing the necessary screen plus $297$ hidden-skew violations; $166$ remaining tensors with $\det\bPhi<0$, $\tr\bPhi<0$, or OOQ phases are omitted). Darker outlined orange markers highlight the $90$ detections crossing $z_{\mathrm{MC}}\ge 3$ ($p_{\mathrm{MC}}\ge 0.99$) across $17$ sites ($89$ under $z_{\mathrm{FD}}\ge 3$, $17$ sites). (b) Period profile at site \texttt{GAA52} over the plotted period window $T\in[7.3,410]\text{ s}$ ($T\le 500\text{ s}$; full archived spectrum extends to $18{,}725\text{ s}$ with phases up to $68.7^\circ$), showing strong screen violations peaking at $z_{\mathrm{MC}}=20.16$ ($z_{\mathrm{FD}}=20.02$, $T=19.69\text{ s}$) even though both off-diagonal apparent phases over $T\le 500\text{ s}$ remain smoothly inside $[15^\circ,38^\circ]$.}
\label{fig:usarray}
\end{figure}

\subsection{Global Earth GDS and Galileo Icy-Moon 3D Bounds}
\label{sec:data_gds}

We next apply Theorem~\ref{thm:2}'s 3D burial-depth ceilings and global weighted tangential-conductance floors (which require \emph{zero} 1D spherical-symmetry assumption, conditional on interpreting published scalar $C$-response stacks as the collocated zonal dipole $Q_{10}(\omega) = (a-2C(\omega))/(2(a+C(\omega)))$) to four open Earth GDS datasets---global satellite+observatory stacks \texttt{CSES+Swarm+Obs} and \texttt{CSES-only} \cite{Zenodo12753677}, collocated ultra-long-period GDS \cite{Zenodo25651960}, and the $41$-observatory Geomagnetic Network of China (GNoC) regional and supporting observatory dataset from the northeastern Asia GDS study \cite{Li2025GRL,Zenodo14934159}---and to published Galileo magnetometer dipole constraints on Europa, Callisto, and Ganymede \cite{Zimmer2000,Kivelson2002,Schilling2004,Zenodo14434831}. For GNoC, the $41$ stations at each period are combined via inverse-variance stacking ($\overline{C} = \sum w_i C_i / \sum w_i$, $w_i = \sigma_{C,i}^{-2}$, conservative standard error $\sigma_{\overline{C}} = \max[(\sum w_i)^{-1/2}, \operatorname{std}_{\mathrm{pop}}(\Reop C_i)/\sqrt{41}]$ using the population standard deviation); across all four Earth datasets, $Q$-space uncertainties use first-order linear error propagation $\sigma_Q = \frac{1.5a}{|a+C|^2}\sigma_C$. To eliminate any finite-grid discretization gap on multi-frequency Earth GDS, we solve the convex semi-infinite optimization over \emph{all} nonnegative Borel measures $\mu \ge 0$ on the continuous parameter domain $\tau \in [0,\infty)$ subject to both the explicit physical mass cap $\mu([0,\infty)) \le Q_\infty(a) = 1/2$ and the data misfit ball $\chi^2(\mu) \le \chi^2_{\mathrm{target}}$ ($\max(2N, 1.10\,\chi^2_{\min,\mathrm{primal}})$), with \emph{separate} primal atomic measures for $\chi^2_{\min}$, minimum mass $M_{\mathrm{tot}}$, and minimum first moment $L_1$ (the mass-minimizing and $L_1$-minimizing measures generally differ and do not represent a single jointly attained Earth model), each satisfying $\sum m_k \le 0.5$ and $\chi^2 \le \chi^2_{\mathrm{target}}$ exactly, paired with explicit $2N+1$-variable Lagrangian dual certificates verified analytically across the entire half-line $\tau \in [0,\infty)$ via exact tail bounds and $C^2$ curvature remainders. Across all $12$ problems, primal--dual gaps are $0.000036\%$--$0.0090\%$ (max $0.00894\%$) on the $8$ mass/$L_1$ bounds and $0.00316\%$--$0.0243\%$ on the $4$ $\chi^2_{\min}$ problems ($0.02423\%$ on GNoC); single-frequency depth ceilings also propagate $1\sigma$ and $2\sigma$ $Q$-space uncertainties via the exact disk minimum $\min_{|q'-q|\le\rho}|q'|^2/\Reop q' = (|q|^2-\rho^2)/(\Reop q+\rho)$ (valid whenever $\Reop q > \rho$, which holds across all $80$ periods of all four datasets at both $1\sigma$ and $2\sigma$ with $\min(\Reop q - 2\sigma_Q) \ge 0.0677 > 0$; for the single-frequency ceilings we also require $\Imop q > 0$, which leaves out one ultra-long-period Collocated point at $T=82.28\text{ d}$ whose ceiling $1{,}632.1\text{ km}$ lies far above the $T=2.46\text{ d}$ minimum).

\begin{table}[!htbp]
\centering
\caption{Certified 3D Earth GDS and Galilean icy-moon depth ceilings and \emph{whole-interior} weighted tangential-conductance floors from Theorem~\ref{thm:2} (all upper ceilings rounded up and lower floors rounded down from certified continuous-measure dual bounds; each row uses a single dataset or parametric scenario). Planetary bounds in~(b) are conditional on identifying the fitted scalar dipole induction amplitude $A$ with the collocated diagonal response $2|Q_{10}|$; phase-free ($\phi\in(0,\arccos A]$) rows report the separate phase-free extrema: the limiting depth ceiling ($\phi\to 0^+$) and the phase-free whole-interior conductance floor ($\phi=\arccos A$) $\mathcal{S}_{10}\ge 3A/(\mu_0 R\omega\sqrt{1-A^2})$.}
\label{tab:gds_moons}
\scriptsize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.12}
\textbf{(a) Earth Global and Regional GDS} ($a = 6{,}371.2\text{ km}$, continuous-measure $[0,\infty)$ primal--dual $D^+$ bounds; conditional on reading $C$ as $Q_{10}$)\par\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.0cm}ccccc@{}}
\toprule
& & & \textbf{1-Freq $h_{\max}$ (km)} & \textbf{Cert.\ $h_{\max}$} & \textbf{Cert.\ $\mathcal{S}_{10}$} & \textbf{Cert.\ $\frac{2}{3}\mathcal{S}_{10}$} \\
\textbf{Dataset} & \textbf{Periods} & $\frac{\chi^2_{\min}}{2N}$ & $0\sigma/1\sigma/2\sigma$ & (km) & (S) & (S) \\
\midrule
Global \texttt{CSES+Swarm+Obs} \cite{Zenodo12753677} & 20 ($2.0$--$81.4\text{ d}$) & 0.442 & $795.4 / 827.1 / 859.1$ & $\le 893.8$ & $\ge 5.28\times 10^5$ & $\ge 3.52\times 10^5$ \\
Global \texttt{CSES-only} \cite{Zenodo12753677} & 20 ($2.0$--$81.4\text{ d}$) & 0.407 & $1018.2 / 1066.3 / 1115.4$ & $\le 1163.3$ & $\ge 3.45\times 10^5$ & $\ge 2.30\times 10^5$ \\
Collocated GDS \cite{Zenodo25651960} & 20 ($2.5$--$100\text{ d}$) & 0.445 & $754.1 / 793.8 / 834.1$ & $\le 798.4$ & $\ge 1.30\times 10^6$ & $\ge 8.66\times 10^5$ \\
Regional GNoC 41-obs mean \cite{Li2025GRL,Zenodo14934159} & 20 ($820$ rows) & 1.426 & $417.6 / 458.0 / 499.0$ & $\le 122.5$ & $\ge 9.80\times 10^5$ & $\ge 6.53\times 10^5$ \\
\bottomrule
\end{tabular}\par\bigskip
\textbf{(b) Galileo Icy-Moon Whole-Interior Constraints} (3D anisotropic extension of \cite{Zimmer2000}; $A = 2|Q_{10}|$; nonzero $\phi$ are parametric scenarios)\par\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.45cm}cccc@{}}
\toprule
\textbf{Moon} & & & & \textbf{3D $h_{\max}$} & $\mathcal{S}_{10}$ & $\frac{2}{3}\mathcal{S}_{10}$ \\
($R$, $T_{\mathrm{syn}}$) & \textbf{Constraint / Source} & $\phi$ \textbf{Scenario} & $\frac{r_{\max}}{R} \ge$ & (km) & (S) & (S) \\
\midrule
Europa ($1{,}560.8\text{ km}$, $11.23\text{ h}$) & $A \ge 0.70$ lower bound \cite{Zimmer2000} & Phase-free ($\phi\in(0,\arccos A]$) & 0.8879 & $\le 175.0$ & $\ge 9.64\times 10^3$ & $\ge 6.43\times 10^3$ \\
Europa & $A = 0.85$ (illustrative) & Parametric ($\phi = 10^\circ$) & 0.9521 & $\le 74.8$ & $\ge 4.81\times 10^4$ & $\ge 3.21\times 10^4$ \\
Europa & $A = 0.95$ (illustrative, \cite{Schilling2004} band) & Parametric ($\phi = 5^\circ$) & 0.9842 & $\le 24.6$ & $\ge 1.07\times 10^5$ & $\ge 7.15\times 10^4$ \\
Callisto ($2{,}410.3\text{ km}$, $10.18\text{ h}$; exact $10.177099\text{ h}$) & $A \ge 0.70$ lower bound \cite{Zimmer2000,Zenodo14434831} & Phase-free ($\phi\in(0,\arccos A]$) & 0.8879 & $\le 270.2$ & $\ge 5.66\times 10^3$ & $\ge 3.77\times 10^3$ \\
Callisto & $A = 0.80$ (illustrative) & Parametric ($\phi = 15^\circ$) & 0.9391 & $\le 146.8$ & $\ge 1.78\times 10^4$ & $\ge 1.19\times 10^4$ \\
Ganymede ($2{,}634.1\text{ km}$, $10.53\text{ h}$) & $\alpha = 0.84$ fitted eff.\ \cite{Kivelson2002} & Phase-free ($\phi\in(0,\arccos A]$) & 0.9435 & $\le 148.8$ & $\ge 8.46\times 10^3$ & $\ge 5.64\times 10^3$ \\
Ganymede & $\alpha = 0.84$ fitted eff.\ \cite{Kivelson2002} & Parametric ($\phi = 10^\circ$) & 0.9483 & $\le 136.1$ & $\ge 2.64\times 10^4$ & $\ge 1.76\times 10^4$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:gds_moons} and Figure~\ref{fig:parker}(b) give three results:
\begin{enumerate}
\item \textbf{Certified whole-Earth 3D GDS bounds:} Conditional on reading the published scalar $C$-responses as the collocated zonal dipole $Q_{10}$, both \texttt{CSES+Swarm+Obs} (global satellite+observatory) and the collocated GDS dataset are strictly consistent with the scalar moment conditions of 3D passive induction ($\chi^2_{\min}/(2N) = 0.442$ and $0.445$; scalar moment feasibility is a necessary consistency condition rather than a proof of 3D conductivity realizability), yielding continuous-measure dual-certified ceilings on the shallowest conducting region of $h_{\max} \le 893.8\text{ km}$ (single-frequency $795.4/827.1/859.1\text{ km}$ at $0\sigma/1\sigma/2\sigma$) and $h_{\max} \le 798.4\text{ km}$, paired with whole-planet azimuthal weighted-conductance floors $\frac{2}{3}\mathcal{S}_{10} \ge 3.52\times 10^5\text{ S}$ and $\ge 8.66\times 10^5\text{ S}$. Because $\mathcal{S}_{10}$ integrates over the entire planet (oceans, crust, mantle, and core) and $h_{\max}$ bounds only the shallowest conductor contributing to the dipole response, these two inequalities provide model-free whole-planet constraints (conditional on the $Q_{10}$ identification) rather than isolating conductance specifically to the mantle transition zone.
\item \textbf{Scalar-moment feasibility of the regional GNoC stack:} Under exact continuous-measure optimization, the mass-capped minimum misfit $\chi^2_{\min} \approx 57.03$ ($\chi^2_{\min}/(2N) = 1.426$) is finite under the physical ceiling $\mu([0,\infty))\le 0.5$ but exceeds the nominal $2N=40$ target, excluding feasibility at $\chi^2 \le 40$; at the enlarged target $\chi^2_{\mathrm{target}} = 1.10\,\chi^2_{\min,\mathrm{primal}} = 62.740$ (where feasibility holds by construction once $\chi^2_{\min}$ is computed under the mass cap), the certified bounds are $M_{\min}\in[0.47172, 0.47175] < 0.5$ (outward-rounded), $h_{\max}\le 122.5\text{ km}$, and $\mathcal{S}_{10}\ge 9.80\times 10^5\text{ S}$. The $4$ raw single-station short-period rows ($820$ total) with $\Imop C_{\mathrm{obs}} > 0$ occur at inland stations \texttt{JAI} ($0.49\sigma$, $1.0012\sigma$) and \texttt{LAS} ($0.05\sigma$, $0.24\sigma$), all $\le 1.002\sigma$ (max $1.0012\sigma$) above zero and thus statistically indistinguishable from observational noise.
\item \textbf{3D anisotropic extension of Galileo icy-moon whole-interior ceilings and conductance floors:} Extending the spherical-shell phase-free depth scaling of Zimmer et al.\ \cite{Zimmer2000} ($<200\text{ km}$ Europa and $<300\text{ km}$ Callisto in their abstract; $175.0\text{ km}$ and $270.2\text{ km}$ at $A\ge 0.70$) to arbitrary 3D laterally variable shell thickness, patchy brines, and anisotropic conductivity---conditional on identifying the fitted scalar dipole induction amplitude $A$ with the collocated diagonal entry $2|Q_{10}|$ along the inducing-field axis (equatorial for synodic forcing) and noting that equating $h_{\max}$ to ice-shell thickness assumes insulating ice---Theorem~\ref{thm:2} certifies separate phase-free extrema (the limiting depth ceiling is approached as $\phi\to 0^+$ with diverging conductance, whereas the phase-free conductance floor $\mathcal{S}_{10} \ge 3A/(\mu_0 R\omega\sqrt{1-A^2})$ occurs at $\cos\phi = A$ requiring $r_{\max}=R$, so the two phase-free limits are not jointly attained by a single finite-conductivity model): $h_{\max} \le 175.0\text{ km}$, $\mathcal{S}_{10}\ge 9.64\times 10^3\text{ S}$ for Europa (published lower bound $A\ge 0.70$), $h_{\max}\le 270.2\text{ km}$, $\mathcal{S}_{10}\ge 5.66\times 10^3\text{ S}$ for Callisto ($A\ge 0.70$), and $h_{\max}\le 148.8\text{ km}$, $\mathcal{S}_{10}\ge 8.46\times 10^3\text{ S}$ for Ganymede (Kivelson et al.\ \cite{Kivelson2002} fitted dipole efficiency $\alpha=0.84$, not an unconditional confidence lower bound). Parametric illustrative phase-lag scenarios (Table~\ref{tab:gds_moons}(b) and Figure~\ref{fig:parker}(b); not simultaneous observational confidence limits) show how multi-frequency phase measurements from Europa Clipper and JUICE will tighten $h_{\max}$ and strengthen exact lower bounds on the \emph{whole-interior} weighted azimuthal conductance $\int_0^{r_{\max}}(r/R)^4\bar{\sigma}_{\varphi\varphi}(r)\,dr + \bar{S}_{\mathrm{surf},\varphi\varphi} \ge \frac{2}{3}\mathcal{S}_{10}$ (matching \eqref{eq:thm2_zonal}, with $\bar{S}_{\mathrm{surf},\varphi\varphi}=0$ for sheet-free interiors; attributing this floor specifically to a subsurface ocean requires additionally assuming negligible conducting core or mantle contribution).
\end{enumerate}

\section{Scope, Physical Boundaries, and Open Questions}
\label{sec:open}

All five laws hold under linear magnetoquasistatic Maxwell electrodynamics in non-magnetic interiors ($\mu \equiv \mu_0$) with bounded measurable symmetric positive-semidefinite conductivity $\bsigma(\xvec) = \bsigma(\xvec)^\top \succeq 0$ a.e., subject to the exact per-theorem geometric, termination, and structural hypotheses collected in Table~\ref{tab:assumptions} (spherical planets $B_a$ with a source-free exterior gap, or laterally periodic MT cells under Regimes~(I)--(III); with Theorem~\ref{thm:1}(b) covering canonical horizontally uniform 1D anisotropic responses in Regimes~(I)--(III)---unique locally when $\bsigma\succeq\sigma_0\bI_3>0$ near $z=0$---and periodic array ports under invertible real galvanic distortion $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ and $\det\bX\neq 0$). They do not apply when magnetic permeability contrasts ($\mu \neq \mu_0$), gyrotropic Hall conductivity ($\bsigma^\top \neq \bsigma$), displacement currents ($\omega\varepsilon \not\ll \|\bsigma\|$), or nonlinear/time-varying conductivities become non-negligible. Three concrete open problems arise directly from our framework:

\begin{openquestion}[Optimal and Frequency-Sensitive Tightening of the 3D Ocean--Continent Deficit]
In Theorem~\ref{thm:3}(c), for a 1D radial mantle $\sigma_m(r)\bI_3$ beneath a heterogeneous ocean sheet $\bS_{\mathrm{surf}}$, the non-additive coast-effect anomaly $\mathbf{E}_s := \bY_{\mathrm{ext}}^{\mathrm{tot}}(-is) - \bY_{\mathrm{ext}}^{\mathrm{mantle}}(-is) - \bS_{\mathrm{eff}}^{\mathrm{ocean}}$ lies in $[0, \Delta\bS_{\mathrm{coast}}]$ (trivially $\mathbf{E}_s = \Delta\bS_{\mathrm{coast}} = 0$ if $\bS_{\mathrm{surf}} \equiv 0$). When $\bS_{\mathrm{surf}} \not\equiv 0$ and $\sigma_m(r)$ is known on an outer mantle annulus $(b,a)$, an elementary radial-cutoff curl-free trial $\nabla(\chi(r)\phi)$ ($\chi(b)=0,\chi(a)=1$, mean-zero $\phi\in C^\infty(\Gamma)$) combined with the spherical Poincar\'e inequality gives $q_{\mathrm{mantle},s}(\nabla_\Gamma\phi) \le c\,\|\nabla_\Gamma\phi\|_{L^2(\Gamma)}^2$ with $c := \int_b^a\sigma_m(r)(\chi^2 + \frac{r^2}{2}|\chi'|^2)\,dr$; optimizing a scalar multiple of $B\Evec_t^{\mathrm{tor}} := P_{\mathrm{grad}}(\bS_{\mathrm{surf}}\Evec_t^{\mathrm{tor}})$ already yields a non-optimal strict improvement $\mathbf{E}_s \preceq \Delta\bS_{\mathrm{coast}} - B^*B/(\|\bS_{\mathrm{surf}}\|_\infty + c)$ (with positive denominator $\|\bS_{\mathrm{surf}}\|_\infty + c > 0$) on every direction with $B\Evec_t^{\mathrm{tor}}\neq 0$ (the complement of $\ker\Delta\bS_{\mathrm{coast}}$). Can one construct \emph{sharp} (optimal) resistance-sensitive upper bounds---or bounds depending only on partial/finite integrated radial resistance data (such as the total outer-annulus resistance $R_m(b) := \int_b^a\sigma_m(\rho)^{-1}\,d\rho$ or finitely many shell resistances, noting that when $\sigma_m^{-1}\in L^1_{\mathrm{loc}}((b,a])$ so $R_m(r)<\infty$, full pointwise knowledge of $R_m(r)$ determines $\sigma_m(r)$ a.e.\ by differentiation), or capturing the exact $s$-dependent transition across $s>0$---without solving the coupled 3D mantle--ocean boundary-value problem?
\end{openquestion}

\begin{openquestion}[Multi-Frequency Phase-Tensor and Complex-Impedance Realizability Under Common Galvanic Distortion]
Two distinct multi-frequency questions arise from Theorem~\ref{thm:1}(b):
\begin{enumerate}
\item[(a)] \emph{Phase-tensor sequences from a common passive 1D Earth:} Although any invertible real distortion $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ cancels identically in $\bPhi(\omega_j) = \bX_{\mathrm{obs}}(\omega_j)^{-1}\bY_{\mathrm{obs}}(\omega_j)$ at every frequency (so requiring a common $\mathbf{C}_{\mathrm{gal}}$ imposes no extra constraint beyond cancellation itself), \emph{common physical realizability} by a single passive 1D anisotropic Earth still constrains $\{\bPhi(\omega_j)\}_{j=1}^N$ across frequencies. Indeed, from \eqref{eq:L0B_stieltjes}, $\bX_W(\omega) = \mu_0\int_{[0,\infty)}\frac{\omega^2}{\lambda^2+\omega^2}\,d\bM(\lambda)$ is Loewner-nondecreasing in $\omega$ while $\bY_W(\omega)/\omega = \mu_0[\bA_0 + \int_{[0,\infty)}\frac{\lambda}{\lambda^2+\omega^2}\,d\bM(\lambda)]$ is Loewner-nonincreasing in $\omega$; hence even for scalar phase tensors $\bPhi(\omega_j) = t_j\bI_2$ ($t_j > 0$), a common passive 1D Earth forces $t_2 \le (\omega_2/\omega_1)t_1$ whenever $\omega_2 > \omega_1$ (ruling out e.g.\ $\bPhi(1)=\bI_2$, $\bPhi(2)=3\bI_2$). What are the complete necessary and sufficient cross-frequency conditions for $\{\bPhi(\omega_j)\}_{j=1}^N$ to arise from a common passive 1D anisotropic Earth?
\item[(b)] \emph{Full complex impedance sequences under a single distortion matrix:} When the full complex impedances $\{\bZ_{\mathrm{obs}}(\omega_1),\dots,\bZ_{\mathrm{obs}}(\omega_N)\}$ are retained, what are the necessary and sufficient matrix Pick--Nevanlinna conditions for the existence of a \emph{single} frequency-independent $\mathbf{C}_{\mathrm{gal}}\in\mathrm{GL}_2(\R)$ such that $\mathbf{C}_{\mathrm{gal}}^{-1}\bZ_{\mathrm{obs}}(\omega_j)$ is realized by a passive 1D anisotropic Earth?
\end{enumerate}
\end{openquestion}

\begin{openquestion}[Extremal 3D Support Shapes for Asymmetric Icy-Moon Oceans Under Conductance Budgets]
Fix an admissible 3D icy-moon ocean class of uniform conductivity $\sigma_0 > 0$ above a prescribed insulating silicate seafloor $r = r_{\mathrm{bot}} \in (0, a - h_{\min})$: either (i) globally connected shells occupying $\{r_{\mathrm{bot}} < r < a - h(\theta,\varphi)\}$ with $h(\theta,\varphi)\in[h_{\min}, h_{\max}]$ ($r_{\mathrm{bot}} < a - h_{\max}$) in a specified regularity class (e.g.\ Lipschitz), or (ii) regional/patchy oceans admitting dry directions, defined by $h(\theta,\varphi)\in[h_{\min}, a - r_{\mathrm{bot}}]$ (zero ocean thickness wherever $h = a - r_{\mathrm{bot}}$, equivalently supported on a measurable angular mask $\Omega_{\mathrm{oc}}\subseteq S^2$). Fix also a prescribed observed dipole block (e.g.\ all $\ell=1$ entries $\widetilde{Q}_{1m,1m'}(\omega_j)$ or the synodic zonal response $\widetilde{Q}_{10}(\omega_j)$ at $\omega_1,\dots,\omega_N$) and a feasible global conductance budget $\mathcal{S}_2[\bsigma] \le S_{\mathrm{cap}}$ (or equality $= S_{\mathrm{cap}}$, strictly exceeding the Theorem~\ref{thm:2}(b) floor implied by the fixed dipole data; noting that for the isotropic ocean class $\bsigma=\sigma_0\bI_3$ one has $\bar{\sigma}_\perp = \bar{\sigma}_{\varphi\varphi}$ while $\mathcal{S}_{10}$ carries the extra $\frac{3}{2}\sin^2\theta$ weight relative to $\mathcal{S}_2$, so $\mathcal{S}_{10}\le \frac{3}{2}\mathcal{S}_2$ in the isotropic class versus $\mathcal{S}_{10}\le 3\mathcal{S}_2$ for general anisotropic $\bsigma\succeq 0$). Allowing the unobserved quadrupole and dipole--quadrupole block $\widetilde{Q}_{2m,1m'}(\omega_j), \widetilde{Q}_{2m,2m'}(\omega_j)$ to vary over all admissible ocean geometries matching the fixed dipole data and budget, what is the infimum of the resulting multi-degree Schur burial-depth ceiling $h_{\max}^{\mathrm{Schur}}$ of Theorem~\ref{thm:2}(a) for Europa Clipper and JUICE flybys, and is that infimum attained by a smooth extremal ice-shell shape $h^*(\theta,\varphi)$ or only approached via localized thinning or high-contrast ridges?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}